\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Atoms and critical droplets of zero-temperature Edwards--Anderson metastates},pdfauthor={Yan Ru Pei},pdfsubject={MSC 2020: 82B44, 60K35, 82D30},pdfkeywords={Edwards--Anderson spin glass, ground states, zero-temperature metastates, critical droplets, flexibility, excitation metastates, sigma-criticality}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{innerlthm}{Theorem}
\newenvironment{lthm}[1]{\renewcommand\theinnerlthm{#1}\renewcommand\theHinnerlthm{#1}\innerlthm}{\endinnerlthm}
\newtheorem{innerlcor}{Corollary}
\newenvironment{lcor}[1]{\renewcommand\theinnerlcor{#1}\renewcommand\theHinnerlcor{#1}\innerlcor}{\endinnerlcor}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Hz}{\textup{(H0)}}
\newcommand{\Hfs}{\textup{(Hfs)}}
\newcommand{\Cf}{\textup{(C5)}}
\newcommand{\dbar}{\overline{d}}
\newcommand{\Pall}{P^{\mathrm{all}}}
\newcommand{\Pflex}{P^{\mathrm{flex}}}
\newcommand{\Jc}{J_{\mathrm c}}
\newcommand{\Jch}{\check J}
\newcommand{\Jub}{J_{\mathrm{ub}}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cW}{\mathcal W}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cU}{\mathfrak U}
\newcommand{\cV}{\mathcal V}
\newcommand{\Sigt}{\widetilde\Sigma}
\newcommand{\sd}{\oplus}
\newcommand{\mst}{m^{*}}
\newcommand{\Eext}{\Delta E^{\mathrm{ext}}}
\newcommand{\Fint}{F^{\mathrm{int}}}
\newcommand{\Cint}{C^{\mathrm{int}}}
\newcommand{\Coex}{\mathrm{Coex}}
\newcommand{\Up}{\Upsilon}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\Fib}{\operatorname{Fib}}
\newcommand{\ka}{\tilde\kappa}
\newcommand{\mut}{\tilde\mu}
\newcommand{\din}{\partial_{\mathrm{in}}}
\newcommand{\gbar}{\bar g}

\title{Atoms and critical droplets of\\ zero-temperature Edwards--Anderson metastates}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24177686}{doi:10.5281/zenodo.24177686}}

\begin{document}
\maketitle

\begin{abstract}
We study how ground states of the Edwards--Anderson spin glass on $\Z^d$ respond to a change of a single coupling.
The couplings are i.i.d.\ with an atomless law; no moment or symmetry condition is imposed.

In the first part the law also has support $\R$.
Let $\kappa_J$ be a periodic zero-temperature metastate: the conditional law, given the couplings $J$, of the ground state in a subsequential limit of the joint law of the couplings and the ground state on tori.
Reading flexibilities and critical droplets through a one-bond excitation lift built from exact finite-volume identities, we prove that ground-state pairs of positive $\kappa_J$-weight carry no $\sigma$-critical edges of either of the two kinds introduced by Newman and Stein, in this metastate sense.
For every edge $b_0$, almost surely, if the ground-state pair has positive weight, then for every value of the coupling of $b_0$ on the same side of its critical value, the set of edges whose critical contour contains $b_0$ has zero upper density along centred cubes; so has the critical contour of $b_0$.
Consequently, if $\kappa_J$ is purely atomic, almost surely no edge is $\sigma$-critical, and the hypothesis of Newman and Stein's theorem relating $\sigma$-criticality to the number of ground-state pairs, read in the same sense, forces $\kappa_J$ to have no atoms.
The proof attaches to each atom the asymptotic cube average of a bounded function of its flexibilities.
The law of these values over the atoms is almost surely deterministic, while $\sigma$-criticality would make the value of a single atom move strictly with the coupling of $b_0$.

In the second part we work in the excitation-metastate framework of Arguin, Damron, Newman and Stein, with an added locality property that holds for finite-volume measures, their weak limits, mixtures and translation averages.
In every such metastate, finite critical droplets are connected unique minimizers, and infinite-volume forms of the comparison lemmas for flexibilities hold; these are known in substance.
For weak limits of finite-volume measures in $d\ge2$, the law of the size of the critical contour is the limit of its finite-volume laws.
Under full support, energy escapes to infinity with positive probability if and only if two ground states coexist across the critical contour; a one-dimensional example with a gapped law shows that it can escape although the ground-state pair is unique.
In $d\ge2$, under a five-point condition on the support of $|J|$, a positive density of edges have single-site critical droplets.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Edwards--Anderson model \cite{EA75} on $\Z^d$ assigns i.i.d.\ random couplings $J_e$ to the nearest-neighbour edges $e=\langle x,y\rangle$ and the formal energy $-\sum_e J_e\sigma_x\sigma_y$ to spin configurations $\sigma\in\{\pm1\}^{\Z^d}$.
For background on what is proved about short-range Ising spin glasses see \cite{Pei26r}.
A ground state is a configuration whose energy cannot be lowered by reversing finitely many spins; since the energy is invariant under a global spin flip, ground states come in pairs.
How does a ground state respond when one coupling $J_b$ is changed and all others are kept fixed?
Newman and Stein \cite[\S5]{NS01} organize the answer as follows: there is a \emph{critical value} of $J_b$, independent of $J_b$ itself, at which the ground state changes by reversing a \emph{critical droplet} whose boundary, the \emph{critical contour}, passes through $b$; the distance of $J_b$ from its critical value is the \emph{flexibility} of $b$ \cite[eq.~(15), p.~14]{NS01}, \cite[Defs.~2.1--2.4, pp.~6--7]{NS22}.
In \cite[Def.~6.1, p.~23]{NS22} they call an edge \emph{$\sigma$-critical} in a ground state $\sigma$ if, on an open interval of values of its coupling throughout which $\sigma$ remains a ground state, the edge lies on the critical contours of a positive density of edges; it is $\sigma$-critical of the \emph{first kind} if its own critical droplet is space-filling and of the \emph{second kind} otherwise, the interval then extending to the critical value.
They relate $\sigma$-criticality to the number of ground-state pairs carried by the periodic zero-temperature metastate $\kappa_J$ \cite[Thm.~7.4, p.~28]{NS22}: if $\kappa_J$ is supported on $N$ ground-state pairs, each of which has a positive fraction of $\sigma$-critical edges, then $N=1$ or $N=\infty$.

The main result of this paper (Theorem~\ref{thm:A}) is that, in the periodic zero-temperature metastate and for every coupling law with no atoms and support $\R$, ground-state pairs of positive $\kappa_J$-weight carry no $\sigma$-critical edges of either kind, with $\sigma$-criticality read through excitation data as Newman and Stein indicate for rigorous definitions \cite[p.~10]{NS22}.
Consequently the hypothesis of \cite[Thm.~7.4]{NS22}, read in the same sense, forces $\kappa_J$ to have no atoms at all (Corollary~\ref{cor:B}).
The second part of the paper sets up the infinite-volume framework of excitation metastates of Arguin, Damron, Newman and Stein \cite{ADNS10}, with an added locality property, and proves the basic structure of infinite-volume critical droplets and flexibilities in it (Theorems~\ref{thm:C}--\ref{thm:G}).
The two parts are logically independent: Section~\ref{sec:notation} is shared, and Appendices~\ref{app:ergodic} and~\ref{app:measure} serve Part~I only.

\subsection{The periodic metastate and one-bond data}\label{sec:intro-setting}

Let $d\ge1$, $V=\Z^d$, and let $E$ be the set of nearest-neighbour edges.
The couplings $J=(J_e)_{e\in E}$ are i.i.d.\ with a Borel law $\nu$ on $\R$, and $\nu^E:=\nu^{\otimes E}$.
We use the hypotheses
\[
\Hz\quad \nu(\{x\})=0\ \text{for every }x\in\R;\qquad\qquad \Hfs\quad \supp\nu=\R .
\]
No moment condition and no symmetry is assumed anywhere in this paper.

\paragraph{Tori and the periodic metastate.}
For $L\ge3$ let $\mathbb T_L$ be the discrete torus $(\Z/L\Z)^d$, with vertex set represented by the box $T_L:=\{-\lfloor L/2\rfloor,\dots,L-1-\lfloor L/2\rfloor\}^d$; the torus edge $\{x,x+e_i\bmod L\}$ (addition modulo $L$) is identified with the edge $\{x,x+e_i\}\in E$ and receives its coupling.
The energy of $s\in\{\pm1\}^{T_L}$ is $H_L(s)=-\sum_\varepsilon J_\varepsilon\tau_\varepsilon(s)$, summed over torus edges, with $\tau_{\{x,y\}}(s)=s_xs_y$.
Under \Hz\ the minimizer $s_L$ of $H_L$ is almost surely unique up to a global flip, and we record it by its edge configuration $\sigma_L\in\Sigma:=\{\pm1\}^E$, transported to $E$ by the identification above and set to $+1$ on the remaining edges.
The \emph{flexibility} of a torus edge $b$ is $f_L(b):=\frac12\min\{H_L(s')-H_L(s_L):\tau_b(s')\neq\tau_b(s_L)\}$ and its \emph{critical contour} $\Gamma_L(b)$ is the set of edges on which the minimizer $s'$ and $s_L$ have different edge values; these are the finite-volume objects of \cite[Defs.~2.1--2.4 and eq.~(4), pp.~6--7]{NS22}.
Let $\kappa$ be the weak limit of $\Law(J,\sigma_L)$ along a subsequence $L_k\to\infty$ and $\kappa_J$ a regular conditional law of $\sigma$ given $J$.
This is the \emph{periodic zero-temperature metastate} \cite[\S III~A, p.~9]{NS22}, obtained by the joint-law construction of Aizenman and Wehr \cite[Prop.~5.1 and App.~I.b, pp.~504--505 and 518--520]{AW90}; the same construction for pairs of boundary conditions is used in \cite[Thm.~1.2]{P3}.

\paragraph{One-bond data.}
Fix an edge $b_0$ and write $J_0:=J_{b_0}$ and $\Jch:=(J_e)_{e\ne b_0}$.
On the torus, $H_L=-J_0\tau_{b_0}+H'_L$, where $H'_L$ depends on $\Jch$ only.
For $t\in\{\pm1\}$ let $M^t:=\min\{H'_L(s):\tau_{b_0}(s)=t\}$, let $\sigma^t$ be the edge configuration of its minimizer, and let
\[
\Jc:=\tfrac12(M^+-M^-)
\]
be the \emph{critical value} of $b_0$.
For $b\neq b_0$ and $t,u\in\{\pm1\}$ let $M_b^{t,u}:=\min\{H'_L(s):\tau_{b_0}(s)=u,\ \tau_b(s)\neq\sigma^t_b\}$ and
\[
\rho_b^t:=\tfrac12\bigl(M_b^{t,t}-M^t\bigr),\qquad \chi_b^t:=\tfrac12\bigl(M_b^{t,-t}-M^t\bigr),
\]
the least excitation energies, relative to $\sigma^t$, that reverse $b$ while keeping ($\rho$) or reversing ($\chi$) the parity of $b_0$; let $\Gamma_b^{\rho t},\Gamma_b^{\chi t}$ be the corresponding contours.
The \emph{one-bond data}
\[
X_L^{(b_0)}=\bigl(\Jc,\sigma^+,\sigma^-,(\rho_b^\pm,\chi_b^\pm,\Gamma_b^{\rho\pm},\Gamma_b^{\chi\pm})_{b\neq b_0}\bigr)
\]
are functions of $\Jch$.
Proposition~\ref{prop:fv} shows that, with $s:=\sgn(J_0-\Jc)$, the ground state is $\sigma^s$, $f_L(b_0)=|J_0-\Jc|$, $\Gamma_L(b_0)=\sigma^+\sd\sigma^-:=\{e:\sigma^+_e\ne\sigma^-_e\}$, and for $b\ne b_0$
\begin{equation}\label{eq:intro-flex}
f_L(b)=\min\bigl(\rho_b^s,\ \chi_b^s+sJ_0\bigr),\qquad b_0\in\Gamma_L(b)\iff \chi_b^s+sJ_0<\rho_b^s .
\end{equation}

Along a further subsequence, the joint law of $(J,\sigma_L,f_L,\Gamma_L,(X_L^{(b_0)})_{b_0\in E})$ converges weakly to a probability measure $\Pall$ (Theorem~\ref{thm:lift}); under $\Pall$, $(J,\sigma)$ has law $\kappa$, and we keep the names $\Jc,\sigma^\pm,\rho_b^\pm,\chi_b^\pm$ for the coordinates of the limit data $X=X^{(b_0)}$.
For $A\subseteq E$ let
\[
\dbar(A):=\limsup_{n\to\infty}\frac{|A\cap E_n|}{|E_n|},\qquad E_n:=\{\{x,y\}\in E:x,y\in\{-n,\dots,n\}^d\},
\]
be the upper density along the centred cubes.
A set is \emph{space-filling} if its upper density is positive; this is the weakest notion of positive density, so excluding it gives the strongest conclusion.

\begin{definition}[$\sigma$-criticality in the metastate sense]\label{def:D1}
Let $X$ be one-bond data for $b_0$, $s\in\{\pm1\}$ and $s(J'-\Jc)>0$. Put
\[
\cB_X^s(J'):=\{b\ne b_0:\ \chi_b^s+sJ'<\rho_b^s\}.
\]
Let $s(J_0,X):=+1$ if $J_0\ge\Jc$ and $-1$ otherwise, and $s:=s(J_0,X)$.
The edge $b_0$ is \emph{$\sigma$-critical} at $(J_0,X)$, in the state $\sigma^s$, if some nonempty open interval $U\subseteq\{J':s(J'-\Jc)>0\}$ has $\dbar\cB_X^s(J')>0$ for every $J'\in U$.
It is $\sigma$-critical \emph{of the first kind} if $\dbar(\sigma^+\sd\sigma^-)>0$.
\end{definition}

By \eqref{eq:intro-flex}, for every $J'$ on the $s$-side of $\Jc$ the ground state with $J_{b_0}=J'$ is $\sigma^s$, and $\cB_X^s(J')$ is the set of edges $b\ne b_0$ whose critical contour contains $b_0$; Theorem~\ref{thm:lift}(v) transfers this to the limit.
So Definition~\ref{def:D1} is \cite[Def.~6.1, p.~23]{NS22} read through the excitation data, with positive density read as positive upper density along the centred cubes.
By Lemma~\ref{lem:alg}(iii) the set of $J'$ with $\dbar\cB_X^s(J')>0$ is an interval with endpoint $\Jc$, so the definition contains the second kind of \cite[p.~23]{NS22}; Lemma~\ref{lem:firstkind}, a variant of \cite[Thm.~6.3, pp.~24--25]{NS22}, shows that the first kind implies $\sigma$-criticality in the sense of Definition~\ref{def:D1}.
The definition is fibre-wise: it depends on the excitation data $X$, not only on $(J,\sigma)$.

\subsection{Main results}\label{sec:intro-main}

\begin{lthm}{A}[Atoms carry no $\sigma$-critical edges]\label{thm:A}
Assume \Hz\ and \Hfs, and let $d\ge1$.
Let $\kappa$ be any subsequential weak limit of $\Law(J,\sigma_L)$ over the tori $\mathbb T_L$, and let $\Pall$ be any weak limit, along a further subsequence, of the joint law of the couplings, the torus ground state with its flexibilities and critical contours, and the one-bond data of all edges.
Fix an edge $b_0$, write $X=X^{(b_0)}$, $s=s(J_{b_0},X)$ and $\sigma=\sigma^s$.
Then $\Pall$-almost surely:
\begin{quote}
if $\kappa_J(\{\sigma\})>0$, then for every $J'$ with $s(J'-\Jc)>0$ the set $\cB_X^s(J')$ has zero upper density.
\end{quote}
In particular, $\Pall$-almost surely on $\{\kappa_J(\{\sigma\})>0\}$, the set $\{b:b_0\in\Gamma_b\}$ of edges whose critical contour contains $b_0$ has zero upper density, and the critical contour $\Gamma_{b_0}=\sigma^+\sd\sigma^-$ of $b_0$ is not space-filling.
Equivalently, $\Pall(\kappa_J(\{\sigma\})>0$ and $b_0$ is $\sigma$-critical in $\sigma)=0$.
\end{lthm}

\begin{lcor}{B}[Atomic metastates]\label{cor:B}
Assume \Hz\ and \Hfs, and fix $\kappa$ and $\Pall$ as in Theorem~\ref{thm:A}.
\begin{enumerate}
\item[(a)] If $\kappa_J$ is purely atomic for $\nu^E$-almost every $J$ (supported on $N\le\aleph_0$ ground-state pairs, with any weights), then $\Pall$-almost surely, for every edge $b_0$: $b_0$ is not $\sigma$-critical in $\sigma$ in the sense of Definition~\ref{def:D1}; $\dbar\,\Gamma_{b_0}=0$; and $\dbar\{b:b_0\in\Gamma_b\}=0$.
\item[(b)] If $\Pall$-almost surely some edge $b_0$ is $\sigma$-critical in $\sigma$, in the sense of Definition~\ref{def:D1} for $X=X^{(b_0)}$ or of the first kind, then $\kappa_J$ has no atoms for $\nu^E$-almost every $J$.
\end{enumerate}
\end{lcor}

The hypothesis in (b) is that of \cite[Thm.~7.4, p.~28]{NS22} read in the metastate sense, and in a weaker form: one $\sigma$-critical edge suffices.
Under it, (b) excludes $N=1$, $2\le N<\infty$ and $N=\aleph_0$, with equal or unequal weights, as well as atomic parts of mixed metastates.
For $N=1$ compare \cite[Thm.~9.3, p.~36]{NS22}, which concerns $\sigma$-criticality of either kind, and \cite[Thm.~8.2, p.~31]{NS22}; for the first kind compare \cite[Thms.~4.3--4.5, pp.~19--21]{NS26}.

\begin{remark}[Scope]\label{rem:scope}
\begin{enumerate}
\item[(i)] \emph{Metastate sense.} Theorem~\ref{thm:A} is a statement about the excitation data $X$.
An intrinsic reading of \cite[Def.~6.1]{NS22}, in which ``$\sigma$ remains a ground state'' and the critical value are functions of $(J,\sigma)$ alone, is not covered; the two readings can differ when critical droplets are infinite, and Theorem~\ref{thm:F} shows that, for a law without full support, critical values in an excitation metastate need not be functions of the couplings and the ground state.
\item[(ii)] \emph{One-sided.} Only values $J'$ on the side of $\Jc$ where $\sigma$ remains the ground state are considered, as in \cite[Def.~6.1]{NS22}.
\item[(iii)] \emph{Periodic boundary conditions.} The lift and the translation invariance it carries are built from tori. Free, fixed or other coupling-independent boundary conditions, and general translation-covariant metastates, would need their own lift; we do not treat them.
\item[(iv)] \emph{The atomless part} of $\kappa_J$ is untouched: Theorem~\ref{thm:A} says nothing about ground-state pairs of zero weight.
\item[(v)] \emph{Support.} We use $\supp\nu=\R$ (Remark~\ref{rem:hyp}); whether the conclusion survives when $\supp\nu$ is an interval has not been checked.
\end{enumerate}
\end{remark}

\paragraph{Relation to earlier work.}
The first-kind part of Theorem~\ref{thm:A}, that a ground-state pair of positive weight has no space-filling critical droplet, is also stated in \cite[Thm.~4.5, p.~21]{NS26} for zero-temperature metastates, for couplings that are in addition symmetric with all moments finite \cite[p.~3]{NS26}; compare also \cite[Thms.~4.3--4.4, pp.~19--20]{NS26}.
Theorem~\ref{thm:A} treats only the periodic metastate.
Under the same hypotheses Newman and Stein state that every two-dimensional periodic zero-temperature metastate is supported on a single ground-state pair \cite[Thm.~6.3, p.~33]{NS26}; with Corollary~\ref{cor:B}(a) this would imply that in $d=2$, under these hypotheses and \Hfs, almost surely no edge is $\sigma$-critical in the periodic metastate.
None of our proofs uses \cite{NS26}.
Our per-atom invariance (Proposition~\ref{prop:inv}) refines the almost sure constancy of the metastate-averaged flexibility distribution \cite[Lemma~7.2, p.~26]{NS22} (compare \cite[Thm.~2.4, p.~11]{NS26} for the mean flexibility); its proof uses the same two facts, translation covariance and the ergodicity of $\nu^E$.
The independence of a coupling from its critical value, which drives the one-bond lift, is \cite[\S5, p.~14]{NS01}.
Two-dimensional ground states under periodic and other boundary conditions are studied from other angles in \cite{P1,P3}.

\subsection{Idea of the proof}\label{sec:intro-idea}

Let $h(x)=1-e^{-x}$, and for a flexibility field $f$ let $\mst(f)$ be the $\limsup$ of the cube averages of $h(f_b)$.
For a ground-state pair $\sigma$ of positive $\kappa_J$-weight let $\gbar(J,\sigma)$ be the conditional expectation of $\mst(f)$ given $(J,\sigma)$, and let $\Lambda_J:=\sum_\sigma\kappa_J(\{\sigma\})\delta_{\gbar(J,\sigma)}$, summed over atoms.
As in \cite[Lemma~7.2]{NS22}, translation covariance and the ergodicity of $\nu^E$ make $\Lambda_J$ almost surely equal to a deterministic finite measure $\Lambda$, which has countably many atoms (Proposition~\ref{prop:inv}).
Since $h$ is bounded, no moments are needed.

Suppose that, with positive probability, $b_0$ is $\sigma$-critical in an atom $\sigma_1$ with $(\sigma_1)_{b_0}=+1$, and vary $J_0$ with $\Jch$ fixed.
The fibre of $\sigma_1$ is the set of excitation data $X$ with $\sigma^+(X)=\sigma_1$ and $\Jc(X)\le J_0$.
Since the parity $(\sigma_1)_{b_0}$ is a function of the state, every $X$ in this fibre lies on the same side of its own critical value, and by \eqref{eq:intro-flex} all its flexibilities are nondecreasing as $J_0$ increases.
The law of $\Jc$ on the fibre is purely atomic, with atoms that accumulate only downward (Proposition~\ref{prop:atomic}); this gives a window $I$ above an atom $c$ on which the fibre, and hence the weight of $\sigma_1$, does not change.
On $I$, for the data $X$ on which $b_0$ is $\sigma$-critical, the flexibilities of a set of positive upper density rise by exactly the increment of $J_0$, and a pointwise ergodic limit at the lower endpoint turns this into a strict increase of $\mst$ (Lemma~\ref{lem:strict}).
So $J_0\mapsto\gbar$ is strictly increasing on $I$, while for $\nu$-almost every $J_0$ its value must be one of the countably many atoms of $\Lambda$.
Since $\nu$ has no atoms and charges $I$, this is impossible.

\subsection{Part II: critical droplets in excitation metastates}\label{sec:intro-partII}

Part~II works in the framework of excitation metastates of Newman and Stein \cite[\S\S3,~5]{NS01} and Arguin, Damron, Newman and Stein \cite[Def.~2.3, p.~7]{ADNS10}.
A framework measure is a joint law $K^\#$ of $J$ and data $\omega=(\omega_A)$, where $A$ ranges over the finite connected subsets of $\Z^d$; the data of $A$ are, for each configuration $\eta$ of $A$ modulo a global flip, a state $\alpha^\eta$ that agrees with $\eta$ on $A$, and exterior energy differences $\Eext_A(\eta,\eta')$.
Properties X1--X3 (Definition~\ref{def:X}) are items 2--4 of \cite[Lemma~2.4, p.~7]{ADNS10}; we add a locality property X4: if $\eta$ and $\eta'$ agree on the inner boundary of $A$, then $\Eext_A(\eta,\eta')=0$ and $\alpha^\eta,\alpha^{\eta'}$ agree outside the interior of $A$.
Finite-volume measures on free boxes and tori (for boxes inside the volume, Lemma~\ref{lem:fvframework}), their weak limits, mixtures and translation averages satisfy X1--X4 (Proposition~\ref{prop:closure}).

All proofs in Part~II run through the box calculus of Lemma~\ref{lem:box}.
On a finite connected set $A$, X1--X3 turn the data into an excitation function $\Psi_A$ on configurations of $A$, whose constrained minima are twice the flexibilities.
X4 makes $\Psi_A$ change under the reversal of an interior set $S$ by $2E_\eta(\partial S)$, exactly as the energy does.
Theorems~\ref{thm:C}(a)--(c), \ref{thm:D} and~\ref{thm:E} then reduce to comparisons inside one box.
Theorem~\ref{thm:C}(d) adds a finite-volume isoperimetric bound (Lemma~\ref{lem:iso}); Theorem~\ref{thm:F} is an explicit computation on rings; and Theorem~\ref{thm:G} combines Theorems~\ref{thm:C}, \ref{thm:D} and~\ref{thm:E}(a) with a tree of super-satisfied edges.

In this framework $\alpha:=\alpha^{\emptyset}$ is the ground-state pair of the metastate; each edge $b$ has a critical value $C_b$ independent of $J_b$ \cite[Prop.~2.5, p.~8]{ADNS10}, a flexibility $F_b:=|J_b-C_b|$, an \emph{excited state} $\alpha^b$, which is the state taken when $J_b$ crosses $C_b$, and a critical contour $\Gamma_b:=\{e:\alpha^b_e\neq\alpha_e\}\ni b$.
The two sides of $\Gamma_b$ are the \emph{classes} of $b$; the droplet is \emph{finite} if one class is finite, and that class is then the critical droplet $D_b$.

Part~II uses its own notation.
In finite volume its objects are those of Section~\ref{sec:intro-setting}: on a torus, with $b_0=b$, the critical value $C_b$, the states $\alpha^{\pm b}$, the flexibility $F_b$ and the critical contour $\Gamma_b$ are $\Jc$, $\sigma^\pm$, $f_L(b)$ and $\Gamma_L(b)$, and the ground-state pair $\alpha$ is $\sigma$.
The identity \eqref{eq:intro-flex} is the finite-volume counterpart of Theorem~\ref{thm:D}(c), with $b$ in the role of $b_0$ and $a$ in the role of $b$.

For a finite $S\subset\Z^d$ let $\partial S$ be its edge boundary, $\alpha^S$ the state $\alpha$ with the spins of $S$ reversed, and $E_\sigma(T):=\sum_{e\in T}J_e\sigma_e$, where $\sigma_e=\sigma_x\sigma_y$ for $e=\langle x,y\rangle$.
Let $G(J)$ be the set of infinite-volume ground states, $\sigma$ with $E_\sigma(\partial S)\ge0$ for all finite $S$ \cite[eq.~(2), p.~3]{AD14}.
Throughout Part~II we assume \Hz; Theorem~\ref{thm:E}(c),(d) also assume \Hfs.

\begin{lthm}{C}[Finite droplets]\label{thm:C}
Assume \Hz\ and X1--X4. Almost surely, for every edge $b=\langle x,y\rangle$:
\begin{enumerate}
\item[(a)] for every finite $S\subset\Z^d$ with $b\in\partial S$, $F_b\le E_\alpha(\partial S)$, with equality if and only if $\alpha^b=\alpha^S$;
\item[(b)] for every finite nonempty $S$: if $b\notin\partial S$ then $E_{\alpha^b}(\partial S)>0$; if $b\in\partial S$ then $E_{\alpha^b}(\partial S)\ge-F_b$, with equality if and only if $\alpha^b=\alpha^S$;
\item[(c)] if some class of $b$ has a finite connected component $D$, then $\alpha^b=\alpha^D$, $D$ is a class (so the droplet is finite and $D_b=D$), $D_b$ is connected and contains exactly one of $x,y$, $F_b=E_\alpha(\partial D_b)<E_\alpha(\partial S)$ for every finite $S\ne D_b$ with $b\in\partial S$, and, if $d\ge2$, $\Z^d\setminus D_b$ is connected; otherwise every connected component of both classes is infinite and $F_b<E_\alpha(\partial S)$ for every finite $S$ with $b\in\partial S$. If $d\ge2$, the droplet is finite if and only if $\Gamma_b$ is finite;
\item[(d)] let $K^\#$ be a weak limit of finite-volume measures $K^\#_{n_i}$ on free boxes or tori (Section~\ref{sec:framework}). Then (d-i) for every finite $D\subset\Z^d$ with $b\in\partial D$, $\Pp(\alpha^b=\alpha^D)=\lim_i\Pp(\alpha^b_{n_i}=\alpha^D_{n_i})$; and (d-ii) if $d\ge2$, the number $|\Gamma^{(n_i)}_b|$ of edges of the finite-volume critical contour converges in law to $|\Gamma_b|$ on $\N\cup\{\infty\}$.
\end{enumerate}
\end{lthm}

Part~(a) is \cite[Lemma~4.1, p.~24]{AD14} for the weak limits considered there, with the equality case added; the finite-volume form of the connectivity in (c) is \cite[Lemma~3.1, p.~6]{AH19}.
Part~(d-ii) fails in $d=1$ (Theorem~\ref{thm:F}(v)).

For distinct edges $a,b$ and a box $A$ containing both, let $\psi(\pm,\pm)$ be the least excitation energy of the configurations on $A$ with prescribed parities at $a$ and $b$ relative to $\alpha$ (Section~\ref{sec:thmD}); put $F_a^{\neg b}:=\frac12\psi(-,+)$ and $A_{ab}:=\frac12\psi(-,-)$.

\begin{lthm}{D}[Flexibility comparison]\label{thm:D}
Assume \Hz\ and X1--X4. For distinct edges $a,b$, almost surely:
(a) $b\in\Gamma_a$ implies $F_b\le F_a$;
(b) $F_a=F_b$ if and only if $a\in\Gamma_b$ and $b\in\Gamma_a$, if and only if $\Gamma_a=\Gamma_b$, if and only if $\alpha^a=\alpha^b$;
(c) if $J_b$ is moved by $t\in[0,F_b)$ toward $C_b$ with the exterior data of $A$ fixed, the ground state does not change, $F_b$ becomes $F_b-t$, and $F_a$ becomes $\min(F_a^{\neg b},A_{ab}-t)=\min(F_a,A_{ab}-t)$.
\end{lthm}

Theorem~\ref{thm:D} is known in substance: (a) is \cite[Prop.~5, p.~14]{NS01}, and (b), (c) are contained in \cite[Prop.~2.7 and Remark~2.8, p.~10]{ADNS10}.
We include it with a proof that works directly in every X1--X4 metastate, in the form of \cite[Lemmas~2.5 and~6.2, pp.~7--8 and~23]{NS22}; part~(c) is a variant of \cite[Lemma~2.6, p.~8]{NS22} in which the decrease of $F_a$ lies in $[0,t]$, as in \cite[Lemma~2.3, p.~10]{NS26} (Corollary~\ref{cor:NS}).

Let $\Fint_b(J,\sigma):=\inf\{E_\sigma(\partial S):S\text{ finite},\ b\in\partial S\}$ be the intrinsic flexibility of $\sigma\in G(J)$ \cite[eq.~(7), p.~9]{AD14}, $\Cint_b(J,\sigma)$ its intrinsic critical value \cite[p.~8]{AD14} (Section~\ref{sec:thmE}), $\Coex_b:=\{\alpha\in G(J)\text{ and }\alpha^b\in G(J)\}$, and for $s\in\{\pm\}$ let $c^s_b:=\inf\{\sum_{e\in\partial S\setminus\{b\}}J_e\alpha^{sb}_e:S\text{ finite},\ b\in\partial S\}$, where $\alpha^{\pm b}$ are the two states $\alpha,\alpha^b$ labelled by their parity at $b$.

\begin{lthm}{E}[Energy at infinity and coexistence]\label{thm:E}
Assume \Hz\ and X1--X4. Almost surely, for every edge $b$:
\begin{enumerate}
\item[(a)] $F_b\le\Fint_b(J,\alpha)=\alpha_bJ_b+c^{\alpha_b}_b$; and $F_b=\Fint_b(J,\alpha)$ with the infimum attained if and only if the droplet of $b$ is finite;
\item[(b)] $\Coex_b\subseteq\{\text{the droplet of }b\text{ is infinite}\}$;
\item[(b$'$)] $c^\pm_b\in\R$, and $(C_b,c^+_b,c^-_b)$ is independent of $J_b$; $-c^+_b\le C_b\le c^-_b$; $\alpha^{+b}\in G(J)$ iff $J_b\ge-c^+_b$, and $\alpha^{-b}\in G(J)$ iff $J_b\le c^-_b$; $\Coex_b=\{-c^+_b\le J_b\le c^-_b\}$; and $\{F_b<\Fint_b(J,\alpha)\}=\{J_b>C_b>-c^+_b\}\cup\{J_b<C_b<c^-_b\}$;
\item[(c)] under \Hfs, $\Pp(F_b<\Fint_b(J,\alpha))>0$ if and only if $\Pp(\Coex_b)>0$;
\item[(d)] under \Hfs, if almost surely no two elements of $G(J)$ differ at $b$, then almost surely $F_b=\Fint_b(J,\alpha)$ and $C_b=\Cint_b(J,\alpha)$.
\end{enumerate}
\end{lthm}

The ingredients come from Arguin and Damron \cite[Lemma~2.6, p.~8; eq.~(7), p.~9; Lemma~4.1, p.~24]{AD14}.
Whether two ground states can coexist across an infinite critical droplet is raised in \cite[Remark, p.~7]{NS26}.
Part~(c) shows that, under \Hfs, energy escapes to infinity ($F_b<\Fint_b$) with positive probability exactly when such coexistence has positive probability; it does not resolve the question.
The hypothesis \Hfs\ in (d) cannot be dropped:

\begin{lthm}{F}[A one-dimensional example]\label{thm:F}
Let $d=1$, assume \Hz, $p:=\nu((0,\infty))\in(0,1)$ and $m:=\operatorname{ess\,inf}|J|>0$, and let $K^\#_L$ be the finite-volume measures on rings of length $L$. Then:
\begin{enumerate}
\item[(i)] $K^\#_L$ converges weakly as $L\to\infty$ to a translation-invariant measure $K^\#$ satisfying X1--X4, described in Section~\ref{sec:thmF} in terms of $J$ and a fair coin $\zeta$ independent of $J$;
\item[(ii)] $G(J)=\{\alpha\}$ almost surely, with $\alpha_e=\sgn J_e$ for all $e$;
\item[(iii)] for every edge $b=\langle x,x+1\rangle$: $\alpha^b$ is $\alpha$ with the half-line $\{x+1,x+2,\dots\}$ reversed, $\Gamma_b=\{b\}$, $C_b=-\xi'm$ with $\xi':=\zeta\sgn J_b$ a fair coin independent of $J$, and $F_b=|J_b|+\zeta m$;
\item[(iv)] $C_b$ is not measurable with respect to the completion of $\sigma(J)$, hence not $\sigma(J,\alpha,\alpha^b)$-measurable; $F_b\ne E_\alpha(\Gamma_b)=|J_b|$ almost surely; $\Fint_b(J,\alpha)=|J_b|+m$ and the infimum is not attained; and on $\{\zeta=-1\}$, of probability $1/2$, $F_b<\Fint_b(J,\alpha)$ although $G(J)=\{\alpha\}$;
\item[(v)] every class of $b$ is a half-line, and $|\Gamma_b^{(L)}|=2$ for every $L\ge3$ while $|\Gamma_b|=1$.
\end{enumerate}
\end{lthm}

The finite-ring formula behind (i) is in \cite[pp.~12--13]{NS22}.
The example lies outside the standing assumption of \cite[p.~4]{NS22} (support $\R$), and it shows that without full support the energy identity, compare \cite[eq.~(4), p.~7]{NS22}, and the determination of the critical value by the couplings and the ground state can fail for limit objects.

For an edge $e=\langle p,q\rangle$ let $\lambda_e^p:=\sum_{e'\ni p,e'\ne e}|J_{e'}|$; for $b=\langle x,y\rangle$ the event $\cE_b$ below requires $|J_b|>3\lambda_b^x$ together with a tree of edges near $x$ that are super-satisfied by a margin $2\lambda_b^x$, and $\cE^T_b\supseteq\cE_b$ is the tree condition alone.
The single-site results use the following condition on the support $\mathcal S:=\supp|J|$ (Definition~\ref{def:C5}):
\begin{itemize}
\item[\Cf] $d\ge2$, and there are $\delta,\eta>0$ and $t_1<t_2<t_3<t_4$ in $\mathcal S$ with $\Pp(|J|<\delta)>0$, $t_1-\eta\ge(6d-3)\delta$ and $t_{k+1}-t_k\ge2\eta+(6d-4)\delta$ for $k=1,2,3$.
\end{itemize}
It holds if $\sup\mathcal S/\inf\mathcal S=\infty$, that is, if $0\in\mathcal S$ or $\mathcal S$ is unbounded, and if $\mathcal S\supseteq[m,M]$ with $m=\inf\mathcal S>0$ and $M>(24d-15)m$ (Lemma~\ref{lem:C5}).

\begin{lthm}{G}[Single-site critical droplets]\label{thm:G}
Let $d\ge2$ and assume \Hz\ and \Cf. For each edge $b=\langle x,y\rangle$ there is an event $\cE_b$ (Definition~\ref{def:Eb}), depending only on the couplings of the edges with both endpoints in $Q(x,2)$, such that:
\begin{enumerate}
\item[(i)] $\Pp(\cE_b)>0$;
\item[(ii)] for every framework measure $K^\#$ satisfying X1--X4, $K^\#$-almost surely on $\cE_b$: $\alpha^b=\alpha^{\{x\}}$, $\Gamma_b=\partial\{x\}$ and $F_b=\sum_{e\ni x}J_e\alpha_e=\Fint_b(J,\alpha)$;
\item[(iii)] with each edge $b=\langle z,z+e_i\rangle$ oriented as $x_b:=z$, $u:=e_i$, and $B(J):=\{b:J\in\cE_b\}$, almost surely $\liminf_n|B(J)\cap E_n|/|E_n|\ge\Pp(\cE_{\langle0,e_1\rangle})/d>0$, and for $\nu^E$-almost every $J$ every point of $\supp K^\#_J$ satisfies $\alpha^b=\alpha^{\{x_b\}}$ for every $b\in B(J)$;
\item[(iv)] (deterministic, all ground states) if $J\in\cE^T_b$, an event that contains $\cE_b$ and does not involve $J_b$ (Definition~\ref{def:Eb}), then for every $\sigma\in G(J)$, $\Fint_b(J,\sigma)=E_\sigma(\partial\{x\})$, the infimum being attained at $S=\{x\}$, uniquely if $\sigma$ is a strict ground state; the same holds in finite volume (Remark~\ref{rem:fvsingle}).
\end{enumerate}
\end{lthm}

The finite-volume statement that $\Pp(D_e=\{x\})\ge c>0$ uniformly in the volume, for laws with $\Pp(|J|\le r)>0$ and $\Pp(|J|>d\,3^dr)>0$, is \cite[Prop.~3.3 and Assumption~3.2, p.~7]{AH19}, proved with a rigid shell of strong edges around $x$; the blocking by super-satisfied edges that we use is \cite[Prop.~2.6, p.~9, and the proof of Cor.~2.9, p.~12]{ADNS10}.
Theorem~\ref{thm:G} gives the conclusion in every X1--X4 metastate, in the intrinsic form (iv), and for interval supports with ratio above $24d-15$, which is smaller than $d\,3^d$ when $d\ge3$.
Compare \cite[p.~22]{NS22}, where it is noted that a positive fraction of bonds have finite critical droplets in any ground state; under the standing assumptions of \cite[p.~4]{NS22} and $d\ge2$, \Cf\ holds (Lemma~\ref{lem:C5}).
A large support ratio alone does not suffice for our event: for narrow two-cluster supports $\Pp(\cE_b)=0$ whatever the ratio (Remark~\ref{rem:ratio}).

\subsection{Organization}

Section~\ref{sec:notation} fixes notation used throughout; the two parts can be read in either order.
Part~I (Sections~\ref{sec:setup}--\ref{sec:proofA}) proves Theorem~\ref{thm:A} and Corollary~\ref{cor:B}: the one-bond identities in finite volume (Section~\ref{sec:fv}), the excitation lift (Section~\ref{sec:lift}), per-atom invariance (Section~\ref{sec:inv}), atomicity of critical values on atoms (Section~\ref{sec:atomic}), the strict motion of one atom (Section~\ref{sec:strict}), and the proofs (Section~\ref{sec:proofA}); it uses Appendix~\ref{app:ergodic} (the pointwise ergodic theorem along cubes) and Appendix~\ref{app:measure} (measure-theoretic facts).
Part~II (Sections~\ref{sec:framework}--\ref{sec:thmG}) sets up the framework X1--X4 (Section~\ref{sec:framework}) and the box calculus (Section~\ref{sec:boxcalc}), on which every later section rests.
Theorem~\ref{thm:C} is proved in Section~\ref{sec:thmC}, Theorem~\ref{thm:D} in Section~\ref{sec:thmD}, Theorem~\ref{thm:E} in Section~\ref{sec:thmE} (using Theorem~\ref{thm:C}), Theorem~\ref{thm:F} in Section~\ref{sec:thmF} (using only Section~\ref{sec:framework} and the definitions of Sections~\ref{sec:boxcalc} and~\ref{sec:thmE}), and Theorem~\ref{thm:G} in Section~\ref{sec:thmG} (using Theorems~\ref{thm:C}, \ref{thm:D}(a) and~\ref{thm:E}(a)).

\section{Notation}\label{sec:notation}

$V=\Z^d$ and $E=\{\langle u,v\rangle:|u-v|_1=1\}$; $e\ni u$ means that $u$ is an endpoint of $e$, and the \emph{star} of $u$ is the set of the $2d$ edges $e\ni u$.
For $S\subseteq V$, $\partial S:=\{\langle u,v\rangle\in E:u\in S,v\notin S\}$.
For finite $A\subset V$, $E(A):=\{\langle u,v\rangle:u,v\in A\}$, $\din A:=\{u\in A:\text{some neighbour of }u\text{ is not in }A\}$ and $A^\circ:=A\setminus\din A$.
A set is \emph{connected} if its induced subgraph is.
Cubes are $Q(z,R):=z+\{-R,\dots,R\}^d$; we write $Q_n:=Q(0,n)$ and $E_n:=E(Q_n)$, so that $|E_n|=2nd(2n+1)^{d-1}$.

The upper density $\dbar(A):=\limsup_n|A\cap E_n|/|E_n|$ of $A\subseteq E$ is monotone, subadditive ($\dbar(A\cup A')\le\dbar(A)+\dbar(A')$) and insensitive to translations, since $|E_n\triangle(E_n-v)|\le C_d|v|_\infty n^{d-1}$.

An edge configuration is an element of $\{\pm1\}^E$; a spin configuration $s$ determines the edge configuration $s_xs_y$, and two spin configurations on a connected set have the same edge configuration if and only if they agree up to a global flip.
For edge configurations $\sigma,\sigma'$ we write $\sigma\sd\sigma':=\{e:\sigma_e\ne\sigma'_e\}$.
The couplings $J$ are always i.i.d.\ with law $\nu$; the translations $\theta_v$ ($v\in\Z^d$) act by $(\theta_vJ)_e:=J_{e-v}$ and in the same way on edge configurations and on fields indexed by $E$, and $\nu^E$ is $\theta_v$-invariant.

\part*{Part I: atoms of the periodic metastate}
\phantomsection\addcontentsline{toc}{part}{Part I: atoms of the periodic metastate}

Throughout Part~I we assume \Hz; the hypothesis \Hfs\ is used only from Section~\ref{sec:atomic} on, and Remark~\ref{rem:hyp} lists where each hypothesis enters.

\section{Tori, the periodic metastate and one-bond data}\label{sec:setup}

\subsection{Encodings and tori}\label{sec:tori}

Ground states are recorded as edge configurations in $\Sigma:=\{\pm1\}^E$, and contours as elements of $\cD:=\{0,1\}^E$, identified with subsets of $E$; both spaces are compact and metrizable, and $(\sigma,\sigma')\mapsto\sigma\sd\sigma'$ is continuous from $\Sigma^2$ to $\cD$.

For $L\ge3$ the torus graph $\mathbb T_L$ has vertex set $T_L$ and edges $\{x,x+e_i\bmod L\}$ ($x\in T_L$, $1\le i\le d$).
Since $L\ge3$ these $dL^d$ edges are distinct and $\mathbb T_L$ is simple.
The map $\pi_L:\{x,x+e_i\bmod L\}\mapsto\{x,x+e_i\}$ is a bijection from the torus edges onto $E_L^*:=\{\{x,x+e_i\}:x\in T_L,\ 1\le i\le d\}$.
The boxes $T_L$ increase with $L$. For $b=\{x,y\}\in E$ let $L(b)$ be the least $L\ge3$ such that $x$, $y$ and all their neighbours lie in $T_L$; then for every $L\ge L(b)$, $b\in E(T_L)$, and every torus edge at $x$ or $y$ is identified with the edge of $\Z^d$ with the same endpoints, so the torus stars of $x$ and $y$ are their $\Z^d$ stars.
Every finite $F\subset E$ lies in $E(T_L)$ for $L$ large, and on $E(T_L)$ the map $\pi_L^{-1}$ is the identity on edges.
The torus couplings $J^{(L)}_\varepsilon:=J_{\pi_L\varepsilon}$ are i.i.d.\ with law $\nu$, and $H_L(s):=-\sum_\varepsilon J^{(L)}_\varepsilon\tau_\varepsilon(s)$.
Reversing the spins of a set $S\subseteq T_L$ changes $\tau$ exactly on the cut $\partial_LS$ (torus edges with one endpoint in $S$).
$\mathbb T_L$ is $2$-edge-connected, since each edge lies on a cycle of length $L$, so $|\partial_LS|\ge2$ for $\emptyset\ne S\subsetneq T_L$.

On the event of uniqueness (Proposition~\ref{prop:fv}(0) with any $b_0$):
\begin{itemize}
\item $\sigma_L\in\Sigma$ is the edge configuration of the ground state $s_L$ of $H_L$, transported by $\pi_L$ and set to $+1$ off $E_L^*$;
\item for a torus edge $b$, the flexibility is $f_L(b):=\frac12\min\{H_L(s')-H_L(s_L):\tau_b(s')\ne\tau_b(s_L)\}$, and the critical contour is $\Gamma_L(b):=\tau(s')\sd\tau(s_L)$ for the minimizer $s'$; both are transported by $\pi_L$, with $f_L(b):=0$ and $\Gamma_L(b):=\emptyset$ for $b\notin E_L^*$.
\end{itemize}
These agree with \cite[Defs.~2.1--2.4 and eq.~(4), pp.~6--7]{NS22}: $\Gamma_L(b)$ is the least-energy closed dual surface through $b$, its energy $\sum_{e\in\Gamma_L(b)}J_e\tau_e(s_L)$ equals $\frac12(H_L(s')-H_L(s_L))$ because reversing $S$ changes $H_L$ by $2\sum_{e\in\partial_LS}J_e\tau_e$, and $f_L(b)=|J_b-\Jc(b)|$ by Proposition~\ref{prop:fv}(b) applied with $b_0:=b$.

\subsection{The periodic metastate}

The pair $(J,\sigma_L)$, with $J$ the full field on $E$, has a tight law on $\R^E\times\Sigma$, since the $J$-marginal is fixed and $\Sigma$ is compact.
Let $\kappa$ be its weak limit along a subsequence $L_k\to\infty$.
Its $J$-marginal is $\nu^E$, and $\kappa_J$ denotes a regular conditional law of $\sigma$ given $J$, which exists because the spaces are Polish \cite[Thms.~2.1.22 and~4.1.18, pp.~54 and~215]{Dur19}.
$\kappa_J$ is unique up to $\nu^E$-null sets, and every statement below is insensitive to the version.
Theorem~\ref{thm:lift}(vi) shows that $\kappa$ is invariant under the translations $\theta_v$.
That $\kappa_J$ is supported on infinite-volume ground-state pairs \cite[p.~9]{NS22} is true but not used.

\subsection{One-bond data and the lift map}\label{sec:onebond}

Fix $b_0=\{x_0,y_0\}\in E$ and $L\ge L(b_0)$, and write $J_0:=J_{b_0}$ and $\Jch:=(J_e)_{e\ne b_0}$.
Then $H_L=-J_0\tau_{b_0}+H'_L$ with $H'_L:=-\sum_{\varepsilon\ne b_0}J^{(L)}_\varepsilon\tau_\varepsilon$, a function of $\Jch$.
For $t\in\{\pm1\}$:
\begin{itemize}
\item $M^t:=\min\{H'_L(s):\tau_{b_0}(s)=t\}$, with minimizer $\xi^t$ and edge configuration $\sigma^t$;
\item $\Jc:=\frac12(M^+-M^-)$.
\end{itemize}
For torus edges $b\ne b_0$ and $t,u\in\{\pm1\}$:
\begin{itemize}
\item $M_b^{t,u}:=\min\{H'_L(s):\tau_{b_0}(s)=u,\ \tau_b(s)=-\tau_b(\xi^t)\}$, with minimizer $\xi_b^{t,u}$;
\item $\rho_b^t:=\frac12(M_b^{t,t}-M^t)$ and $\chi_b^t:=\frac12(M_b^{t,-t}-M^t)$;
\item $\Gamma_b^{\rho t}:=\tau(\xi_b^{t,t})\sd\tau(\xi^t)$ and $\Gamma_b^{\chi t}:=\tau(\xi_b^{t,-t})\sd\tau(\xi^t)$, transported by $\pi_L$.
\end{itemize}

\paragraph{Local bounds.} These are functions of $\Jch$ defined on $\Z^d$, independent of $L$; they bound the torus quantities once the stars involved are torus stars, that is, for $L\ge L(b_0)$ and, where an edge $b$ is involved, $L\ge L(b)$:
\begin{itemize}
\item $U_w:=\sum_{e\ni w}|J_e|$ and $S_w:=\sum_{e\ni w,e\ne b_0}|J_e|$ for a vertex $w$;
\item $\Jub:=\min(S_{x_0},S_{y_0})$, the bound \cite[eq.~(8), p.~11]{NS22};
\item for $b\ne b_0$, $z(b)$ is an endpoint of $b$ not in $b_0$ (it exists because $b\ne b_0$; take the lexicographically smaller one if there are two). No edge at $z(b)$ is $b_0$, so $U_{z(b)}$ is a function of $\Jch$.
\end{itemize}

\paragraph{Data vector.}
\[
X_L=X_L^{(b_0)}:=\bigl(\Jc,\sigma^+,\sigma^-,(\rho_b^+,\rho_b^-,\chi_b^+,\chi_b^-,\Gamma_b^{\rho+},\Gamma_b^{\rho-},\Gamma_b^{\chi+},\Gamma_b^{\chi-})_{b\in E\setminus\{b_0\}}\bigr)\in\cX,
\]
where $\cX:=\R\times\Sigma^2\times(\R^4\times\cD^4)^{E\setminus\{b_0\}}$ is Polish.
Coordinates with $b\notin E_L^*$ take fixed default values ($\rho=\chi=0$, $\Gamma=\emptyset$); each fixed $b$ lies in $E_L^*$ for all large $L$.
For $L<L(b_0)$ we set $X_L^{(b_0)}$ to a fixed default.

\paragraph{The lift map.}
$\Up=\Up^{(b_0)}:\R\times\cX\to\Sigma\times\R^E\times\cD^E$, with components $\Up_\sigma,\Up_f,\Up_\Gamma$.
Put $s=s(J_0,X):=+1$ if $J_0\ge\Jc$ and $-1$ if $J_0<\Jc$. Then
\begin{itemize}
\item $\Up_\sigma(J_0,X):=\sigma^s$;
\item $\Up_f(J_0,X)_{b_0}:=|J_0-\Jc|$, and $\Up_f(J_0,X)_b:=\min(\rho_b^s,\chi_b^s+sJ_0)$ for $b\ne b_0$;
\item $\Up_\Gamma(J_0,X)(b_0):=\sigma^+\sd\sigma^-$, and $\Up_\Gamma(J_0,X)(b):=\Gamma_b^{\chi s}$ if $\chi_b^s+sJ_0<\rho_b^s$, and $\Gamma_b^{\rho s}$ otherwise.
\end{itemize}
The \emph{exceptional set} is $\cN_X:=\{\Jc\}\cup\{t(\rho_b^t-\chi_b^t):b\ne b_0,\ t=\pm1\}$.
It is countable, and $\{(J_0,X):J_0\in\cN_X\}$ is Borel, being a countable union of closed sets.

\subsection{The excitation lift and criticality}

Theorem~\ref{thm:lift} constructs a probability measure $\Pall$ on
\[
\R^E\times\Sigma\times\R^E\times\cD^E\times\prod_{b_0\in E}\cX^{(b_0)},\qquad\text{with coordinates }(J,\sigma,f,\Gamma,(X^{(b_0)})_{b_0}),
\]
as a weak limit along a further subsequence of $(L_k)$. For each $b_0$ we write
\begin{itemize}
\item $R_{b_0}:=\Law(\Jch,X^{(b_0)})$, and $R_{\Jch}:=R_{b_0}(dX\mid\Jch)$ for a regular conditional law ($\cX$ is Polish);
\item $\Pflex:=\Law(J,\sigma,f)$, which does not depend on $b_0$.
\end{itemize}

For $X\in\cX$, $s\in\{\pm1\}$ and $s(J'-\Jc)>0$, $\cB_X^s(J')$ is as in Definition~\ref{def:D1}, and
\[
\ell^s(X):=\sup\{a>0:\dbar\cB_X^s(\Jc+sa)>0\},\qquad\sup\emptyset:=0.
\]
By Lemma~\ref{lem:alg}(iii), $b_0$ is $\sigma$-critical at $(J_0,X)$ in the sense of Definition~\ref{def:D1} if and only if $\ell^{s(J_0,X)}(X)>0$.
For $J'\notin\cN_X$ and $X$ satisfying (R3) below, $\cB_X^{s(J',X)}(J')=\{b\ne b_0:b_0\in\Up_\Gamma(J',X)(b)\}$ is the set of edges whose critical contour contains $b_0$ (Theorem~\ref{thm:lift}(v)).

\subsection{The flexibility functional and per-atom invariants}\label{sec:invdefs}

\begin{itemize}
\item $h(x):=1-e^{-x}$ for $x\in[0,\infty)$; $h$ is strictly increasing and $0\le h<1$.
\item $\mst(f):=\limsup_n|E_n|^{-1}\sum_{b\in E_n}h(f_b)$ for $f\in[0,\infty)^E$. Then $\mst\in[0,1]$ is Borel and $\mst\circ\theta_v=\mst$, because $|\sum_{E_n}h((\theta_vf)_b)-\sum_{E_n}h(f_b)|\le|E_n\triangle(E_n-v)|=O(n^{d-1})$.
\item Under $\Pflex$, $f\in[0,\infty)^E$ almost surely and $\Pflex$ is $\theta_v$-invariant (Theorem~\ref{thm:lift}(vi),(viii)).
\item $\cM(dJ,d\sigma):=\int\mst(f)\,\Pflex(dJ,d\sigma,df)$. Since $\mst\le1$, $\cM\le\kappa$.
\item $\kappa_J$ and $\mu_J$ are disintegrations of $\kappa$ and $\cM$ over $\nu^E$ (Proposition~\ref{prop:inv}(a)); $\gamma$ is any version of $\E_{\Pflex}[\mst(f)\mid J,\sigma]$.
\item For an atom $\sigma$ of $\kappa_J$ (that is, $\kappa_J(\{\sigma\})>0$): $\gbar(J,\sigma):=\mu_J(\{\sigma\})/\kappa_J(\{\sigma\})$, which equals $\gamma(J,\sigma)$ by Proposition~\ref{prop:inv}(b).
\item $\Lambda_J:=\sum_{\sigma:\kappa_J(\{\sigma\})>0}\kappa_J(\{\sigma\})\,\delta_{\gbar(J,\sigma)}$, a measure on $[0,1]$ of mass $\kappa_J(\text{atoms})\le1$.
\item $W_J:=\sum_{\sigma:\kappa_J(\{\sigma\})>0}\kappa_J(\{\sigma\})\,\delta_{\kappa_J(\{\sigma\})}$, a measure on $(0,1]$.
\end{itemize}

\section{Exact one-bond structure in finite volume}\label{sec:fv}

\begin{proposition}[One-bond structure]\label{prop:fv}
Assume \Hz. Fix $b_0$ and $L\ge L(b_0)$.
\begin{enumerate}
\item[(0)] There is an event $\Omega_L(b_0)$, depending only on $\Jch$ and of full $\nu^{E\setminus\{b_0\}}$-measure, on which every minimization of $H'_L$ over a nonempty set of configurations has a unique minimizer up to a global flip. For every $b\ne b_0$ the four classes $\{\tau_{b_0}=u,\ \tau_b=\pm1\}$ are nonempty.
\end{enumerate}
On $\Omega_L(b_0)$, for every $J_0\notin\cN_{X_L}$, with $s:=\sgn(J_0-\Jc)$:
\begin{enumerate}
\item[(a)] the ground state is $\xi^s$, so $\sigma_L=\sigma^s$ and $(\sigma_L)_{b_0}=s$;
\item[(b)] $f_L(b_0)=|J_0-\Jc|$ and $\Gamma_L(b_0)=\sigma^+\sd\sigma^-$;
\item[(c)] $f_L(b)=\min(\rho_b^s,\chi_b^s+sJ_0)$ for $b\ne b_0$;
\item[(d)] $\Gamma_L(b)=\Gamma_b^{\chi s}$ if $\chi_b^s+sJ_0<\rho_b^s$, and $\Gamma_L(b)=\Gamma_b^{\rho s}$ if $\chi_b^s+sJ_0>\rho_b^s$. Moreover $b_0\in\Gamma_b^{\chi t}$, $b_0\notin\Gamma_b^{\rho t}$ and $b\in\Gamma_b^{\rho t}\cap\Gamma_b^{\chi t}$. Hence $b_0\in\Gamma_L(b)$ if and only if $\chi_b^s+sJ_0<\rho_b^s$;
\item[(e)] $|\Jc|\le\Jub$, $\rho_b^t>0$ and $\chi_b^t\ge-t\Jc$; if moreover $L\ge L(b)$, then $\rho_b^t\le U_{z(b)}$ and $\chi_b^t\le-t\Jc+U_{z(b)}\le\Jub+U_{z(b)}$;
\item[(f)] for $b\in(\sigma^+\sd\sigma^-)\setminus\{b_0\}$: $\xi_b^{t,-t}=\xi^{-t}$, hence $\chi_b^t=-t\Jc$ and $\Gamma_b^{\chi t}=\sigma^+\sd\sigma^-$. For $b\notin\sigma^+\sd\sigma^-$: $\chi_b^t>-t\Jc$.
\end{enumerate}
Consequently $(\sigma_L,f_L,\Gamma_L)=\Up(J_0,X_L)$ in every coordinate $b\in E_L^*$.
\end{proposition}

\begin{proof}
(0) \emph{Uniqueness.} Distinct configurations modulo flip, $s\ne s'$, differ exactly on a cut $\partial_LS$ with $|\partial_LS|\ge2$, hence on some edge $\varepsilon\ne b_0$. Then $H'_L(s)-H'_L(s')=-2\sum_{e\in\partial_LS\setminus\{b_0\}}J_e\tau_e(s)$. Conditionally on all other couplings this is a nonconstant affine function of the atomless variable $J_\varepsilon$, so it vanishes with probability $0$. There are finitely many pairs, so almost surely all values of $H'_L$ are distinct, and every minimum over a nonempty set is attained once.

\emph{Nonemptiness.} Reversing the spin at $z(b)$ changes $\tau_b$ and not $\tau_{b_0}$, since $z(b)\notin b_0$. Pick $w\in b_0\setminus b$ (either endpoint if $b\cap b_0=\emptyset$, the other endpoint if $b$ and $b_0$ share one). Reversing $w$ changes $\tau_{b_0}$ and not $\tau_b$, since $w\notin b$. Starting from any configuration, these reversals reach all four sign combinations.

(a) On class $t$ the minimum of $H_L$ is $-J_0t+M^t$, attained only at $\xi^t$. Since $-J_0+M^+<J_0+M^-$ if and only if $J_0>\Jc$, for $J_0\ne\Jc$ the unique ground state is $\xi^s$.

(b) The configurations with $\tau_{b_0}$ reversed relative to $\xi^s$ form class $-s$. So $2f_L(b_0)=(sJ_0+M^{-s})-(-sJ_0+M^s)=2sJ_0-2s\Jc=2|J_0-\Jc|$, with minimizer $\xi^{-s}$. Hence $\Gamma_L(b_0)=\tau(\xi^{-s})\sd\tau(\xi^s)=\sigma^+\sd\sigma^-$.

(c) The set $\{\tau_b\ne\tau_b(\xi^s)\}$ is the disjoint union over $u$ of $\{\tau_{b_0}=u,\ \tau_b=-\tau_b(\xi^s)\}$, on which $H_L=-J_0u+H'_L$ has minimum $-J_0u+M_b^{s,u}$. Therefore $2f_L(b)=\min(M_b^{s,s}-M^s,\ 2sJ_0+M_b^{s,-s}-M^s)=2\min(\rho_b^s,\chi_b^s+sJ_0)$.

(d) When the two branch values differ, the overall minimizer is the (unique) minimizer of the strictly smaller branch. $b_0\in\Gamma_b^{\chi t}$ because $\tau_{b_0}(\xi_b^{t,-t})=-t\ne t=\tau_{b_0}(\xi^t)$; likewise $b_0\notin\Gamma_b^{\rho t}$. And $b$ lies in both by the constraint $\tau_b=-\tau_b(\xi^t)$.

(e) \emph{Bound on $\Jc$.} $\xi^+$ with $x_0$ reversed lies in class $-$, and its $H'_L$-cost is $2\sum_{e\ni x_0,e\ne b_0}J_e\tau_e(\xi^+)\le2S_{x_0}$; so $M^-\le M^++2S_{x_0}$, that is, $\Jc\ge-S_{x_0}$. Symmetrically, starting from $\xi^-$, $M^+\le M^-+2S_{x_0}$, that is, $\Jc\le S_{x_0}$. The same holds with $y_0$, so $|\Jc|\le\Jub$.

\emph{Bound on $\rho$.} Here $L\ge L(b)$, so the torus star of $z:=z(b)$ is its $\Z^d$ star. Reverse $z$ in $\xi^t$. The result stays in class $t$, has $\tau_b$ reversed, and costs at most $2U_z$, so $M_b^{t,t}\le M^t+2U_z$. Also $M_b^{t,t}>M^t$: its minimizer is in class $t$ and differs from $\xi^t$, and minimizers are unique.

\emph{Lower bound on $\chi$.} The $\chi$-set lies inside class $-t$, so $M_b^{t,-t}\ge M^{-t}$, that is, $\chi_b^t\ge\frac12(M^{-t}-M^t)=-t\Jc$.

\emph{Upper bound on $\chi$} (again with $L\ge L(b)$). If $\tau_b(\xi^{-t})\ne\tau_b(\xi^t)$, then $\xi^{-t}$ is admissible and $M_b^{t,-t}\le M^{-t}$. Otherwise reversing $z$ in $\xi^{-t}$ gives an admissible configuration of class $-t$ of cost at most $2U_z$, so $M_b^{t,-t}\le M^{-t}+2U_z$. Either way $\chi_b^t\le-t\Jc+U_z\le\Jub+U_z$.

(f) If $b\in(\sigma^+\sd\sigma^-)\setminus\{b_0\}$, then $\xi^{-t}$ is admissible for $M_b^{t,-t}$ and minimizes $H'_L$ over all of class $-t$, so it is the unique minimizer. This gives $M_b^{t,-t}=M^{-t}$, $\chi_b^t=-t\Jc$ and $\Gamma_b^{\chi t}=\sigma^+\sd\sigma^-$. If $b\notin\sigma^+\sd\sigma^-$, then $\xi^{-t}$ is not admissible, and by uniqueness $M_b^{t,-t}>M^{-t}$.

The last sentence holds because for $J_0\notin\cN_{X_L}$ we have $s(J_0,X_L)=\sgn(J_0-\Jc)$ and no branch tie occurs.
\end{proof}

\begin{lemma}[Algebra of the lift]\label{lem:alg}
Let $X\in\cX$ be arbitrary and $s\in\{\pm1\}$, and for $u>0$ put $J'(u):=\Jc+su$. For $b\ne b_0$ put $\varphi_b(u):=\min(\rho_b^s,\chi_b^s+s\Jc+u)$, which equals $\Up_f(J'(u),X)_b$, and $B(u):=\cB_X^s(J'(u))$. For $0<u_0<u_1$:
\begin{enumerate}
\item[(i)] \textup{(nesting)} $B(u_1)\subseteq B(u_0)$;
\item[(ii)] $0\le\varphi_b(u_1)-\varphi_b(u_0)\le u_1-u_0$ for all $b$, with equality $\varphi_b(u_1)-\varphi_b(u_0)=u_1-u_0$ for $b\in B(u_1)$ and $=0$ for $b\notin B(u_0)$; also $\Up_f(J'(u),X)_{b_0}=u$;
\item[(iii)] $u\mapsto\dbar B(u)$ is nonincreasing; $\ell^s(X)>0$ if and only if some nonempty open $U\subseteq\{J':s(J'-\Jc)>0\}$ has $\dbar\cB_X^s>0$ on $U$; and in that case $\dbar\cB_X^s(J')>0$ for every $J'$ with $0<s(J'-\Jc)<\ell^s(X)$;
\item[(iv)] with $A_b:=\chi_b^s+s\Jc+u_1$ and $\delta:=u_1-u_0$: $\varphi_b(u_0)=\min(\varphi_b(u_1),A_b-\delta)$;
\item[(v)] $\ell^s(X)=\sup\{a\in\Q_{>0}:\dbar B(a)>0\}$, and $X\mapsto\ell^s(X)$ is Borel.
\end{enumerate}
\end{lemma}

Part~(i) is the nesting of \cite[Lemma~6.2, p.~23]{NS22}; part~(ii) is to be compared with \cite[Lemma~2.6, p.~8]{NS22} and \cite[Lemma~2.3, p.~10]{NS26}: here the flexibility of $b$ moves by exactly the increment of the coupling of $b_0$ when $b_0$ lies on the critical contour of $b$ at the larger distance from $\Jc$, by nothing when it does not at the smaller distance, and by an amount in between otherwise.

\begin{proof}
(i) $\chi_b^s+s\Jc+u$ increases in $u$.
(ii) $\min(c,x)$ is nondecreasing and $1$-Lipschitz in $x$. If $b\in B(u_1)\subseteq B(u_0)$, both values are on the affine branch. If $b\notin B(u_0)$, both equal $\rho_b^s$.
(iii) Monotonicity follows from (i). If $\ell^s>0$, take $U=\Jc+s(0,\ell^s)$: for $a\in(0,\ell^s)$ the supremum gives $a'\in(a,\ell^s]$ with $\dbar B(a')>0$, and $B(a)\supseteq B(a')$. Conversely, $J'\in U$ gives $a=s(J'-\Jc)>0$ with $\dbar B(a)>0$.
(iv) $\min(\rho,\chi+s\Jc+u_1,\chi+s\Jc+u_1-\delta)=\min(\rho,\chi+s\Jc+u_0)$.
(v) If $\dbar B(a)>0$ then every rational in $(0,a)$ also has it. For each rational $a$, $|B(a)\cap E_n|$ is a finite sum of indicators of Borel sets, and limsups and countable suprema of Borel functions are Borel.
\end{proof}

\section{The one-bond excitation lift}\label{sec:lift}

\begin{theorem}[One-bond excitation lift]\label{thm:lift}
Assume \Hz. Let $\kappa$ be the limit along $(L_k)$. For $L\ge3$ put
\[
Y_L:=\bigl(J,\sigma_L,f_L,\Gamma_L,(X_L^{(b_0)})_{b_0\in E}\bigr).
\]
Along a further subsequence, $\Law(Y_L)$ converges weakly to a probability measure $\Pall$, under which the following hold.
\begin{enumerate}
\item[(i)] $\Law(J,\sigma)=\kappa$.
\item[(ii)] \emph{Product structure.} For every $b_0$, $J_0=J_{b_0}$ is independent of $(\Jch,X^{(b_0)})$, so $\Law(J_0,\Jch,X^{(b_0)})=\nu\otimes R_{b_0}$.
\item[(iii)] \emph{Closed relations.} For every $b_0$, almost surely, for all $b\ne b_0$ and $t=\pm1$:
\begin{itemize}
\item[(R1)] $\sigma^t_{b_0}=t$;
\item[(R2)] $|\Jc|\le\Jub$, $0\le\rho_b^t\le U_{z(b)}$, and $-t\Jc\le\chi_b^t\le-t\Jc+U_{z(b)}$;
\item[(R3)] $b_0\in\Gamma_b^{\chi t}$, $b_0\notin\Gamma_b^{\rho t}$, and $b\in\Gamma_b^{\rho t}\cap\Gamma_b^{\chi t}$;
\item[(R4)] if $b\in\sigma^+\sd\sigma^-$, then $\chi_b^t=-t\Jc$ and $\Gamma_b^{\chi t}=\sigma^+\sd\sigma^-$.
\end{itemize}
\item[(iv)] \emph{Continuous mapping.} For every $b_0$, $(\sigma,f,\Gamma)=\Up^{(b_0)}(J_0,X^{(b_0)})$ almost surely. Every coordinate of $\Up$ is continuous at each $(J_0,X)$ with $J_0\notin\cN_X$, so the discontinuity set of $\Up$ is contained in $\{J_0=\Jc\}\cup\bigcup_{b,t}\{J_0=t(\rho_b^t-\chi_b^t)\}$; for fixed $X$ this is a countable set of $J_0$, and the set is $(\nu\otimes R_{b_0})$-null.
\item[(v)] \emph{Identity.} If $X$ satisfies (R3) and $J'\notin\cN_X$, then $\{b\ne b_0:b_0\in\Up_\Gamma(J',X)(b)\}=\cB_X^{s(J',X)}(J')$. In particular, almost surely $\cB_X^s(J_0)=\{b\ne b_0:b_0\in\Gamma_b\}$ at the actual coupling, with $s=s(J_0,X)$.
\item[(vi)] \emph{Translation invariance.} $\Law(J,\sigma,f,\Gamma)$ is $\theta_v$-invariant for every $v\in\Z^d$, where $\theta_v$ acts on contour fields by $(\theta_v\Gamma)_e:=\Gamma_{e-v}+v$; hence so are $\kappa$ and $\Pflex$.
\item[(vii)] \emph{Conditional law.} For every $b_0$ the kernel $\ka^{(b_0)}_J:=R_{\Jch}\circ\Up_\sigma(J_0,\cdot)^{-1}$ is a version of $\kappa_J$. For $\nu^{E\setminus\{b_0\}}$-almost every $\Jch$, $R_{\Jch}$ satisfies (R1)--(R4) almost surely, and for such $\Jch$, every $\sigma_1$ with $(\sigma_1)_{b_0}=+1$ and every $J_0$,
\[
\ka_{(J_0,\Jch)}(\{\sigma_1\})=R_{\Jch}(\sigma^+=\sigma_1,\ \Jc\le J_0);
\]
for $(\sigma_1)_{b_0}=-1$, $\ka_{(J_0,\Jch)}(\{\sigma_1\})=R_{\Jch}(\sigma^-=\sigma_1,\ \Jc>J_0)$.
\item[(viii)] For every $b\in E$: $f_b\ge0$ almost surely and $\Pall(f_b=0)=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Tightness.} Every coordinate of $Y_L$ is tight uniformly in $L$:
\begin{itemize}
\item $J$ has the fixed law $\nu^E$;
\item $\sigma_L$, $\Gamma_L$, $\sigma^\pm$ and the contours take values in compact spaces;
\item for $L\ge L(b)$ and any endpoint $x$ of $b$, $0\le f_L(b)\le U_x$ (reverse $x$);
\item for $L\ge\max(L(b_0),L(b))$, $|\Jc|\le\Jub$, $0<\rho_b^t\le U_{z(b)}$ and $-\Jub\le\chi_b^t\le\Jub+U_{z(b)}$ (Proposition~\ref{prop:fv}(e)).
\end{itemize}
Each of these bounds is a fixed function of finitely many couplings, with a law that does not depend on $L$; the finitely many smaller values of $L$ do not affect tightness, since each single coordinate is tight.
A countable product of uniformly tight families is tight: choose compacts $K_i$ with $\Pp(i\text{-th coordinate}\notin K_i)<\varepsilon2^{-i}$ and use Tychonoff's theorem.
By Prokhorov's theorem \cite[Thm.~5.1, p.~59]{B99} a further subsequence converges. (i) follows by projection.

(ii) At each $L$, $X_L^{(b_0)}$ is a measurable function of $\Jch$, and $J_0$ is independent of $\Jch$ under $\nu^E$. Hence $\Law(J_0,\Jch,X_L)=\nu\otimes\Law(\Jch,X_L)$. Along the subsequence $\Law(\Jch,X_L)\Rightarrow R_{b_0}$, and products of weakly convergent sequences converge to the product \cite[Thm.~2.8(ii), p.~23]{B99}. So the limit is $\nu\otimes R_{b_0}$.

(iii) Each relation involves finitely many coordinates and defines a closed set: in (R2), $U_{z(b)}$ and $\Jub$ are continuous in $J$; in (R4), the set is the union of the clopen set $\{\sigma^+_b=\sigma^-_b\}$ with the closed set $\{\chi_b^t+t\Jc=0\}\cap\{\Gamma_b^{\chi t}=\sigma^+\sd\sigma^-\}$, since $\sd$ is continuous and the diagonal of $\cD$ is closed.
By Proposition~\ref{prop:fv} each relation has probability $1$ for $L\ge\max(L(b_0),L(b))$. The portmanteau theorem \cite[Thm.~2.1(iii), p.~16]{B99} gives $\Pall(C)\ge\limsup_L\Pp(Y_L\in C)=1$. There are countably many relations.

(iv) \emph{Continuity of $\Up$.} Fix $(J_0,X)$ with $J_0\notin\cN_X$. Since $J_0\ne\Jc$ and $\Jc$ is a coordinate, $s(\cdot,\cdot)$ is constant near $(J_0,X)$. Then $\sigma^s$ is a coordinate projection; $|J_0-\Jc|$ is continuous; for each $b$, $\min(\rho_b^s,\chi_b^s+sJ_0)$ is continuous; $\sigma^+\sd\sigma^-$ is continuous; and since $J_0\ne s(\rho_b^s-\chi_b^s)$, the strict inequality between the two branches persists nearby, so $\Up_\Gamma(\cdot)(b)$ is locally a fixed coordinate, $\Gamma_b^{\chi s}$ or $\Gamma_b^{\rho s}$.
In the product topology a map is continuous if and only if every coordinate is, which gives the stated inclusion.
Under $\nu\otimes R_{b_0}$, Fubini's theorem gives $(\nu\otimes R_{b_0})(J_0\in\cN_X)=\int\nu(\cN_X)\,R_{b_0}(d\Jch,dX)=0$, because $\cN_X$ is countable and $\nu$ is atomless.

\emph{Equality in the limit.} Fix a finite $F\subset E$ and let $\Up_F(J_0,X):=\Up(J_0,X)|_F$. For $L\ge L_F$ (with $F\subseteq E_L^*$), Proposition~\ref{prop:fv} gives $Y_L|_F=\Up_F(J_0,X_L)$ almost surely, because $J_0$ is independent of $X_L$ and $\cN_{X_L}$ is countable, so $J_0\notin\cN_{X_L}$ almost surely.
The map $(y,J_0,X)\mapsto(y|_F,\Up_F(J_0,X))$ is continuous off the $\Pall$-null set $\{J_0\in\cN_X\}$. By the mapping theorem \cite[Thm.~2.7, p.~21]{B99} the laws of the pairs converge. At finite $L$ they are carried by the closed diagonal, so the limit is too (portmanteau). Taking all finite $F$ gives $(\sigma,f,\Gamma)=\Up(J_0,X)$ almost surely.

(v) Under (R3), for $J'\notin\cN_X$ the selected contour contains $b_0$ if and only if the $\chi$-branch is selected, that is, if and only if $\chi_b^{s'}+s'J'<\rho_b^{s'}$ with $s'=s(J',X)$. Apply this at $J'=J_0$, which is almost surely not in $\cN_X$, using (iv).

(vi) Let $\psi$ be bounded, continuous and local, depending on the coordinates of $(J,\sigma,f,\Gamma)$ in a finite set $F$. Take $L$ so large that $F\cup(F+v)\subseteq E(T_L)$ at distance at least $|v|_\infty+1$ from the complement of $T_L$. The torus translation by $v$ preserves the law of $(J^{(L)},s_L,f_L,\Gamma_L)$: the couplings are i.i.d., and the ground state, the flexibilities and the critical contours are equivariant under graph automorphisms and almost surely unique. On such $F$ it acts on the transported objects as $\theta_v$. Hence $\E\psi(\theta_vY_L)=\E\psi(Y_L)$ for $L$ large, and in the limit $\E\psi\circ\theta_v=\E\psi$ under $\Pall$. Local bounded continuous functions determine laws on the product space.

(vii) For bounded measurable $\phi(J_0,\Jch)$ and $\psi(X)$, (ii) gives
\[
\E[\phi(J)\psi(X^{(b_0)})]=\int\nu(dJ_0)\,\nu^{E\setminus\{b_0\}}(d\Jch)\,R_{\Jch}(dX)\,\phi(J_0,\Jch)\psi(X).
\]
So $R_{\Jch}$ is a conditional law of $X$ given $J$. By (iv), $\sigma=\Up_\sigma(J_0,X)$ almost surely, hence for bounded measurable $g$ on $\Sigma$, $\E[g(\sigma)\mid J]=\int R_{\Jch}(dX)\,g(\Up_\sigma(J_0,X))$ almost surely. The right side is jointly measurable in $J$, so $\ka$ is a version of $\kappa_J$. The relations (R1)--(R4) hold $R_{b_0}$-almost surely, hence $R_{\Jch}$-almost surely for almost every $\Jch$.
For the formula: $\Up_\sigma(J_0,X)=\sigma_1$ if and only if ($\Jc\le J_0$ and $\sigma^+=\sigma_1$) or ($\Jc>J_0$ and $\sigma^-=\sigma_1$). If $(\sigma_1)_{b_0}=+1$, the second alternative is impossible by (R1). The case $-1$ is the mirror image.

(viii) Apply (iv) with $b_0:=b$: $f_b=|J_b-\Jc^{(b)}|$, where $\Jc^{(b)}$ is a coordinate of $X^{(b)}$ and $J_b$ is independent of it by (ii). Hence $f_b\ge0$ and $\Pp(f_b=0)=\int\nu(\{x\})\,\Pp(\Jc^{(b)}\in dx)=0$.
\end{proof}

\begin{remark}\label{rem:lift}
(a) Theorem~\ref{thm:A} uses only the data $(\Jc,\sigma^\pm,\rho,\chi)$. Any subsequential limit of these data extends, along a further subsequence, to a $\Pall$ with the same marginal, so the theorem holds for every such limit.
(b) Theorem~\ref{thm:lift} provides the one-bond properties of infinite-volume critical contours and flexibilities used below, compare \cite[Lemma~3.1, p.~11]{NS22}: the one-bond structure is built into the finite-volume data, and only closed relations are passed to the limit.
(c) The independence in (ii) is the excitation-metastate independence of a coupling and its transition value in \cite[\S5, p.~14]{NS01}, specialised to one bond.
\end{remark}

\section{Per-atom invariants}\label{sec:inv}

The measure-theoretic facts used here are collected in Lemma~\ref{lem:mt}: joint measurability of $(J,\sigma)\mapsto k_J(\{\sigma\})$ for a kernel $k$, uniqueness of disintegrations, and ergodicity of $\nu^E$ under $\theta_{e_1}$.

\begin{proposition}[Per-atom invariance]\label{prop:inv}
Assume \Hz\ and fix $\Pall$ as in Theorem~\ref{thm:lift}.
\begin{enumerate}
\item[(a)] For every $b_0$ the lift kernels $\ka^{(b_0)}_J$ (Theorem~\ref{thm:lift}(vii)) and
\[
\mut^{(b_0)}_J(\cdot):=\int R_{\Jch}(dX)\,\mst(\Up_f(J_0,X))\,\1\{\Up_\sigma(J_0,X)\in\cdot\}
\]
disintegrate $\kappa$ and $\cM$ over $\nu^E$, and $\mut^{(b_0)}_J\le\ka^{(b_0)}_J$. Fix a reference edge $b_{\mathrm{ref}}$ and set $\kappa_J:=\ka^{(b_{\mathrm{ref}})}_J$ and $\mu_J:=\mut^{(b_{\mathrm{ref}})}_J$. For every $b_0$, $\ka^{(b_0)}_J=\kappa_J$ and $\mut^{(b_0)}_J=\mu_J$ for $\nu^E$-almost every $J$.
\item[(b)] For every version $\gamma$ of $\E_{\Pflex}[\mst(f)\mid J,\sigma]$, for $\nu^E$-almost every $J$, $\gamma(J,\sigma)=\gbar(J,\sigma)=\mu_J(\{\sigma\})/\kappa_J(\{\sigma\})$ for every atom $\sigma$ of $\kappa_J$.
\item[(c)] For every $v\in\Z^d$, for $\nu^E$-almost every $J$: $\kappa_{\theta_vJ}=(\theta_v)_*\kappa_J$ and $\mu_{\theta_vJ}=(\theta_v)_*\mu_J$. Hence $\gbar(\theta_vJ,\theta_v\sigma)=\gbar(J,\sigma)$ for every atom $\sigma$, $\Lambda_{\theta_vJ}=\Lambda_J$ and $W_{\theta_vJ}=W_J$.
\item[(d)] $J\mapsto\Lambda_J(A)$ and $J\mapsto W_J(A)$ are Borel for Borel $A$, and there are deterministic finite measures $\Lambda$ on $[0,1]$ and $W$ on $(0,1]$ with $\Lambda_J=\Lambda$ and $W_J=W$ for $\nu^E$-almost every $J$.
\item[(e)] Let $\cW:=\{w:W(\{w\})>0\}$. For $\nu^E$-almost every $J$ the set of atom weights of $\kappa_J$ is exactly $\cW$, and each $w\in\cW$ is the weight of exactly $n_w:=W(\{w\})/w\in\N$ atoms. Moreover $\sum_{w\in\cW}w\le1$, $\cW\cap[\varepsilon,1]$ is finite for every $\varepsilon>0$, and $\cW\cup\{0\}$ is closed. The set $\cL:=\{x:\Lambda(\{x\})>0\}$ of atoms of $\Lambda$ is countable.
\item[(f)] For every $b_0$ and $\nu^{E\setminus\{b_0\}}$-almost every $\Jch$: for $\nu$-almost every $J_0$, $\tilde\Lambda_{(J_0,\Jch)}=\Lambda$ and $\tilde W_{(J_0,\Jch)}=W$, where $\tilde\Lambda$ and $\tilde W$ are built from $\ka^{(b_0)}$ and $\mut^{(b_0)}$ by the formulas of Section~\ref{sec:invdefs}.
\end{enumerate}
\end{proposition}

The argument for (d) is that of \cite[Lemma~7.2, p.~26]{NS22}, applied to the per-atom quantities.

\begin{proof}
(a) For $\ka$ see Theorem~\ref{thm:lift}(vii). For $\mut$, Theorem~\ref{thm:lift}(ii) and (iv) give
\[
\begin{aligned}
\int\nu^E(dJ)\int\mut_J(d\sigma)\,\phi(J,\sigma)&=\int\nu^E(dJ)\int R_{\Jch}(dX)\,\mst(\Up_f(J_0,X))\,\phi(J,\Up_\sigma(J_0,X))\\
&=\E^{\Pall}[\mst(f)\phi(J,\sigma)]=\int\phi\,d\cM .
\end{aligned}
\]
Measurability in $J$ holds because the integrand is jointly Borel. $\mut\le\ka$ because $\mst\le1$. Agreement across $b_0$ follows from Lemma~\ref{lem:mt}(b).

(b) By the definition of conditional expectation, $\E[\mst(f)\phi(J,\sigma)]=\E[\gamma(J,\sigma)\phi(J,\sigma)]$ for bounded Borel $\phi$. So $J\mapsto\gamma(J,\cdot)\kappa_J$ is another disintegration of $\cM$, and by Lemma~\ref{lem:mt}(b), $\mu_J=\gamma(J,\cdot)\kappa_J$ for almost every $J$. Evaluate at an atom.

(c) $\kappa$ is $\theta_v$-invariant (Theorem~\ref{thm:lift}(vi)), and $\cM$ is $\theta_v$-invariant because $\Pflex$ is and $\mst\circ\theta_v=\mst$. The kernel $J\mapsto(\theta_v)_*\kappa_{\theta_{-v}J}$ disintegrates $\kappa$ over $\nu^E$:
\[
\int\nu^E(dJ)\int\kappa_{\theta_{-v}J}(d\sigma)\,\phi(J,\theta_v\sigma)=\int\nu^E(dJ')\int\kappa_{J'}(d\sigma)\,\phi(\theta_vJ',\theta_v\sigma)=\int\phi\circ(\theta_v\times\theta_v)\,d\kappa=\int\phi\,d\kappa .
\]
By Lemma~\ref{lem:mt}(b), $\kappa_J=(\theta_v)_*\kappa_{\theta_{-v}J}$ almost everywhere, which is the claim after renaming. The same argument applies to $\mu$. On the full-measure set where both identities hold, the atoms of $\kappa_{\theta_vJ}$ are exactly the $\theta_v\sigma$ with $\sigma$ an atom of $\kappa_J$, with the same weights, and $\gbar(\theta_vJ,\theta_v\sigma)=\mu_J(\{\sigma\})/\kappa_J(\{\sigma\})$.

(d) $\Lambda_J(A)=\int\kappa_J(d\sigma)\,\1\{\kappa_J(\{\sigma\})>0\}\,\1_A(\mu_J(\{\sigma\})/\kappa_J(\{\sigma\}))$, with a jointly Borel integrand by Lemma~\ref{lem:mt}(a). The integral of a measurable kernel against a jointly measurable bounded function is measurable in $J$, and integrating over the countable atom set gives the sum of Section~\ref{sec:invdefs}; $W_J$ is handled in the same way.
By (c) and Lemma~\ref{lem:mt}(c), $\Lambda_J(A)$ is almost everywhere constant for each $A$ in the countable $\pi$-system consisting of $[0,1]$ and the rational subintervals. Fix $J^*$ in the common full-measure set and put $\Lambda:=\Lambda_{J^*}$. Two finite measures that agree on this $\pi$-system, which contains $[0,1]$, are equal, so $\Lambda_J=\Lambda$ almost everywhere. The same holds for $W$.

(e) For $J$ with $W_J=W$: $w$ is the weight of some atom if and only if $W_J(\{w\})=w\cdot\#\{\text{atoms of weight }w\}>0$. Then $\sum_{w\in\cW}w\le\sum_ww\,n_w=W((0,1])\le1$, so $\cW\cap[\varepsilon,1]$ has at most $1/\varepsilon$ points, and any accumulation point of $\cW$ is $0$. $\cL$ is countable because $\Lambda$ is finite.

(f) $\tilde\Lambda_J=\Lambda_J$ and $\tilde W_J=W_J$ whenever $\ka^{(b_0)}_J=\kappa_J$ and $\mut^{(b_0)}_J=\mu_J$, which holds almost everywhere by (a). Then use Fubini's theorem over $\nu^E=\nu\otimes\nu^{E\setminus\{b_0\}}$.
\end{proof}

\begin{remark}
Covariance is stated for the law $\Pflex$ of $(J,\sigma,f)$, which does not depend on $b_0$, rather than for a $b_0$-lift: a translation maps the lift of $b_0$ to the lift of $b_0+v$, so a single $b_0$-lift is not a covariant object, while every $b_0$-lift is a version of the disintegration of $\Pflex$ by (a).
\end{remark}

\section{Critical values on atoms are atomic}\label{sec:atomic}

From here on we assume \Hfs\ as well.

\paragraph{Good couplings, part 1.} For an edge $b_0$ let $\cJ_{b_0}$ be the set of $\Jch$ such that
\begin{itemize}
\item[(G1)] $R_{\Jch}$ is a probability measure on $\cX$ under which (R1)--(R4) hold almost surely;
\item[(G2)] for $\nu$-almost every $J_0$: $\tilde\Lambda_{(J_0,\Jch)}=\Lambda$ and $\tilde W_{(J_0,\Jch)}=W$.
\end{itemize}
By Theorem~\ref{thm:lift}(vii) and Proposition~\ref{prop:inv}(f), $\nu^{E\setminus\{b_0\}}(\cJ_{b_0})=1$.

\begin{proposition}[Critical values on atoms are atomic]\label{prop:atomic}
Assume \Hz\ and \Hfs. Let $\Jch\in\cJ_{b_0}$, let $\sigma_1\in\Sigma$ have $(\sigma_1)_{b_0}=+1$ and $R_{\Jch}(\sigma^+=\sigma_1)>0$, and put
\[
\mu_1:=R_{\Jch}(\sigma^+=\sigma_1,\ \Jc\in\cdot\,),\qquad w_1(t):=\mu_1((-\infty,t)).
\]
\begin{enumerate}
\item[(i)] For every $t$ that is not an atom of $\mu_1$, $\ka_{(t,\Jch)}(\{\sigma_1\})=w_1(t)$.
\item[(ii)] $w_1(t)\in\cW\cup\{0\}$ for every $t\in\R$.
\item[(iii)] If $\mu_1((-\infty,c])>0$, then $\mu_1$ restricted to $(c,\infty)$ is a finite sum of point masses.
\item[(iv)] $\mu_1$ is purely atomic.
\item[(v)] For every atom $c$ of $\mu_1$, $c':=\inf\{\text{atoms of }\mu_1\text{ in }(c,\infty)\}$ (with $\inf\emptyset=+\infty$) satisfies $c'>c$ and $\mu_1((c,c'))=0$.
\end{enumerate}
\emph{Mirror case} ($(\sigma_1)_{b_0}=-1$, $R_{\Jch}(\sigma^-=\sigma_1)>0$): put $\mu_1^-:=R_{\Jch}(\sigma^-=\sigma_1,\ \Jc\in\cdot\,)$. Then $\ka_{(t,\Jch)}(\{\sigma_1\})=\mu_1^-((t,\infty))$ for every $t$; this function is right-continuous and nonincreasing with values in $\cW\cup\{0\}$; $\mu_1^-$ is purely atomic; if $\mu_1^-([c,\infty))>0$, then $\mu_1^-$ has finitely many atoms in $(-\infty,c)$; and for an atom $c$, $c'':=\sup\{\text{atoms in }(-\infty,c)\}<c$ with $\mu_1^-((c'',c))=0$.
\end{proposition}

\begin{proof}
(i) By Theorem~\ref{thm:lift}(vii), $\ka_{(t,\Jch)}(\{\sigma_1\})=\mu_1((-\infty,t])=w_1(t)+\mu_1(\{t\})$.

(ii) By (G2), $\tilde W_{(t,\Jch)}=W$ for $\nu$-almost every $t$. $\mu_1$ has countably many atoms, a $\nu$-null set. So for $\nu$-almost every $t$: if $w_1(t)>0$, then $\sigma_1$ is an atom of $\ka_{(t,\Jch)}$ with weight $w_1(t)$, hence $\tilde W(\{w_1(t)\})\ge w_1(t)>0$, hence $w_1(t)\in\cW$.
The set $T:=\{t:w_1(t)\in\cW\cup\{0\}\}$ therefore has full $\nu$-measure. Since $\supp\nu=\R$, $T$ is dense: its complement is $\nu$-null and so contains no nonempty open interval.
$w_1$ is left-continuous and nondecreasing. For any $t$ pick $t_n\in T$ with $t_n\uparrow t$, $t_n<t$. Then $w_1(t_n)\to w_1(t)$, and $\cW\cup\{0\}$ is closed (Proposition~\ref{prop:inv}(e)), so $w_1(t)\in\cW\cup\{0\}$.

(iii) Let $\varepsilon:=\mu_1((-\infty,c])>0$. For $t>c$, $w_1(t)\ge\varepsilon$, so by (ii) and Proposition~\ref{prop:inv}(e), $w_1$ maps $(c,\infty)$ into the finite set $\cW\cap[\varepsilon,1]$. A nondecreasing function has interval level sets, so $(c,\infty)$ is the union of finitely many consecutive intervals $I_1,\dots,I_k$ on each of which $w_1$ is constant. For $p<q$ in one $I_j$, $\mu_1([p,q))=w_1(q)-w_1(p)=0$, so $\mu_1(\operatorname{int}I_j)=0$. Hence $\mu_1|_{(c,\infty)}$ is carried by the finitely many endpoints.

(iv) Let $a:=\inf\{t:w_1(t)>0\}\in[-\infty,\infty)$; the set is nonempty since $w_1(t)\to\mu_1(\R)>0$. For $t>a$, $w_1(t)>0$, so $\mu_1((-\infty,t])>0$, and by (iii) $\mu_1|_{(t,\infty)}$ is purely atomic. Taking $t=a+1/n$ (or $t=-n$ if $a=-\infty$) shows that $\mu_1|_{(a,\infty)}$ is purely atomic. If $a>-\infty$, then $\mu_1((-\infty,a))=w_1(a)=\lim_{t\uparrow a}w_1(t)=0$, and $\{a\}$ is at most one more atom.

(v) $\mu_1((-\infty,c])\ge\mu_1(\{c\})>0$, so by (iii) there are finitely many atoms above $c$. Then $c'>c$, and $\mu_1((c,c'))=0$ by (iv).

The mirror case follows by reversing the order of $\R$. Its formula for $\ka$ has no exceptional $t$, because at $J_0=\Jc$ the convention $s=+1$ selects $\sigma^+\ne\sigma_1$.
\end{proof}

Atoms of $\mu_1$ can accumulate only downward (at $a$). This makes the next critical value above an atom $c$ well defined, which in turn fixes the fibre in Lemma~\ref{lem:strict}.

\section{Ergodic limits and the strict motion of one atom}\label{sec:strict}

\subsection{Ergodic averages}

For $f\in[0,\infty)^E$, $n\ge1$ and $K\in\N$ put
\[
a_n(f):=\frac1{|E_n|}\sum_{b\in E_n}h(f_b),\qquad q_n^K(f):=\frac{|\{b\in E_n:f_b>K\}|}{|E_n|},\qquad r_n^K(f):=\frac{|\{b\in E_n:f_b\le1/K\}|}{|E_n|}.
\]
Let $\cG$ be the set of $f$ such that $a(f):=\lim_na_n(f)$, $q^K(f):=\lim_nq_n^K(f)$ and $r^K(f):=\lim_nr_n^K(f)$ exist for every $K\in\N$, and $\lim_Kq^K(f)=\lim_Kr^K(f)=0$.
$\cG$ is Borel, and on $\cG$, $\mst(f)=a(f)$.

The tool is the multiparameter pointwise ergodic theorem, which goes back to Wiener \cite{Wie39}; we prove the discrete form along cubes that we need in Appendix~\ref{app:ergodic} (Theorem~\ref{thm:ergodic}).

\begin{lemma}[Ergodic limits]\label{lem:erg}
Assume \Hz.
\begin{enumerate}
\item[(a)] $\Pflex(f\in\cG)=1$.
\item[(b)] Assume also \Hfs. For every $b_0$ and $\nu^{E\setminus\{b_0\}}$-almost every $\Jch$, the set of \emph{$\nu$-good} $J_0$, namely those with $R_{\Jch}(\Up_f(J_0,\cdot)\in\cG)=1$, has full $\nu$-measure and is therefore dense in $\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $b_i:=\{0,e_i\}$, $Q_n^{(i)}:=\{x\in Q_n:x+e_i\in Q_n\}$ and $F_i:=\phi(f_{b_i})$ for a bounded Borel $\phi$ on $[0,\infty)$. Since $(\theta_{-x}f)_{b_i}=f_{b_i+x}$,
\[
\sum_{b\in E_n}\phi(f_b)=\sum_{i=1}^d\sum_{x\in Q_n^{(i)}}F_i\circ\theta_{-x}.
\]
Also $|Q_n\setminus Q_n^{(i)}|=(2n+1)^{d-1}$, $Q_n=-Q_n$, and $|E_n|/(d|Q_n|)=2n/(2n+1)\to1$.
By Theorem~\ref{thm:ergodic}, applied to the $\theta$-invariant $\Pflex$ (Theorem~\ref{thm:lift}(vi)) and the bounded functions $F_i$, the averages $|E_n|^{-1}\sum_{E_n}\phi(f_b)$ converge almost surely. Take $\phi\in\{h\}\cup\{\1_{(K,\infty)},\1_{[0,1/K]}:K\in\N\}$, countably many functions.

Since $q_n^K$ and $r_n^K$ are nonincreasing in $K$ for each $n$, so are $q^K$ and $r^K$. By bounded convergence and translation invariance,
$\E q^K=\lim_n\E q_n^K=d^{-1}\sum_i\Pp(f_{b_i}>K)\to0$ as $K\to\infty$, because each $f_{b_i}$ is finite. Monotone convergence gives $\E[\lim_Kq^K]=0$, and $\lim_Kq^K\ge0$, so $\lim_Kq^K=0$ almost surely. Likewise $\E r^K\to d^{-1}\sum_i\Pp(f_{b_i}=0)=0$ by Theorem~\ref{thm:lift}(viii).

(b) By Theorem~\ref{thm:lift}(iv), $f=\Up_f(J_0,X^{(b_0)})$ almost surely, so $\Pall(\Up_f(J_0,X)\in\cG)=1$. Writing $\Pall=\nu(dJ_0)\,\nu^{E\setminus\{b_0\}}(d\Jch)\,R_{\Jch}(dX)$ on these coordinates and applying Fubini's theorem gives the claim. Density follows from $\supp\nu=\R$.
\end{proof}

\paragraph{Good couplings, part 2.} $\cJ'_{b_0}:=\cJ_{b_0}\cap\{\Jch:\text{(G3) }\nu\text{-almost every }J_0\text{ is }\nu\text{-good for }\Jch\}$. It has full measure.

\subsection{One atom moves strictly}

\begin{lemma}[Strict motion]\label{lem:strict}
Assume \Hz\ and \Hfs. Let $\Jch\in\cJ'_{b_0}$, let $\sigma_1$ have $(\sigma_1)_{b_0}=+1$ and $R_{\Jch}(\sigma^+=\sigma_1)>0$, and let $\mu_1$ be as in Proposition~\ref{prop:atomic}. Let $c$ be an atom of $\mu_1$ and $\delta>0$ with
\[
p:=R_{\Jch}(\sigma^+=\sigma_1,\ \Jc=c,\ \ell^+(X)>\delta)>0 .
\]
Let $c'$ be as in Proposition~\ref{prop:atomic}(v), $I:=(c,\min(c+\delta,c'))$ (nonempty and open), $\cF:=\{X:\sigma^+(X)=\sigma_1,\ \Jc(X)\le c\}$, and $w:=\mu_1((-\infty,c])=R_{\Jch}(\cF)$.
\begin{enumerate}
\item[(i)] For every $J_0\in I$: $\ka_{(J_0,\Jch)}(\{\sigma_1\})=w\ge p>0$; $R_{\Jch}(\{\Up_\sigma(J_0,\cdot)=\sigma_1\}\triangle\cF)=0$; and $s(J_0,X)=+1$ for every $X\in\cF$.
\item[(ii)] For every $J_0\in I$: $\mut_{(J_0,\Jch)}(\{\sigma_1\})=\int_\cF\mst(\Up_f(J_0,X))\,R_{\Jch}(dX)$. Hence the $\gbar$-value of the atom $\sigma_1$ is $\tilde g(J_0):=w^{-1}\int_\cF\mst(\Up_f(J_0,X))\,R_{\Jch}(dX)$, and $\tilde\Lambda_{(J_0,\Jch)}(\{\tilde g(J_0)\})\ge w$.
\item[(iii)] For every $X\in\cF$, $J_0\mapsto\mst(\Up_f(J_0,X))$ is nondecreasing on $I$.
\item[(iv)] If $J_0'\in I$ is $\nu$-good for $\Jch$ and $J_1\in I$ with $J_1>J_0'$, then $\tilde g(J_1)>\tilde g(J_0')$.
\item[(v)] $\tilde g$ is strictly increasing on $I$.
\end{enumerate}
\emph{Mirror case} ($(\sigma_1)_{b_0}=-1$): put $\cF^-:=\{\sigma^-=\sigma_1,\ \Jc\ge c\}$, $I^-:=(\max(c-\delta,c''),c)$, and use $p^-:=R_{\Jch}(\sigma^-=\sigma_1,\ \Jc=c,\ \ell^-(X)>\delta)>0$. The same statements hold with $\tilde g$ strictly decreasing on $I^-$.
\end{lemma}

\begin{proof}
(i) By Theorem~\ref{thm:lift}(vii) and (R1), $\{\Up_\sigma(J_0,\cdot)=\sigma_1\}=\{\sigma^+=\sigma_1,\ \Jc\le J_0\}$ up to an $R_{\Jch}$-null set. This differs from $\cF$ by $\{\sigma^+=\sigma_1,\ c<\Jc\le J_0\}$, of measure $\mu_1((c,J_0])\le\mu_1((c,c'))=0$, because $J_0<c'$. So the weight is $\mu_1((-\infty,c])=w\ge\mu_1(\{c\})\ge p$. For $X\in\cF$, $\Jc(X)\le c<J_0$.

(ii) This is the definition of $\mut$ with the fibre replaced by $\cF$, by (i). Since $\sigma_1$ is one atom carrying the value $\tilde g(J_0)$, $\tilde\Lambda(\{\tilde g(J_0)\})\ge\ka(\{\sigma_1\})=w$.

(iii) For $X\in\cF$ and $J_0<J_1$ in $I$, both lie on the $+$ side of $\Jc(X)$. By Lemma~\ref{lem:alg}(ii), $\Up_f(J_1,X)_b\ge\Up_f(J_0,X)_b$ for every $b$, including $b_0$, where $\Up_f=J-\Jc$. Since $h$ is increasing, $a_n(\Up_f(J_1,X))\ge a_n(\Up_f(J_0,X))$ for all $n$, and the limsups compare in the same way.

(iv) Put $\Delta:=J_1-J_0'>0$, $\cF_\delta:=\{X\in\cF:\Jc(X)=c,\ \ell^+(X)>\delta\}$, so that $R_{\Jch}(\cF_\delta)=p$, and $\cF_\delta^*:=\{X\in\cF_\delta:\Up_f(J_0',X)\in\cG\}$. Since $J_0'$ is $\nu$-good, $R_{\Jch}(\cF_\delta^*)=p$. Fix $X\in\cF_\delta^*$ and write $f':=\Up_f(J_0',X)$, $f'':=\Up_f(J_1,X)$ and $B:=\cB_X^+(J_1)$.
\begin{itemize}
\item $J_1-\Jc(X)=J_1-c<\delta<\ell^+(X)$, so $\dbar B>0$ by Lemma~\ref{lem:alg}(iii).
\item By Lemma~\ref{lem:alg}(i),(ii), $B\subseteq\cB_X^+(J_0')$, $f''_b=f'_b+\Delta$ on $B$, and $f''\ge f'$ everywhere.
\item For $b\in B$ with $f'_b\le K$: $h(f''_b)-h(f'_b)=e^{-f'_b}(1-e^{-\Delta})\ge c_K:=e^{-K}(1-e^{-\Delta})$.
\item So for every $n$,
\[
a_n(f'')\ge a_n(f')+c_K\frac{|\{b\in B\cap E_n:f'_b\le K\}|}{|E_n|}\ge a_n(f')-c_Kq_n^K(f')+c_K\frac{|B\cap E_n|}{|E_n|}.
\]
\item Since $f'\in\cG$, $x_n:=a_n(f')-c_Kq_n^K(f')$ converges to $\mst(f')-c_Kq^K(f')$. For a convergent sequence $x_n$, $\limsup(x_n+y_n)=\lim x_n+\limsup y_n$. Hence $\mst(f'')\ge\mst(f')+c_K(\dbar B-q^K(f'))$.
\item Since $q^K(f')\to0$ as $K\to\infty$ and $\dbar B>0$, some $K$ has $q^K(f')<\dbar B$, and then $\mst(f'')>\mst(f')$.
\end{itemize}
Thus $\mst(\Up_f(J_1,\cdot))-\mst(\Up_f(J_0',\cdot))$ is positive on $\cF_\delta^*$, which has $R_{\Jch}$-measure $p>0$, and nonnegative on $\cF$ by (iii). Integrating over $\cF$ and dividing by $w$ gives $\tilde g(J_1)>\tilde g(J_0')$.

(v) Let $J_0<J_1$ in $I$. By Lemma~\ref{lem:erg}(b) choose a $\nu$-good $J_0'\in(J_0,J_1)$. Then (iii), integrated over $\cF$, gives $\tilde g(J_0)\le\tilde g(J_0')$, and (iv) gives $\tilde g(J_0')<\tilde g(J_1)$.

For the mirror case take $J_1<J_0'$ in $I^-$, with $\Delta:=J_0'-J_1$ and $B:=\cB_X^-(J_1)$. The flexibilities rise as $J_0$ decreases away from $\Jc=c$, and $c-J_1<\delta<\ell^-(X)$.
\end{proof}

\begin{remark}[A limit is needed at the lower point]\label{rem:limsup}
The step $\mst(f'')>\mst(f')$ uses that the averages of $f'$ converge; the upper limits alone do not suffice.
Take scales $n_1<n_2<\cdots$ with $|E_{n_{k-1}}|/|E_{n_k}|\to0$ and shells $S_k:=E_{n_k}\setminus E_{n_{k-1}}$; let $h(f'_b)=3/4$ on $S_k$ for even $k$ and $h(f'_b)=1/4$ on $S_k$ for odd $k$, so that $a_{n_k}(f')$ tends to $3/4$ along even $k$ and to $1/4$ along odd $k$, and $\mst(f')=3/4$.
Let $B:=\bigcup_{k\text{ odd}}S_k$, so $\dbar B=1$, and $f'':=f'+\Delta\1_B$ with $0<\Delta<\ln3$. Along odd $k$, $a_{n_k}(f'')\to1-\frac34e^{-\Delta}<\frac34$; along even $k$ it stays $3/4$. So $\mst(f'')=\mst(f')=3/4$, although $f''\ge f'$ and $f''-f'=\Delta$ on a set of upper density $1$.
This configuration is compatible with Lemma~\ref{lem:alg} (take $\rho_b$ large for all $b$ and $\cB_X^+(J_0')=\cB_X^+(J_1)=B$). The ergodic theorem excludes it only $\Pflex$-almost surely, that is, at a $\nu$-good $J_0'$ for $R_{\Jch}$-almost every $X$. The exceptional set of $X$ depends on $J_0'$, which is why $J_0'$ is fixed first and the integral over $X$ is taken afterwards; no simultaneous limit at all $J_0\in I$ is claimed or needed.
\end{remark}

\section{Proofs of Theorem~A and Corollary~B}\label{sec:proofA}

\begin{lemma}[The first kind implies $\sigma$-criticality]\label{lem:firstkind}
Assume \Hz. $\Pall$-almost surely, for every $b_0$, with $X=X^{(b_0)}$, $s=s(J_0,X)$ and $\Gamma_{b_0}=\sigma^+\sd\sigma^-$:
\begin{enumerate}
\item[(a)] For $b\in\Gamma_{b_0}\setminus\{b_0\}$ and every $J'$ with $u:=s(J'-\Jc)>0$: $\Up_f(J',X)_b=\min(\rho_b^s,u)$. If $u<\rho_b^s$, then $b\in\cB_X^s(J')$ and, provided $J'\notin\cN_X$, $\Up_\Gamma(J',X)(b)=\Gamma_{b_0}$: the edge $b$ shares the critical contour of $b_0$.
\item[(b)] For every $K\in\N$: $\dbar\Gamma_{b_0}\le\dbar\cB_X^s(\Jc+s/K)+r^K(f)$, where $f$ is the actual flexibility field and $r^K(f)\to0$ as $K\to\infty$. Moreover, for every $J'\notin\cN_X$ with $0<s(J'-\Jc)\le1/K$, the sharing set $\{b\in\Gamma_{b_0}\setminus\{b_0\}:\Up_\Gamma(J',X)(b)=\Gamma_{b_0}\}$ has upper density at least $\dbar\Gamma_{b_0}-r^K(f)$.
\end{enumerate}
Consequently, if $\Gamma_{b_0}$ is space-filling (first kind), then $\ell^s(X)>0$, that is, $b_0$ is $\sigma$-critical in the sense of Definition~\ref{def:D1}.
\end{lemma}

This is a variant of \cite[Thm.~6.3, pp.~24--25]{NS22} in the metastate sense; compare also \cite[Thm.~4.6, p.~22]{NS26}. Its proof uses the ergodic limit $r^K(f)\to0$, which rests on $\Pp(f_b=0)=0$.

\begin{proof}
(a) By (R4), $\chi_b^s=-s\Jc$, so $\chi_b^s+sJ'=u$, and the formula is the definition of $\Up_f$. If $u<\rho_b^s$, the $\chi$-branch is strict, and by (R4) $\Gamma_b^{\chi s}=\sigma^+\sd\sigma^-$.

(b) Work on the full-measure event where (R1)--(R4) hold and $f\in\cG$ (Theorem~\ref{thm:lift}(iii), Lemma~\ref{lem:erg}(a)). For $b\in\Gamma_{b_0}\setminus\{b_0\}$, (a) at $u=1/K$ gives $b\in\cB_X^s(\Jc+s/K)$ unless $\rho_b^s\le1/K$. Further, $f_b=\Up_f(J_0,X)_b=\min(\rho_b^s,\chi_b^s+sJ_0)\le\rho_b^s$, so $\rho_b^s\le1/K$ implies $f_b\le1/K$. Hence
\[
\Gamma_{b_0}\subseteq\{b_0\}\cup\cB_X^s(\Jc+s/K)\cup\{b:f_b\le1/K\}.
\]
Subadditivity and $r^K(f)=\dbar\{b:f_b\le1/K\}$ (the limit exists on $\cG$) give the first inequality. For the sharing set: if $0<u\le1/K$ and $\rho_b^s>1/K$, then $u<\rho_b^s$ and (a) applies.
Finally, if $\dbar\Gamma_{b_0}>0$, choose $K$ with $r^K(f)<\dbar\Gamma_{b_0}$; then $\dbar\cB_X^s(\Jc+s/K)>0$, so $\ell^s(X)\ge1/K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
We show $\Pall(\kappa_J(\{\sigma\})>0$ and $\ell^s(X)>0)=0$ for every $b_0$, with $X=X^{(b_0)}$ and $s=s(J_0,X)$; by Lemma~\ref{lem:alg}(iii) this is the statement.

\emph{Setup.} By Theorem~\ref{thm:lift}(iv), $\sigma=\sigma^s$ almost surely. By Proposition~\ref{prop:inv}(a), $\kappa_J$ may be replaced by $\ka^{(b_0)}_J$. The event is measurable (Lemma~\ref{lem:mt}(a), Lemma~\ref{lem:alg}(v)), and almost surely $J_0\ne\Jc$.
Suppose the probability is positive. Then it is positive for $s=+1$ or for $s=-1$. We treat $s=+1$; the case $s=-1$ is the mirror image, with the mirror parts of Proposition~\ref{prop:atomic} and Lemma~\ref{lem:strict}. Let
\[
\cE^+:=\{(J_0,X):J_0>\Jc(X),\ \ka_{(J_0,\Jch)}(\{\sigma^+(X)\})>0,\ \ell^+(X)>0\}.
\]
Since $\Pall=\nu(dJ_0)\,\nu^{E\setminus\{b_0\}}(d\Jch)\,R_{\Jch}(dX)$ on these coordinates and $\cJ'_{b_0}$ has full measure, there is $\Jch\in\cJ'_{b_0}$ with $(\nu\otimes R_{\Jch})(\cE^+)>0$. Fix it.

\emph{Step 1: an atom of positive weight.} By Fubini's theorem there is $J_0^*$ with $R_{\Jch}(\cE^+_{J_0^*})>0$. The section $\cE^+_{J_0^*}$ is contained in the countable union, over the atoms $\sigma_1$ of $\ka_{(J_0^*,\Jch)}$, of $\{\sigma^+=\sigma_1,\ \ell^+>0\}$. So some atom $\sigma_1$ has $R_{\Jch}(\sigma^+=\sigma_1,\ \ell^+>0)>0$. By (R1), $(\sigma_1)_{b_0}=+1$, and $R_{\Jch}(\sigma^+=\sigma_1)>0$.

\emph{Step 2: an atom of the critical value.} By Proposition~\ref{prop:atomic}(iv), $\mu_1=R_{\Jch}(\sigma^+=\sigma_1,\ \Jc\in\cdot\,)$ is purely atomic. Hence $0<R_{\Jch}(\sigma^+=\sigma_1,\ \ell^+>0)=\sum_{\text{atoms }c}R_{\Jch}(\sigma^+=\sigma_1,\ \Jc=c,\ \ell^+>0)$, so some atom $c$ has a positive term. Since $\{\ell^+>0\}=\bigcup_k\{\ell^+>1/k\}$, some $\delta>0$ gives $p:=R_{\Jch}(\sigma^+=\sigma_1,\ \Jc=c,\ \ell^+>\delta)>0$.

\emph{Step 3: the window.} Lemma~\ref{lem:strict} gives a nonempty open interval $I=(c,\min(c+\delta,c'))$ and a function $\tilde g$, strictly increasing on $I$, with $\tilde\Lambda_{(J_0,\Jch)}(\{\tilde g(J_0)\})\ge w>0$ for every $J_0\in I$.

\emph{Step 4: contradiction.} By (G2), $\tilde\Lambda_{(J_0,\Jch)}=\Lambda$ for $\nu$-almost every $J_0\in I$. For each such $J_0$, $\Lambda(\{\tilde g(J_0)\})\ge w>0$, so $\tilde g(J_0)\in\cL$, which is countable (Proposition~\ref{prop:inv}(e)). Since $\tilde g$ is injective on $I$, the set $\{J_0\in I:\tilde g(J_0)\in\cL\}$ is countable, hence $\nu$-null, as $\nu$ is atomless. But it contains a set of $\nu$-measure $\nu(I)$, and $\nu(I)>0$ because $\supp\nu=\R$. This is a contradiction.

\emph{The ``in particular'' clauses.} If $\ell^s(X)=0$, then $\dbar\cB_X^s(J')=0$ for all $J'$ on the $s$-side (Lemma~\ref{lem:alg}(iii)). By Theorem~\ref{thm:lift}(v), $\cB_X^s(J_0)=\{b\ne b_0:b_0\in\Gamma_b\}$ almost surely, with $J_0$ on the $s$-side. Lemma~\ref{lem:firstkind}, whose proof does not use Theorem~\ref{thm:A}, shows that $\dbar(\sigma^+\sd\sigma^-)>0$ forces $\ell^s(X)>0$.
\end{proof}

The orientation of a state relative to $b_0$ is $\sigma_{b_0}$, a function of the state. Every $X$ in the fibre of an atom therefore lies on the same side of its own critical value, and moving $J_0$ away from $c$ moves every member of the fibre in the same direction (Lemma~\ref{lem:strict}(iii)). Different atoms may move in opposite directions; per-atom invariance controls each atom separately.

\begin{proof}[Proof of Corollary~\ref{cor:B}]
(a) The set $\{(J,\sigma):\kappa_J(\{\sigma\})>0\}$ is Borel (Lemma~\ref{lem:mt}(a)), and
\[
\Pall(\kappa_J(\{\sigma\})>0)=\int\nu^E(dJ)\,\kappa_J(\text{atoms of }\kappa_J)=1.
\] Apply Theorem~\ref{thm:A} and Lemma~\ref{lem:firstkind} to each of the countably many $b_0$.
In particular $\dbar\cB_X^s(J')=0$ for every $J'$ on the $s$-side, and $\dbar\{b:b_0\in\Gamma_b\}=0$ by Theorem~\ref{thm:lift}(v).

(b) If $\kappa_J$ had atoms with positive $\nu^E$-probability, then $\Pall(\kappa_J(\{\sigma\})>0)>0$, and under the hypothesis some edge would be $\sigma$-critical on that event. Countable additivity over $b_0$, with Lemma~\ref{lem:firstkind} for the first kind, then gives $\Pall(\kappa_J(\{\sigma\})>0,\ \ell^s(X^{(b_0)})>0)>0$ for some $b_0$, contradicting Theorem~\ref{thm:A}.
\end{proof}

\begin{remark}[Where the hypotheses enter]\label{rem:hyp}
\leavevmode
\begin{itemize}
\item \emph{$\nu$ atomless:} Proposition~\ref{prop:fv}(0), Theorem~\ref{thm:lift}(iv) and~(viii), Proposition~\ref{prop:atomic}(ii), and Step~4.
\item \emph{$\supp\nu=\R$:} density of $T$ in Proposition~\ref{prop:atomic}(ii), density of $\nu$-good points, and $\nu(I)>0$ in Step~4.
If $\supp\nu$ is an interval, the argument would need the window $I$ to meet the interior of $\supp\nu$, and Proposition~\ref{prop:atomic}(ii) gives $w_1\in\cW\cup\{0\}$ only on the closure of the support; we have not checked whether the conclusion survives.
\item \emph{Moments:} none are used anywhere, since $h$ is bounded.
\item \emph{Periodic boundary conditions} enter through the translation invariance of $\Pflex$ (Theorem~\ref{thm:lift}(vi)), used in Proposition~\ref{prop:inv} and Lemma~\ref{lem:erg}.
\end{itemize}
\end{remark}

\begin{remark}[Between crossing values]\label{rem:between}
Theorem~\ref{thm:A} also says what happens to an atom between the critical values of its fibre.
For $\nu^{E\setminus\{b_0\}}$-almost every $\Jch$ (in $\cJ'_{b_0}$, and such that the conclusion of Theorem~\ref{thm:A} holds for $\nu\otimes R_{\Jch}$-almost every $(J_0,X)$), let $\sigma_1$ be a state with $(\sigma_1)_{b_0}=+1$ and $R_{\Jch}(\sigma^+=\sigma_1)>0$, let $\mu_1$ be as in Proposition~\ref{prop:atomic}, and let $I_0$ be an open interval with $\mu_1(I_0)=0$ and $\mu_1((-\infty,\inf I_0])>0$, so that no member of the fibre of $\sigma_1$ crosses its critical value inside $I_0$.
For $J_0\in I_0$ the fibre (up to null sets) and the weight of $\sigma_1$ are constant, as in Lemma~\ref{lem:strict}(i).
By Theorem~\ref{thm:A}, $\ell^+(X)=0$ for $R_{\Jch}$-almost every $X$ in the fibre: this holds for $\nu$-almost every $J_0\in I_0$, and the fibre does not depend on $J_0$.
So by Lemma~\ref{lem:alg}(ii) the flexibilities of such $X$ at two couplings in $I_0$ differ only on a set of zero upper density, and $\mst$, like every limit of cube averages of bounded functions of $f$, is unchanged.
As $J_0$ decreases through a crossing value $c$, the data with $\Jc=c$ leave the fibre of $\sigma_1$ and the weight of $\sigma_1$ jumps; these arguments say nothing about the behaviour of the flexibility distribution across such values.
The mirror statement holds for $(\sigma_1)_{b_0}=-1$.
\end{remark}

\part*{Part II: critical droplets in\\ excitation metastates}
\phantomsection\addcontentsline{toc}{part}{Part II: critical droplets in excitation metastates}

Throughout Part~II, \Hz\ is assumed; any $d\ge1$ is allowed unless stated otherwise.

\section{The framework X1--X4}\label{sec:framework}

\subsection{Configurations modulo the global flip}

For $W\subseteq V$ let $\Sigt_W:=\{\pm1\}^W/\{s\sim-s\}$.
For $\sigma\in\Sigt_W$ and $u,v\in W$, $\pi_\sigma(u,v):=s_us_v$ for any representative $s$, and $\sigma_e:=\pi_\sigma(u,v)$ for $e=\langle u,v\rangle$ with $u,v\in W$.
The map $\sigma\mapsto(\pi_\sigma(u,v))_{u,v\in W}$ is injective, and $\sigma|_{W'}\in\Sigt_{W'}$ denotes the restriction for $W'\subseteq W$.
If $W$ is connected, $\sigma$ is determined by $(\sigma_e)_{e\in E(W)}$, since $\pi_\sigma(u,v)$ is the product of $\sigma_e$ along any path in $W$ from $u$ to $v$.
$\Sigt:=\Sigt_V$ carries the topology of the coordinates $(\sigma_e)_{e\in E}$; it is homeomorphic to the closed subset of $\{\pm1\}^E$ of edge configurations with product $+1$ around every cycle, hence compact and metrizable, and each $\pi_\sigma(u,v)$ is continuous.
``$\sigma$ and $\sigma'$ agree on $W$'' means $\sigma|_W=\sigma'|_W$; this is a closed condition.

For $S\subseteq W$, $\eta^S\in\Sigt_W$ is the class of $s^S$, the representative $s$ with the spins in $S$ reversed. Then $(\eta^S)_e=-\eta_e$ if and only if $e$ has exactly one endpoint in $S$; $\eta^S=\eta^{W\setminus S}$; if $W$ is connected, $\eta^S=\eta$ if and only if $S\in\{\emptyset,W\}$, and $\eta^S=\eta^{S'}$ if and only if $S'\in\{S,W\setminus S\}$; and for $\sigma,\sigma'\in\Sigt$ there is $S\subseteq V$, unique up to complement, with $\sigma'=\sigma^S$.

For finite $T\subset E$, $E_\sigma(T):=\sum_{e\in T}J_e\sigma_e$.
Let $\cA$ consist of $\emptyset$ and the finite, nonempty, connected $A\subset V$; it is countable and contains the cubes.
For $A\in\cA$, $\eta\in\Sigt_A$ and $j\in\R^{E(A)}$ let $H^j_A(\eta):=-\sum_{e\in E(A)}j_e\eta_e$ and $H_A:=H^{J_{E(A)}}_A$.
If $S\subseteq A^\circ$, every edge with an endpoint in $S$ lies in $E(A)$, and
\begin{equation}\label{eq:flip}
H_A(\eta^S)-H_A(\eta)=2E_\eta(\partial S).
\end{equation}
The set of (infinite-volume) ground states is $G(J):=\{\sigma\in\Sigt:E_\sigma(\partial S)\ge0\text{ for every finite }S\subset V\}$ \cite[eq.~(2), p.~3]{AD14}; $\sigma$ is \emph{strict} if $E_\sigma(\partial S)>0$ for every finite nonempty $S$ \cite[eq.~(4), p.~3]{ADNS10}.

\begin{lemma}[Lattice facts]\label{lem:lattice}
Let $d\ge2$.
(i) For every $R\ge0$, $V\setminus Q(0,R)$ is connected; for finite $K\subset V$, $V\setminus K$ has exactly one infinite connected component.
(ii) If $S\subseteq V$ and $\partial S$ is finite, then $S$ or $V\setminus S$ is finite.
(iii) If $D\subset V$ is finite with $|\partial D|=k$, then $|D|\le k^2$.
\end{lemma}

\begin{proof}
(i) Let $z\notin Q(0,R)$ and $M>R$. Some coordinate has $|z_i|>R$; pick $j\ne i$. Move coordinate $j$ of $z$ to $M$ one step at a time; coordinate $i$ is untouched, so the path stays outside $Q(0,R)$. Then $|z_j|=M>R$, and we may move coordinate $i$ to $M$, then every other coordinate to $M$. So every $z\notin Q(0,R)$ is joined to $(M,\dots,M)$ inside $V\setminus Q(0,R)$.
For finite $K$ take $R$ with $K\subseteq Q(0,R)$. The set $V\setminus Q(0,R)$ is infinite, connected and contained in $V\setminus K$, so it lies in one infinite component, and every infinite component of $V\setminus K$ meets it.
(ii) Take $R$ such that $Q(0,R)$ contains every endpoint of every edge of $\partial S$. No edge with both endpoints in $V\setminus Q(0,R)$ lies in $\partial S$; that set is connected by (i), so it lies in $S$ or in $V\setminus S$, and the other side is contained in $Q(0,R)$.
(iii) Let $k_i$ be the number of edges of $\partial D$ parallel to $e_i$. A line parallel to $e_i$ that meets $D$ meets it in a finite nonempty set; the edge leaving its largest point and the edge entering its smallest point are two distinct edges of $\partial D$ on the line. Distinct lines have disjoint edges, so at most $k_i/2$ lines parallel to $e_i$ meet $D$. The points of $D$ on one line parallel to $e_1$ lie on distinct lines parallel to $e_2$, so there are at most $k_2/2$ of them. Hence $|D|\le(k_1/2)(k_2/2)\le k^2$.
\end{proof}

\subsection{Data and assumptions}

For $A\in\cA$ the \emph{$A$-data} are
\[
\omega_A:=\bigl((\alpha^\eta)_{\eta\in\Sigt_A},(\Eext_A(\eta,\eta'))_{\eta,\eta'\in\Sigt_A}\bigr)\in\cY_A:=\Sigt^{\Sigt_A}\times\R^{\Sigt_A\times\Sigt_A},
\]
and $\cY:=\prod_{A\in\cA}\cY_A$, a countable product of Polish spaces.
A \emph{framework measure} is a Borel probability measure $K^\#$ on $\R^E\times\cY$ with $\R^E$-marginal $\nu^E$; its \emph{excitation metastate} $K^\#_J$ is a regular conditional law of $\omega$ given $J$ \cite[Def.~2.3, p.~7]{ADNS10}. Write
\[
\Phi_A(\eta,\eta'):=\Eext_A(\eta,\eta')+H_A(\eta)-H_A(\eta').
\]
For $A=\emptyset$ and for singletons, $\Sigt_A=\{*\}$ has one element, and $\alpha:=\alpha^*$ (the datum of $A=\emptyset$) is the \emph{ground-state pair} of the metastate.
For $B\subseteq A$ in $\cA$ and $\eta_B\in\Sigt_B$, the fibre is $\Fib_A(\eta_B):=\{\eta\in\Sigt_A:\eta|_B=\eta_B\}$ (all of $\Sigt_A$ when $B=\emptyset$), and for $\zeta\in\Fib_A(\eta_B)$,
$\cU_A(\zeta;\eta_B):=\bigcap_{\eta\in\Fib_A(\eta_B)\setminus\{\zeta\}}\{\Phi_A(\eta,\zeta)>0\}$ is the event that $\zeta$ is the strict minimizer of $\Phi_A(\cdot,\zeta)$ on the fibre.

\begin{definition}[X1--X4]\label{def:X}
The following are required $K^\#$-almost surely, except X2, which is a statement about the law.
\begin{itemize}
\item[X1.] For every $A\in\cA$ and $\eta,\eta',\eta''\in\Sigt_A$: $\alpha^\eta|_A=\eta$, and $\Eext_A(\eta,\eta')+\Eext_A(\eta',\eta'')=\Eext_A(\eta,\eta'')$.
\item[X2.] For every $A\in\cA$, $J_{E(A)}$ is independent of $(\omega_A,J_{E\setminus E(A)})$.
\item[X3.] For all $B\subseteq A$ in $\cA$, $\eta_B,\eta'_B\in\Sigt_B$, $\zeta\in\Fib_A(\eta_B)$ and $\zeta'\in\Fib_A(\eta'_B)$: on $\cU_A(\zeta;\eta_B)$, $\alpha^{\eta_B}=\alpha^\zeta$; and on $\cU_A(\zeta;\eta_B)\cap\cU_A(\zeta';\eta'_B)$, $\Phi_B(\eta_B,\eta'_B)=\Phi_A(\zeta,\zeta')$.
\item[X4.] For every nonempty $A\in\cA$ and $\eta,\eta'\in\Sigt_A$ with $\eta|_{\din A}=\eta'|_{\din A}$: $\Eext_A(\eta,\eta')=0$, and $\alpha^\eta$ and $\alpha^{\eta'}$ agree on $(V\setminus A)\cup\din A$.
\end{itemize}
\end{definition}

By X1, $\Phi_A$ is additive, $\Phi_A(\eta,\eta')+\Phi_A(\eta',\eta'')=\Phi_A(\eta,\eta'')$, so $\Phi_A(\eta,\zeta)=\Phi_A(\eta,r)-\Phi_A(\zeta,r)$ for any fixed $r\in\Sigt_A$.

\paragraph{Relation to \cite{ADNS10}.} \cite[Lemma~2.4, p.~7]{ADNS10} lists four properties of excitation metastates, obtained there in the half-plane. X1 is item~2 together with the constraint $\alpha^\eta|_A=\eta$ of the definition \cite[p.~6]{ADNS10}. X2 is item~3, that the $A$-data do not depend on $J_A$; because $J$ is i.i.d., this is equivalent to the independence in X2. X3 is item~4, that is, \cite[eq.~(7), p.~7]{ADNS10} rearranged as $\Phi_B=\Phi_A$; there $\eta^*_A$ is the almost surely unique minimizer, while X3 states the identity on the event of strict minimality, which has full measure by Corollary~\ref{cor:X3p}. The set of measures with these properties is closed under convex combinations and limits \cite[p.~7]{ADNS10}. Item~1 is not used.
X4 is not among the properties listed in \cite[Lemma~2.4]{ADNS10}; we add it as a hypothesis. It holds for every measure covered by Proposition~\ref{prop:closure}, and hence for the empirical excitation metastates of \cite{NS01}, which for almost every $J$ coincide with conditioned weak limits \cite[p.~13]{NS01}.

\subsection{Finite volumes}\label{sec:finvol}

For $n\ge1$, $G_n$ is a graph on $Q_n$, with edge set $E(G_n)$, of one of two kinds: the \emph{free box}, with $E(G_n)=E(Q_n)$; or the \emph{torus}, with $E(G_n)=E(Q_n)$ together with the wrap-around edges $\{z,z-2ne_i\}$ for $z_i=n$.
The torus has side $2n+1\ge3$ and is simple.
The mixed boundary conditions of \cite{ADNS10} (periodic sides, free top and bottom) fit the same proofs.
Wrap-around edges receive couplings that are i.i.d.\ with law $\nu$ and independent of $J$, and every $G_n$ is connected.
Section~\ref{sec:tori} copies the wrap-around couplings from edges of $\Z^d$ instead; each part's results are stated for its own convention.
Let $H_n(\sigma):=-\sum_{e\in E(G_n)}J_e\sigma_e$ for $\sigma\in\Sigt_{Q_n}$.
$A\in\cA$ is \emph{good at} $n$ if $A\subseteq Q(0,n-1)$; then every $G_n$-edge at a vertex of $A$ is a $\Z^d$-edge and every $\Z^d$-edge at a vertex of $A$ is in $E(G_n)$. Every $A$ is good for all large $n$, and $\emptyset$ is always good.
For $A$ good at $n$ and $\eta\in\Sigt_A$:
\begin{itemize}
\item $\alpha_n^\eta:=\operatorname{argmin}\{H_n(\sigma):\sigma\in\Sigt_{Q_n},\ \sigma|_A=\eta\}$, with a fixed lexicographic tie-break;
\item $\Eext_{A,n}(\eta,\eta'):=[H_n(\alpha^\eta_n)-H_A(\eta)]-[H_n(\alpha^{\eta'}_n)-H_A(\eta')]$.
\end{itemize}
$\alpha^\eta_n$ is embedded in $\Sigt$ by extending a representative $s$ to $V$ by clamping, $s_z:=s_{c(z)}$, where $c(z)$ is the coordinatewise projection of $z$ onto $Q_n$; this is compatible with $s\mapsto-s$.
For $A$ not good at $n$, $\omega_A$ takes fixed default values. Let $K^\#_n:=\Law(J,\omega^{(n)})$, with $J$ the full i.i.d.\ field on $E$.

\begin{lemma}[Finite-volume no ties]\label{lem:fvnoties}
For each $n$, almost surely $H_n$ is injective on $\Sigt_{Q_n}$; hence every minimization of $H_n$ over a nonempty subset has a unique minimizer.
\end{lemma}

\begin{proof}
If $\sigma\ne\sigma'$, then $T:=\{e\in E(G_n):\sigma_e\ne\sigma'_e\}\ne\emptyset$, because $G_n$ is connected, and $H_n(\sigma)-H_n(\sigma')=-2\sum_{e\in T}J_e\sigma_e$. For $e_0\in T$, conditionally on the other couplings this is a nonconstant affine function of the atomless $J_{e_0}$, so it vanishes with probability $0$. There are finitely many pairs.
\end{proof}

\begin{lemma}[Finite-volume framework]\label{lem:fvframework}
$K^\#_n$ satisfies X1--X4 for every $A$ good at $n$ (with all $B\subseteq A$ in $\cA$), and $|\Eext_{A,n}(\eta,\eta')|\le2\sum_{e\in\partial A}|J_e|$.
\end{lemma}

That X1--X3 hold in finite volume directly by definition is noted in \cite[p.~7]{ADNS10}.

\begin{proof}
\emph{Decomposition.} Let $A$ be good and nonempty, $R_A:=E(G_n)\setminus E(A)$ and $W_n:=(Q_n\setminus A)\cup\din A$. An edge of $R_A$ with an endpoint in $A$ lies in $\partial A$, and that endpoint is in $\din A$. So $H_n(\sigma)=H_A(\sigma|_A)+H^R(\sigma|_{W_n})$, where $H^R(\tau):=-\sum_{e\in R_A}J_e\tau_e$ is a function of $\tau\in\Sigt_{W_n}$. Since $A\cap W_n=\din A\ne\emptyset$, gluing is a bijection between the $\sigma\in\Sigt_{Q_n}$ with $\sigma|_A=\eta$ and the $\tau\in\Sigt_{W_n}$ with $\tau|_{\din A}=\eta|_{\din A}$. For $\varrho\in\Sigt_{\din A}$ let $\tau^*(\varrho):=\operatorname{argmin}\{H^R(\tau):\tau|_{\din A}=\varrho\}$ (same tie-break) and $g(\varrho)$ the minimum. Then $\alpha_n^\eta=\mathrm{glue}(\eta,\tau^*(\eta|_{\din A}))$ and $H_n(\alpha_n^\eta)-H_A(\eta)=g(\eta|_{\din A})$, so
\begin{equation}\label{eq:fvdec}
\Eext_{A,n}(\eta,\eta')=g(\eta|_{\din A})-g(\eta'|_{\din A}),\qquad\Phi_{A,n}(\eta,\eta')=H_n(\alpha_n^\eta)-H_n(\alpha_n^{\eta'}).
\end{equation}
For $A=\emptyset$, $\alpha_n^*=\operatorname{argmin}H_n$ and $\Phi_\emptyset\equiv0$.

\emph{X1.} $\alpha_n^\eta|_A=\eta$ by construction, and \eqref{eq:fvdec} is additive.
\emph{X2.} $\tau^*$ and $g$ are functions of the couplings on $R_A$ (including the wrap-around ones), which are independent of $J_{E(A)}$.
\emph{X4.} If $\eta|_{\din A}=\eta'|_{\din A}$, then $g$ agrees, so $\Eext_{A,n}(\eta,\eta')=0$; and $\alpha_n^\eta$, $\alpha_n^{\eta'}$ are glued from the same $\tau^*$, so they agree on $W_n$. Outside $Q_n$ the clamped values are copied from the faces of $Q_n$, which lie in $Q_n\setminus A$ because $A\subseteq Q(0,n-1)$. So the embedded states agree on $(V\setminus A)\cup\din A$.
\emph{X3.} Let $B\subseteq A$ (so $B$ is good) and $\zeta\in\Fib_A(\eta_B)$, and work on $\cU_A(\zeta;\eta_B)$. By \eqref{eq:fvdec}, $H_n(\alpha_n^\eta)>H_n(\alpha_n^\zeta)$ for every $\eta\ne\zeta$ in the fibre. Then $\min\{H_n(\sigma):\sigma|_B=\eta_B\}=\min_{\eta\in\Fib_A(\eta_B)}H_n(\alpha_n^\eta)=H_n(\alpha_n^\zeta)$, attained at $\alpha_n^\zeta$; by Lemma~\ref{lem:fvnoties} the minimizer over $\{\sigma|_B=\eta_B\}$ is almost surely unique, so $\alpha_n^{\eta_B}=\alpha_n^\zeta$. If also $\cU_A(\zeta';\eta'_B)$ holds, \eqref{eq:fvdec} for $B$ and for $A$ gives $\Phi_{B,n}(\eta_B,\eta'_B)=H_n(\alpha_n^{\eta_B})-H_n(\alpha_n^{\eta'_B})=H_n(\alpha_n^\zeta)-H_n(\alpha_n^{\zeta'})=\Phi_{A,n}(\zeta,\zeta')$.
\emph{Bound.} Let $\varrho,\varrho'\in\Sigt_{\din A}$, $\tau':=\tau^*(\varrho')$, and pick representatives $r$ of $\varrho$ and $t$ of $\tau'$. Define $\tau:=t$ on $Q_n\setminus A$ and $r$ on $\din A$. Then $\tau|_{\din A}=\varrho$, and $H^R(\tau)-H^R(\tau')$ involves only the edges of $R_A$ meeting $\din A$, that is, $\partial A$, each changing by at most $2|J_e|$. So $g(\varrho)\le g(\varrho')+2\sum_{\partial A}|J_e|$; exchange the roles.
\end{proof}

\begin{proposition}[Closure]\label{prop:closure}
(a) The family $(K^\#_n)_n$ is tight.
(b) Every subsequential weak limit $K^\#$ of $(K^\#_n)$ is a framework measure satisfying X1--X4.
(c) If $K^\#_\vartheta$ ($\vartheta\in\Theta$) are framework measures satisfying X1--X4, measurable in $\vartheta$, then every mixture $\int K^\#_\vartheta\,\varrho(d\vartheta)$ satisfies X1--X4. The image of a measure satisfying X1--X4 under a lattice translation also satisfies X1--X4; hence so do translation averages.
\end{proposition}

For X1--X3 the closure under limits and convex combinations is \cite[p.~7]{ADNS10}.

\begin{proof}
(a) Every coordinate is tight uniformly in $n$: $J$ has a fixed law; states take values in a compact space; and $|\Eext_{A,n}|\le2\sum_{\partial A}|J_e|$ for $n\ge n_A$ (Lemma~\ref{lem:fvframework}), a fixed random variable, and is a constant for $n<n_A$. A countable product of uniformly tight families is tight.

(b) Fix $A$ and $n\ge n_A$. X1 and X4 are closed conditions on finitely many coordinates (equalities of continuous functions, and agreement on a set), which hold $K^\#_n$-almost surely; by the portmanteau theorem \cite[Thm.~2.1(iii), p.~16]{B99}, $K^\#(F)\ge\limsup K^\#_{n_k}(F)=1$ for closed $F$.
For X3: $\cU_A(\zeta;\eta_B)$ is open, a finite intersection of sets $\{\Phi_A>0\}$ with $\Phi_A$ continuous in $(J,\omega)$, and the target sets $\{\alpha^{\eta_B}=\alpha^\zeta\}$ and $\{\Phi_B(\eta_B,\eta'_B)=\Phi_A(\zeta,\zeta')\}$ are closed. So $\cU\setminus\{\alpha^{\eta_B}=\alpha^\zeta\}$ and $(\cU\cap\cU')\setminus\{\Phi_B=\Phi_A\}$ are open with $K^\#_n$-probability $0$, and $K^\#(\text{open})\le\liminf=0$ \cite[Thm.~2.1(iv)]{B99}.
For X2: $\Law_{K^\#_n}(J_{E(A)},(\omega_A,J_{E\setminus E(A)}))=\nu^{E(A)}\otimes Q^A_n$ for $n\ge n_A$. Along the subsequence $Q^A_{n_k}\to Q^A$, as images of a convergent sequence under a continuous projection, and $\nu^{E(A)}\otimes Q^A_{n_k}\to\nu^{E(A)}\otimes Q^A$ \cite[Thm.~2.8(ii), p.~23]{B99}, so the limit law of the pair is the product.
The $J$-marginal is $\nu^E$ for every $n$, hence also in the limit.

(c) X1, X3 and X4 are almost sure properties, so they hold for mixtures. For X2,
$K(J_{E(A)}\in\mathfrak B,\ (\omega_A,J_{E\setminus E(A)})\in\mathfrak C)=\int\nu^{E(A)}(\mathfrak B)K_\vartheta(\mathfrak C)\,\varrho(d\vartheta)=\nu^{E(A)}(\mathfrak B)K(\mathfrak C)$.
Translations map the assumptions for $A$ to those for $A+v$, and $\nu^E$ is translation invariant.
\end{proof}

\section{No ties, single-edge objects and the box calculus}\label{sec:boxcalc}

\begin{lemma}[No ties]\label{lem:noties}
Assume \Hz, X1 and X2. Almost surely, for every $A\in\cA$ with $|A|\ge2$ and every $\eta\ne\eta'$ in $\Sigt_A$, $\Phi_A(\eta,\eta')\ne0$.
\end{lemma}

This extends \cite[Prop.~4, p.~14]{NS01} (almost surely no coupling sits exactly at its transition value) to all excitation energies.

\begin{proof}
Fix $A$ and $\eta\ne\eta'$. Since $A$ is connected, $T:=\{e\in E(A):\eta_e\ne\eta'_e\}\ne\emptyset$; fix $e_0\in T$. Then $\Phi_A(\eta,\eta')=Y-2J_{e_0}\eta_{e_0}$, where $Y:=\Eext_A(\eta,\eta')-2\sum_{e\in T\setminus\{e_0\}}J_e\eta_e$ is a function of $(\omega_A,J_{E(A)\setminus\{e_0\}})$. By X2 and the independence of the coordinates of $J_{E(A)}$, $J_{e_0}$ is independent of $(\omega_A,J_{E(A)\setminus\{e_0\}})$. By Fubini's theorem, $\Pp(\Phi_A(\eta,\eta')=0)=\E[\nu(\{Y\eta_{e_0}/2\})]=0$. There are countably many triples $(A,\eta,\eta')$.
\end{proof}

\begin{corollary}[Strict minimizers]\label{cor:X3p}
Assume \Hz, X1--X3. Almost surely, for all $B\subseteq A$ in $\cA$ and $\eta_B\in\Sigt_B$: $\eta\mapsto\Phi_A(\eta,r)$ has a unique minimizer $\eta^*_A(\eta_B)$ on $\Fib_A(\eta_B)$, independent of the reference $r$; $\cU_A(\eta^*_A(\eta_B);\eta_B)$ holds; hence $\alpha^{\eta_B}=\alpha^{\eta^*_A(\eta_B)}$ and $\Phi_B(\eta_B,\eta'_B)=\Phi_A(\eta^*_A(\eta_B),\eta^*_A(\eta'_B))$.
\end{corollary}

\begin{proof}
For $|A|\ge2$, $\eta\mapsto\Phi_A(\eta,r)$ is injective by Lemma~\ref{lem:noties} and additivity, so the minimizer on the finite fibre is unique, and $\Phi_A(\eta,\eta^*)=\Phi_A(\eta,r)-\Phi_A(\eta^*,r)>0$ for $\eta\ne\eta^*$ in the fibre, which is $\cU$. Apply X3. For $|A|\le1$ the fibres are singletons.
\end{proof}

\paragraph{Single-edge objects.} For $b=\langle x,y\rangle$ put $B_b:=\{x,y\}\in\cA$. Then $\Sigt_{B_b}=\{+b,-b\}$, according to $\eta_b=\pm1$; write $\alpha^{\pm b}$ for the corresponding states and $C_b:=\frac12\Eext_{B_b}(+b,-b)$. Since $H_{B_b}(\pm b)=\mp J_b$,
\begin{equation}\label{eq:PhiBb}
\Phi_{B_b}(+b,-b)=2(C_b-J_b).
\end{equation}

\begin{proposition}[Critical value]\label{prop:Cb}
Assume \Hz, X1--X3. Almost surely, for every $b$: $C_b$ is a measurable function of $\omega_{B_b}$, independent of $J_b$, and $C_b\ne J_b$; and $\alpha=\alpha^{+b}$ if $J_b>C_b$, $\alpha=\alpha^{-b}$ if $J_b<C_b$.
\end{proposition}

This is \cite[Prop.~2.5 and eq.~(9), p.~8]{ADNS10}; we re-prove it in the present setting.

\begin{proof}
Independence is X2 with $A=B_b$, since $E(B_b)=\{b\}$. $C_b\ne J_b$ follows from Lemma~\ref{lem:noties} and \eqref{eq:PhiBb}. Corollary~\ref{cor:X3p} with $B=\emptyset\subseteq A=B_b$ gives $\alpha=\alpha^{\eta^*}$, where $\eta^*$ minimizes $\Phi_{B_b}(\cdot,-b)$; by \eqref{eq:PhiBb}, $\eta^*=+b$ if and only if $C_b-J_b<0$.
\end{proof}

\begin{definition}\label{def:single}
$\alpha_b:=\alpha_x\alpha_y\in\{\pm1\}$, so $\alpha_b=\sgn(J_b-C_b)$; $\hat\eta_b:=(-\alpha_b)b$ is the opposite parity, and $\alpha^b:=\alpha^{\hat\eta_b}$ is the \emph{excited state} of $b$.
$F_b:=|J_b-C_b|>0$ is the \emph{flexibility}; by \eqref{eq:PhiBb}, $2F_b=\Phi_{B_b}(\hat\eta_b,\alpha|_{B_b})$.
$\Gamma_b:=\{e\in E:\alpha^b_e\ne\alpha_e\}$ is the \emph{critical contour}; it contains $b$.
The \emph{classes} of $b$ are the two sets $D,V\setminus D$ with $\alpha^b=\alpha^D$; one contains $x$ and the other $y$, since $b\in\Gamma_b=\partial D$.
The droplet of $b$ is \emph{finite} if one class is finite, and that class is then denoted $D_b$, the \emph{critical droplet}.
\end{definition}

Since $\{\alpha,\alpha^b\}=\{\alpha^{+b},\alpha^{-b}\}$, $\Gamma_b=\{e:\alpha^{+b}_e\ne\alpha^{-b}_e\}$ is a function of $\omega_{B_b}$ and is independent of $J_b$ (X2). In \cite[eq.~(15), p.~14]{NS01} these objects are the transition value $K_b$ and the flexibility $F_b$; in \cite[Defs.~2.3--2.4, pp.~6--7]{NS22} they are $J_c$ and $f$.

For $A\in\cA$ and $\eta\in\Sigt_A$ put $\Psi_A(\eta):=\Phi_A(\eta,\alpha|_A)$.

\begin{lemma}[Box calculus]\label{lem:box}
Assume \Hz\ and X1--X4. Almost surely, for every $A\in\cA$ with $|A|\ge2$:
\begin{enumerate}
\item[(a)] $\alpha^{\alpha|_A}=\alpha$; $\Psi_A\ge0$, $\Psi_A(\eta)=0$ if and only if $\eta=\alpha|_A$, and $\Psi_A$ is injective;
\item[(b)] for every $e\in E(A)$, $2F_e=\min\{\Psi_A(\eta):\eta_e\ne\alpha_e\}$; the minimum is attained at a unique $\eta^e_A$, and $\alpha^e=\alpha^{\eta^e_A}$, so that $\alpha^e|_A=\eta^e_A$;
\item[(c)] for every $S\subseteq A^\circ$ and $\eta\in\Sigt_A$: $\Psi_A(\eta^S)=\Psi_A(\eta)+2E_\eta(\partial S)$, and $\alpha^{\eta^S}=(\alpha^\eta)^S$;
\item[(d)] for $A\subseteq A'$ in $\cA$: $\Psi_A(\eta)=\min\{\Psi_{A'}(\eta'):\eta'|_A=\eta\}$;
\item[(e)] $\alpha$ is a strict ground state: $E_\alpha(\partial S)>0$ for every finite nonempty $S\subset V$.
\end{enumerate}
\end{lemma}

The computations on nested sets $B\subseteq A$ are those of \cite[Props.~2.5 and~2.7, pp.~8--10]{ADNS10}; part~(c) is where X4 enters.

\begin{proof}
Work on the intersection of the full-measure events of X1, X3, X4, Lemma~\ref{lem:noties} and Corollary~\ref{cor:X3p}.

(a) Corollary~\ref{cor:X3p} with $B=\emptyset$ gives $\alpha=\alpha^{\eta^*}$, where $\eta^*$ is the global minimizer of $\Phi_A(\cdot,r)$. By X1, $\alpha|_A=\alpha^{\eta^*}|_A=\eta^*$, hence $\alpha^{\alpha|_A}=\alpha^{\eta^*}=\alpha$. Next, $\Psi_A(\eta)=\Phi_A(\eta,r)-\Phi_A(\alpha|_A,r)\ge0$, with equality if and only if $\eta=\eta^*$. If $\Psi_A(\eta)=\Psi_A(\eta')$, then $\Phi_A(\eta,\eta')=0$, so $\eta=\eta'$ by Lemma~\ref{lem:noties}.

(b) $B_e\subseteq A$ because $e\in E(A)$. Corollary~\ref{cor:X3p} with $B=B_e$ gives $\alpha^e=\alpha^{\hat\eta_e}=\alpha^{\eta^*_A(\hat\eta_e)}$ and $2F_e=\Phi_{B_e}(\hat\eta_e,\alpha|_{B_e})=\Phi_A(\eta^*_A(\hat\eta_e),\eta^*_A(\alpha|_{B_e}))$. Now $\alpha|_A$ lies in the fibre of $\alpha|_{B_e}$ and is the global minimizer, so $\eta^*_A(\alpha|_{B_e})=\alpha|_A$ and $2F_e=\Psi_A(\eta^*_A(\hat\eta_e))$. The fibre of $\hat\eta_e$ is $\{\eta:\eta_e\ne\alpha_e\}$, and $\eta^*_A(\hat\eta_e)$ minimizes $\Phi_A(\cdot,r)$, equivalently $\Psi_A$, on it; it is unique by (a). Put $\eta^e_A:=\eta^*_A(\hat\eta_e)$; X1 gives $\alpha^e|_A=\eta^e_A$.

(c) Since $S\cap\din A=\emptyset$, $\eta^S|_{\din A}=\eta|_{\din A}$. X4 gives $\Eext_A(\eta^S,\eta)=0$, and $\alpha^{\eta^S},\alpha^\eta$ agree on $W:=(V\setminus A)\cup\din A$. By additivity and \eqref{eq:flip}, $\Psi_A(\eta^S)-\Psi_A(\eta)=\Phi_A(\eta^S,\eta)=H_A(\eta^S)-H_A(\eta)=2E_\eta(\partial S)$.
For the states, pick representatives $t$ of $\alpha^{\eta^S}$ and $s$ of $\alpha^\eta$ with $t=s$ on $W$. By X1, $t|_A$ and $s|_A$ represent $\eta^S$ and $\eta$, so $t|_A=\epsilon(s|_A)^S$ for some $\epsilon\in\{\pm1\}$. At a vertex of $\din A\ne\emptyset$, $t=s=s^S$, so $\epsilon=1$. Hence $t=s^S$ on $A$, and $t=s=s^S$ on $V\setminus A$ (as $S\subseteq A$). So $\alpha^{\eta^S}=(\alpha^\eta)^S$.

(d) Corollary~\ref{cor:X3p} with $B=A\subseteq A'$ gives $\Phi_A(\eta,\alpha|_A)=\Phi_{A'}(\eta^*_{A'}(\eta),\eta^*_{A'}(\alpha|_A))$. As in (b), $\eta^*_{A'}(\alpha|_A)=\alpha|_{A'}$, so $\Psi_A(\eta)=\Psi_{A'}(\eta^*_{A'}(\eta))$, the minimum of $\Psi_{A'}$ over the fibre of $\eta$.

(e) Let $A:=Q(0,R)$ with $S\subseteq A^\circ$. By (c) and (a), $\Psi_A((\alpha|_A)^S)=2E_\alpha(\partial S)$. Since $\emptyset\ne S\subsetneq A$ and $A$ is connected, $(\alpha|_A)^S\ne\alpha|_A$, so $\Psi_A((\alpha|_A)^S)>0$ by (a).
\end{proof}

\begin{remark}\label{rem:fvbox}
By Lemma~\ref{lem:fvframework}, Lemma~\ref{lem:noties}, Corollary~\ref{cor:X3p} and Lemma~\ref{lem:box}(a)--(d) hold $K^\#_n$-almost surely for every $A$ good at $n$, with the same proofs. Part~(e) is replaced by Lemma~\ref{lem:fvdroplet}(ii).
\end{remark}

\section{Finite droplets: proof of Theorem~C}\label{sec:thmC}

Work on the full-measure event of Lemma~\ref{lem:box}. For finite $S$, $A$ always denotes a cube with $S\subseteq A^\circ$; then $\partial S\subseteq E(A)$.

\begin{proof}[Proof of Theorem~\ref{thm:C}(a)--(c)]
(a) $\eta:=(\alpha|_A)^S$ has $\eta_b\ne\alpha_b$ because $b\in\partial S$. By Lemma~\ref{lem:box}(c),(a), $\Psi_A(\eta)=2E_\alpha(\partial S)$. By Lemma~\ref{lem:box}(b), $2F_b\le\Psi_A(\eta)$, with equality if and only if $\eta=\eta^b_A$.
If $\eta=\eta^b_A$, then $\alpha^b=\alpha^{\eta^b_A}=\alpha^{(\alpha|_A)^S}=(\alpha^{\alpha|_A})^S=\alpha^S$ (Lemma~\ref{lem:box}(b),(c),(a)). Conversely, if $\alpha^b=\alpha^S$, restriction to $A$ gives $\eta^b_A=\alpha^b|_A=\alpha^S|_A=(\alpha|_A)^S=\eta$.

(b) Let $\eta^b:=\eta^b_A=\alpha^b|_A$. By Lemma~\ref{lem:box}(c), $\Psi_A((\eta^b)^S)=2F_b+2E_{\alpha^b}(\partial S)$; here $E_{\eta^b}(\partial S)=E_{\alpha^b}(\partial S)$ because $\partial S\subseteq E(A)$.
If $b\notin\partial S$, then $(\eta^b)^S$ has $b$-parity different from $\alpha_b$, so $\Psi_A((\eta^b)^S)\ge2F_b$, with equality if and only if $(\eta^b)^S=\eta^b$, which happens if and only if $S=\emptyset$ ($A$ is connected and $S\subseteq A^\circ\subsetneq A$). Hence $E_{\alpha^b}(\partial S)>0$ for $S\ne\emptyset$.
If $b\in\partial S$, then $\Psi_A((\eta^b)^S)\ge0$, with equality if and only if $(\eta^b)^S=\alpha|_A$, that is, $\eta^b=(\alpha|_A)^S$, that is, $\alpha^b=\alpha^S$ as in (a).

(c) Let $D_1\ni x$ and $D_2\ni y$ be the classes, so $\Gamma_b=\partial D_1=\partial D_2$, and let $D$ be a finite connected component of $D_i$.
\begin{enumerate}
\item Every edge of $\partial D$ joins $D$ to a vertex outside $D_i$, since a neighbour in $D_i$ would belong to the same component. Hence $\partial D\subseteq\partial D_i=\Gamma_b$, and $\alpha^b_e=-\alpha_e$ on $\partial D$.
\item So $E_{\alpha^b}(\partial D)=-E_\alpha(\partial D)<0$ by Lemma~\ref{lem:box}(e).
\item By (b), $b\in\partial D$ and $-E_\alpha(\partial D)\ge-F_b$. With (a), $E_\alpha(\partial D)=F_b$, and the equality case gives $\alpha^b=\alpha^D$.
\item Then $\alpha^D=\alpha^{D_1}$, so $D\in\{D_1,D_2\}$: $D$ is a whole class. It is finite and connected, and $b\in\partial D$, so $D$ contains exactly one of $x,y$.
\item For finite $S\ne D$ with $b\in\partial S$: $S\notin\{D,V\setminus D\}$ ($V\setminus D$ is infinite), so $\alpha^S\ne\alpha^D$ and (a) is strict.
\item Suppose a component $D'$ of $V\setminus D$ were finite. By step~4 applied to it, it would be a whole class, $D'\in\{D,V\setminus D\}$; but $D'$ is disjoint from $D$ and finite while $V\setminus D$ is infinite. So all components of $V\setminus D$ are infinite, and for $d\ge2$, Lemma~\ref{lem:lattice}(i) shows that $V\setminus D$ is connected.
\end{enumerate}
If no class has a finite component, then $\alpha^S=\alpha^b$ for a finite nonempty $S$ would make $S$ a class with finite components; so (a) is strict for every finite $S$.
Last claim ($d\ge2$): if $\Gamma_b=\partial D_1$ is finite, Lemma~\ref{lem:lattice}(ii) makes $D_1$ or $D_2$ finite; conversely $\partial D_b$ is finite.
\end{proof}

Part~(a) is \cite[Lemma~4.1, p.~24]{AD14}, proved there for weak limits from half-planes, with the equality case added; the argument for the inequality in finite volume is that of \cite[proof of Prop.~5, pp.~14--15]{NS01}.

\begin{lemma}[Finite volume]\label{lem:fvdroplet}
Let $G$ be a finite connected graph with i.i.d.\ atomless couplings and $H(\sigma)=-\sum_{e\in E_G}J_e\sigma_e$ on $\Sigt_{V_G}$. Let $\alpha_G:=\operatorname{argmin}H$, $b\in E_G$, $\alpha_G^b:=\operatorname{argmin}\{H(\sigma):\sigma_b\ne(\alpha_G)_b\}$, and let $\{D,V_G\setminus D\}$ be the classes, with $\alpha_G^b=\alpha_G^D$. Almost surely:
(i) for $S\subseteq V_G$ with $b\in\partial_GS$: $2E_{\alpha_G}(\partial_GS)=H(\alpha_G^S)-H(\alpha_G)\ge H(\alpha_G^b)-H(\alpha_G)$, with equality if and only if $\alpha_G^S=\alpha_G^b$;
(ii) for $S\notin\{\emptyset,V_G\}$: $E_{\alpha_G}(\partial_GS)>0$, and, if $b\notin\partial_GS$, $E_{\alpha_G^b}(\partial_GS)>0$;
(iii) both classes are connected.
\end{lemma}

Part~(iii) is \cite[Lemma~3.1, p.~6]{AH19}.

\begin{proof}
By the argument of Lemma~\ref{lem:fvnoties}, $H$ is almost surely injective.
(i) $\alpha_G^S$ has the $b$-parity reversed.
(ii) $\sigma^S\ne\sigma$ for $S\notin\{\emptyset,V_G\}$, since $G$ is connected. Apply this to $\sigma=\alpha_G$, the global minimizer, and to $\sigma=\alpha_G^b$, whose reversal $(\alpha_G^b)^S$ has the same $b$-parity when $b\notin\partial S$.
(iii) Let $D\ni x$ and let $D'$ be a component of $D$. As in Theorem~\ref{thm:C}(c), $\partial_GD'\subseteq\partial_GD$. If $b\notin\partial D'$, then $E_{\alpha_G^b}(\partial D')=-E_{\alpha_G}(\partial D')<0$, where $D'\notin\{\emptyset,V_G\}$ because $y\notin D'$; this contradicts (ii). So $b\in\partial D'$, and since $y\notin D$, $x\in D'$. Hence $D$ has a single component. The same argument applies to $V_G\setminus D\ni y$.
\end{proof}

\begin{lemma}[Box isoperimetry]\label{lem:iso}
Let $d\ge2$ and let $G$ be a free box or a torus with vertex set $\{1,\dots,N\}^d$ ($N\ge3$ for the torus). For $D\subseteq V_G$ put $k:=|\partial_GD|$. If $N>k$ and $N^{d-1}>2k$, then $\min(|D|,|V_G\setminus D|)\le k^2$.
\end{lemma}

\begin{proof}
Write $D^c:=V_G\setminus D$. A \emph{line in direction $i$} is a set $\{z:z_j=c_j\text{ for }j\ne i\}$; there are $N^{d-1}$ of them, each a path (free box) or a cycle (torus) of $N$ vertices.
\begin{enumerate}
\item \emph{Mixed lines.} A line meeting both $D$ and $D^c$ contains an edge of $\partial D$ in direction $i$. Distinct lines have disjoint edges, so at most $k$ lines per direction are mixed.
\item \emph{No two pure lines of opposite type.} Suppose $\ell\subseteq D$ and $\ell'\subseteq D^c$ are lines in direction $i$. For each value $t$ of coordinate $i$, join the points of $\ell$ and $\ell'$ with $z_i=t$ by a path inside the hyperplane $\{z_i=t\}$, which is a connected box or torus of dimension $d-1\ge1$. Each path crosses $\partial D$, and the $N$ paths lie in disjoint hyperplanes, so $k\ge N$, a contradiction.
\item \emph{Consequence per direction.} Let $\pi_i(Y)$ be the set of direction-$i$ lines meeting $Y$. If no direction-$i$ line lies in $D$, every line meeting $D$ is mixed and $|\pi_i(D)|\le k$. Otherwise, by step~2, no line lies in $D^c$, and $|\pi_i(D^c)|\le k$.
\item \emph{No mixing of cases.} If $|\pi_i(D)|\le k$ and $|\pi_j(D^c)|\le k$ for some $i\ne j$, then $|D|\le kN$ and $|D^c|\le kN$, so $N^d\le2kN$, contradicting $N^{d-1}>2k$. Hence either $|\pi_i(D)|\le k$ for all $i$, or $|\pi_i(D^c)|\le k$ for all $i$.
\item \emph{Conclusion.} In the first case, the points of $D$ on a direction-$1$ line lie on distinct direction-$2$ lines, so $|D|\le|\pi_1(D)|\cdot|\pi_2(D)|\le k^2$. The second case is symmetric.\qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(d)]
Write $P_i$ for $K^\#_{n_i}$, and work on the full-measure events of Lemma~\ref{lem:box} (in infinite volume) and of Remark~\ref{rem:fvbox} (in each finite volume).

\emph{Step 1: cylinder characterization.} Let $D$ be finite with $b\in\partial D$ and $A$ a cube with $D\subseteq A^\circ$. Then, almost surely, $\{\alpha^b=\alpha^D\}=\{\alpha^b|_A=(\alpha|_A)^D\}$. ($\Rightarrow$) is restriction. ($\Leftarrow$): by Lemma~\ref{lem:box}(b), $\alpha^b|_A=\eta^b_A$, so $\eta^b_A=(\alpha|_A)^D$; then by Lemma~\ref{lem:box}(c),(a), $\alpha^b=\alpha^{\eta^b_A}=\alpha^{(\alpha|_A)^D}=(\alpha^{\alpha|_A})^D=\alpha^D$. By Remark~\ref{rem:fvbox} the same identity holds $P_i$-almost surely once $A$ is good at $n_i$.

\emph{Step 2: convergence for fixed $D$.} The right side of Step~1 equals $\bigcup_{s=\pm}\{\alpha_b=s\}\cap\{\alpha^{-sb}|_A=(\alpha|_A)^D\}$, a finite union of cylinder events in the $\{\pm1\}$-valued edge coordinates on $E(A)$ of $\alpha=\alpha^*$ and of $\alpha^{\pm b}$. Such events are clopen, so their probabilities converge under weak convergence \cite[Thm.~2.1(v), p.~16]{B99}. This is (d-i); Steps~1--2 use neither connectivity of $D$ nor $d\ge2$.

\emph{Step 3: size law} ($d\ge2$). Fix $k\in\N$, and let $\mathfrak D_k$ be the set of finite connected $D\subset V$ with $|D\cap\{x,y\}|=1$ and $|\partial D|=k$. By Lemma~\ref{lem:lattice}(iii), $|D|\le k^2$, and $D$ is connected and contains $x$ or $y$, so $\mathfrak D_k$ is finite.
\emph{Infinite volume.} If $|\Gamma_b|=k<\infty$, the droplet is finite by (c), and $D_b\in\mathfrak D_k$ with $\alpha^b=\alpha^{D_b}$. Conversely, $\alpha^b=\alpha^D$ with $D\in\mathfrak D_k$ gives $\Gamma_b=\partial D$. The events $\{\alpha^b=\alpha^D\}$, $D\in\mathfrak D_k$, are disjoint, since $\alpha^D=\alpha^{D'}$ with $D,D'$ finite forces $D=D'$. So $\Pp(|\Gamma_b|=k)=\sum_{D\in\mathfrak D_k}\Pp(\alpha^b=\alpha^D)$.
\emph{Finite volume.} Let $i$ be so large that $N:=2n_i+1$ satisfies $N>k$ and $N^{d-1}>2k$, and that $Q(x,k^2+2)\subseteq Q(0,n_i-1)$; write $n:=n_i$. If $|\Gamma^{(n)}_b|=k$, then by Lemma~\ref{lem:iso} one class $D_n$ has at most $k^2$ vertices; by Lemma~\ref{lem:fvdroplet}(iii) it is connected, and it contains $x$ or $y$; so its graph distance from $x$ is at most $k^2$, and it lies in $Q(x,k^2+1)$; hence $D_n$ is a subset of $\Z^d$ inside the good region, $\partial_{G_n}D_n=\partial D_n$, and $D_n\in\mathfrak D_k$. Conversely, for $D\in\mathfrak D_k$, $\{\alpha^b_n=\alpha^D_n\}\subseteq\{|\Gamma^{(n)}_b|=k\}$. The events $\{\alpha^b_n=\alpha^D_n\}$, $D\in\mathfrak D_k$, are disjoint by the finite-volume version of the same argument. So, for all large $i$,
\[
P_i(|\Gamma^{(n_i)}_b|=k)=\sum_{D\in\mathfrak D_k}P_i(\alpha^b_{n_i}=\alpha^D_{n_i})\longrightarrow\sum_{D\in\mathfrak D_k}\Pp(\alpha^b=\alpha^D)=\Pp(|\Gamma_b|=k),
\]
by (d-i) and the finiteness of $\mathfrak D_k$.
\emph{From mass function to law.} Convergence of the mass function at every finite $k$, with a probability limit on $\N\cup\{\infty\}$, is weak convergence on the compact space $\N\cup\{\infty\}$: for continuous $\phi$ and $\varepsilon>0$ choose $K$ with $|\phi(m)-\phi(\infty)|<\varepsilon$ for $m\ge K$; then $\E\phi(Z_n)=\sum_{m<K}\phi(m)\Pp(Z_n=m)+\phi(\infty)\Pp(Z_n\ge K)\pm\varepsilon$, and $\Pp(Z_n\ge K)=1-\sum_{m<K}\Pp(Z_n=m)$ converges.
\end{proof}

\begin{remark}[Scope of (d)]\label{rem:scoped}
\begin{enumerate}
\item[(i)] For $D$ not connected both sides of (d-i) vanish: a finite class is connected by (c), and in finite volume by Lemma~\ref{lem:fvdroplet}(iii). In $d\ge2$ they also vanish unless $V\setminus D$ is connected.
\item[(ii)] (d-ii) fails in $d=1$: in the ring metastate of Theorem~\ref{thm:F}, $|\Gamma_b^{(L)}|=2$ for every $L$ while $|\Gamma_b|=1$.
\item[(iii)] Fixed boundary conditions are not covered by the framework as set up here, which is flip-symmetric. A reduction to a ghost vertex carrying the boundary couplings, with lines closed through the ghost vertex in Lemma~\ref{lem:iso}, may work, but we have not checked it.
\item[(iv)] By (c), a finite limit droplet is connected, with connected complement if $d\ge2$, and an infinite one has only infinite components; compare \cite[p.~7, footnote~2]{NS26}.
\end{enumerate}
\end{remark}

\section{Flexibility comparison: proof of Theorem~D}\label{sec:thmD}

\begin{definition}[Reconstruction from $A$-data]\label{def:recon}
Fix $A\in\cA$ with $|A|\ge2$, $A$-data $\omega_A$ satisfying X1, and $j\in\R^{E(A)}$. Put $\Phi^j_A(\eta,\eta'):=\Eext_A(\eta,\eta')+H^j_A(\eta)-H^j_A(\eta')$. Whenever the minimizers below are unique, define
$\zeta[j]:=\operatorname{argmin}_\eta\Phi^j_A(\eta,r)$ and $\Psi^j_A(\eta):=\Phi^j_A(\eta,\zeta[j])$; for $e\in E(A)$, $F_e[j]:=\frac12\min\{\Psi^j_A(\eta):\eta_e\ne\zeta[j]_e\}$, with minimizer $\eta^e[j]$; and $\alpha[j]:=\alpha^{\zeta[j]}$, $\alpha^e[j]:=\alpha^{\eta^e[j]}$.
\end{definition}

By Lemma~\ref{lem:box}(a),(b), at $j=J_{E(A)}$ these equal $\alpha|_A$, $\alpha$, $F_e$ and $\alpha^e$ almost surely.
This is the procedure of \cite[p.~8]{ADNS10}: sample the exterior data, then use item~4 of their Lemma~2.4 to read off the ground state as a function of the exterior data and the interior couplings; equivalently, it is $\alpha[J_B]$ of \cite[eqs.~(7)--(8), p.~7]{NS01}. By X2, $\omega_A$ carries no information on $J_{E(A)}$.

For distinct edges $a,b$ and $A\supseteq B_a\cup B_b$, and $s,t\in\{\pm\}$, put
\[
\psi(s,t):=\min\{\Psi_A(\eta):\eta_a=s\alpha_a,\ \eta_b=t\alpha_b\}.
\]
The four sets are nonempty: reversing an endpoint of $a$ that is not an endpoint of $b$ changes $\eta_a$ but not $\eta_b$, and vice versa. By Lemma~\ref{lem:box}(d), $\psi(s,t)$ does not depend on $A$.
The full form of Theorem~\ref{thm:D}, with this notation, is as follows; $j(t)$ denotes $J_{E(A)}$ with $J_b$ replaced by $J_b-t\alpha_b$, that is, $J_b$ moved by $t$ toward $C_b$.

\begin{theorem}[Theorem~\ref{thm:D}, full form]\label{thm:Dfull}
Assume \Hz\ and X1--X4. For distinct edges $a,b$, almost surely:
\begin{enumerate}
\item[(0)] $\psi(+,+)=0$; the three values $\psi(-,+),\psi(-,-),\psi(+,-)$ are positive and pairwise distinct; $2F_a=\min(\psi(-,+),\psi(-,-))$ and $2F_b=\min(\psi(+,-),\psi(-,-))$; and $b\in\Gamma_a\iff \psi(-,-)<\psi(-,+)$, $a\in\Gamma_b\iff \psi(-,-)<\psi(+,-)$.
\item[(a)] $b\in\Gamma_a\Rightarrow F_b\le F_a$.
\item[(b)] $F_a=F_b\iff(a\in\Gamma_b\text{ and }b\in\Gamma_a)\iff\Gamma_a=\Gamma_b\iff\alpha^a=\alpha^b$.
\item[(c)] With $F_a^{\neg b}:=\frac12\psi(-,+)$ and $A_{ab}:=\frac12\psi(-,-)$, for $0\le t<F_b$: $\zeta[j(t)]=\alpha|_A$, so the ground state does not change; $F_b[j(t)]=F_b-t$; and $F_a[j(t)]=\min(F_a^{\neg b},A_{ab}-t)=\min(F_a,A_{ab}-t)$. Moreover, for $t\ne A_{ab}-F_a^{\neg b}$, $b\in\Gamma_a[j(t)]$ if and only if $A_{ab}-t<F_a^{\neg b}$; here $\Gamma_a[j(t)]\cap E(A)$ is the contour of $\eta^a[j(t)]$, which is the $(-,-)$-minimizer or the $(-,+)$-minimizer of $\Psi_A$.
\end{enumerate}
\end{theorem}

\begin{proof}
(0) The four sets partition $\Sigt_A$. $\alpha|_A$ is the unique zero of $\Psi_A$ and lies in $(+,+)$. The other three minima are attained at distinct configurations, so they are distinct by injectivity (Lemma~\ref{lem:box}(a)), and positive. Lemma~\ref{lem:box}(b) with $e=a$ gives $2F_a=\min$ over $\{\eta_a\ne\alpha_a\}=(-,+)\cup(-,-)$. Moreover $b\in\Gamma_a$ iff $\alpha^a_b\ne\alpha_b$, iff $(\eta^a_A)_b\ne\alpha_b$ (as $\alpha^a|_A=\eta^a_A$ and $b\in E(A)$), iff the minimizer lies in $(-,-)$, iff $\psi(-,-)<\psi(-,+)$. The same holds with $a$ and $b$ exchanged.

(a) If $\psi(-,-)<\psi(-,+)$, then $2F_a=\psi(-,-)\ge\min(\psi(+,-),\psi(-,-))=2F_b$.

(b) Let $\psi^*$ be the smallest of the three distinct values. If $\psi^*=\psi(-,-)$, then $2F_a=2F_b=\psi(-,-)$, both membership conditions in (0) hold, and $\eta^a_A=\eta^b_A$ (the same $(-,-)$-minimizer), so $\alpha^a=\alpha^b$ and $\Gamma_a=\Gamma_b$. If $\psi^*=\psi(-,+)$, then $2F_a=\psi(-,+)<\min(\psi(+,-),\psi(-,-))=2F_b$. If $\psi^*=\psi(+,-)$, then $2F_b<2F_a$. So $F_a=F_b\iff \psi^*=\psi(-,-)\iff(a\in\Gamma_b$ and $b\in\Gamma_a)$. If $\alpha^a=\alpha^b$ then $\Gamma_a=\Gamma_b$; if $\Gamma_a=\Gamma_b$, then $b\in\Gamma_b=\Gamma_a$ and $a\in\Gamma_a=\Gamma_b$.

(c) $H^{j(t)}_A(\eta)=H_A(\eta)+t\alpha_b\eta_b$, so for every $\eta$, $\Phi^{j(t)}_A(\eta,\alpha|_A)=\Psi_A(\eta)+t\alpha_b(\eta_b-\alpha_b)=\Psi_A(\eta)-2t\1\{\eta_b\ne\alpha_b\}$. On $\{\eta_b=\alpha_b\}$ this equals $\Psi_A(\eta)>0$ for $\eta\ne\alpha|_A$; on $\{\eta_b\ne\alpha_b\}$ it is at least $2F_b-2t>0$, because the minimum of $\Psi_A$ there is $2F_b$ (Lemma~\ref{lem:box}(b)). So $\alpha|_A$ is the unique minimizer, $\zeta[j(t)]=\alpha|_A$, and $\Psi^{j(t)}_A=\Psi_A-2t\1\{\eta_b\ne\alpha_b\}$. Within each of the four sets the shift is constant, so the minimizers are unchanged and only $\psi(\cdot,-)$ decreases by $2t$. Hence $2F_b[j(t)]=\min(\psi(+,-),\psi(-,-))-2t$ and $2F_a[j(t)]=\min(\psi(-,+),\psi(-,-)-2t)$. The identity $\min(F^{\neg b},A-t)=\min(F^{\neg b},A,A-t)=\min(F_a,A-t)$ completes the formula. The minimizer for $a$ is the $(-,-)$ one if and only if $A_{ab}-t<F_a^{\neg b}$.
\end{proof}

\begin{corollary}\label{cor:NS}
Almost surely, in every X1--X4 metastate:
\begin{enumerate}
\item (compare \cite[Lemma~2.5, pp.~7--8]{NS22}) if $F_{b_1}>F_{b_2}$ then $b_1\notin\Gamma_{b_2}$; mutual membership implies the same droplet; equal flexibilities imply the same droplet;
\item (a variant of \cite[Lemma~2.6, p.~8]{NS22}; compare \cite[Lemma~2.3, p.~10]{NS26}) for $0<t<F_b$, the decrease $F_a-F_a[j(t)]=F_a-\min(F_a,A_{ab}-t)$ lies in $[0,t]$; it equals $t$ if and only if $b\in\Gamma_a$; and for $t\ne A_{ab}-F_a^{\neg b}$ it is positive if and only if $b\in\Gamma_a[j(t)]$;
\item (\cite[Lemma~6.2, p.~23]{NS22}) if $b\in\Gamma_a$, then $b\in\Gamma_a[j(t)]$ for every $t\in[0,F_b)$, since $A_{ab}-t<F_a^{\neg b}-t\le F_a^{\neg b}$;
\item if $a\in\Gamma_b$, then $A_{ab}=F_b$, so $F_a=\min(F_a^{\neg b},F_b)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Parts~1--3 restate Theorem~\ref{thm:Dfull}. For the decrease in part~2: if $A_{ab}<F_a^{\neg b}$, it equals $A_{ab}-(A_{ab}-t)=t$; otherwise it equals $\max(0,F_a^{\neg b}-A_{ab}+t)<t$. Part~4: $a\in\Gamma_b$ means $\psi(-,-)<\psi(+,-)$, so $2F_b=\psi(-,-)=2A_{ab}$.
\end{proof}

The equal-flexibility half of part~1 is obtained here from the no-ties property of Lemma~\ref{lem:noties} directly in infinite volume, without passing finite-volume events to the limit.

\section{Energy at infinity and coexistence: proof of Theorem~E}\label{sec:thmE}

For $\sigma\in G(J)$, $\Fint_b(J,\sigma):=\inf\{E_\sigma(\partial S):S\text{ finite},\ b\in\partial S\}$ \cite[eq.~(7), p.~9]{AD14}, and $\Cint_b(J,\sigma):=\inf\{J':\sigma\in G(J^{b\to J'})\}$ if $\sigma_b=+1$ and $\sup\{J':\sigma\in G(J^{b\to J'})\}$ if $\sigma_b=-1$ \cite[p.~8]{AD14}, where $J^{b\to J'}$ is $J$ with $J_b$ replaced by $J'$.

\begin{proof}[Proof of Theorem~\ref{thm:E}]
Work on the events of Lemma~\ref{lem:box}, Theorem~\ref{thm:C} and Proposition~\ref{prop:Cb}.

(a) The inequality is Theorem~\ref{thm:C}(a) with the infimum taken. Since $\alpha=\alpha^{\alpha_bb}$ (Proposition~\ref{prop:Cb}), $E_\alpha(\partial S)=\alpha_bJ_b+\sum_{\partial S\setminus\{b\}}J_e\alpha^{\alpha_bb}_e$ for $b\in\partial S$; taking the infimum gives the formula. If the droplet is finite, $F_b=E_\alpha(\partial D_b)$ (Theorem~\ref{thm:C}(c)), so the infimum is attained and equals $F_b$. If $E_\alpha(\partial S)=F_b$ for some finite $S$, then $\alpha^b=\alpha^S$ by Theorem~\ref{thm:C}(a), so the droplet is finite.

(b) If the droplet is finite, $E_{\alpha^b}(\partial D_b)=-E_\alpha(\partial D_b)=-F_b<0$, so $\alpha^b\notin G(J)$.

(b$'$)
\begin{enumerate}
\item \emph{Finiteness.} The term $S=\{x\}$ gives $c^s_b\le\sum_{e\ni x,e\ne b}|J_e|<\infty$. For the lower bound, for $b\in\partial S$, $\sum_{\partial S\setminus b}J_e\alpha^{sb}_e=E_{\alpha^{sb}}(\partial S)-sJ_b$, and $E_{\alpha^{sb}}(\partial S)\ge-F_b$ by Theorem~\ref{thm:C}(a),(b), as $\alpha^{sb}\in\{\alpha,\alpha^b\}$. So $c^s_b\ge-F_b-sJ_b>-\infty$.
\item \emph{Independence.} $c^s_b$ is an infimum over countably many $S$ of measurable functions of $(\alpha^{sb},J_{E\setminus\{b\}})$, with $\alpha^{sb}$ a coordinate of $\omega_{B_b}$. By X2 with $A=B_b$, $J_b$ is independent of $(\omega_{B_b},J_{E\setminus\{b\}})$.
\item \emph{Ground-state criterion.} For finite nonempty $S$ with $b\notin\partial S$, $E_{\alpha^{sb}}(\partial S)>0$, by Lemma~\ref{lem:box}(e) if $\alpha^{sb}=\alpha$ and by Theorem~\ref{thm:C}(b) if $\alpha^{sb}=\alpha^b$. For $b\in\partial S$, $E_{\alpha^{sb}}(\partial S)=sJ_b+\sum_{\partial S\setminus b}J_e\alpha^{sb}_e$. Hence $\alpha^{sb}\in G(J)$ if and only if $sJ_b+c^s_b\ge0$.
\item \emph{Sandwich for $C_b$.} Suppose $J_b>C_b$, so $\alpha=\alpha^{+b}$ and $\alpha^b=\alpha^{-b}$. For finite $S$ with $b\in\partial S$: Theorem~\ref{thm:C}(a) gives $J_b+\sum_{\partial S\setminus b}J\alpha^{+b}\ge F_b=J_b-C_b$, so $c^+_b\ge-C_b$; Theorem~\ref{thm:C}(b) gives $-J_b+\sum_{\partial S\setminus b}J\alpha^{-b}\ge-F_b=C_b-J_b$, so $c^-_b\ge C_b$. The case $J_b<C_b$ is symmetric and gives the same two inequalities.
\item \emph{Coexistence.} $\alpha$ is always in $G(J)$. If $J_b>C_b$, $\Coex_b=\{\alpha^{-b}\in G\}=\{J_b\le c^-_b\}$, and $J_b\ge-c^+_b$ holds automatically because $J_b>C_b\ge-c^+_b$. The case $J_b<C_b$ is symmetric, and $J_b\ne C_b$ almost surely.
\item \emph{Leak.} If $J_b>C_b$: $\Fint_b=J_b+c^+_b$ and $F_b=J_b-C_b$, so $F_b<\Fint_b$ iff $C_b>-c^+_b$. If $J_b<C_b$: $\Fint_b=-J_b+c^-_b$ and $F_b=C_b-J_b$, so $F_b<\Fint_b$ iff $C_b<c^-_b$.
\end{enumerate}

(c) Let $\mathfrak G:=(C_b,c^+_b,c^-_b)$, independent of $J_b\sim\nu$. By (b$'$) and Fubini's theorem,
\[
\begin{aligned}
\Pp(F_b<\Fint_b)&=\E\bigl[\nu((C_b,\infty))\1\{C_b>-c^+_b\}+\nu((-\infty,C_b))\1\{C_b<c^-_b\}\bigr],\\
\Pp(\Coex_b)&=\E\bigl[\nu([-c^+_b,c^-_b])\bigr].
\end{aligned}
\]
($\Rightarrow$) If the first is positive, $\Pp(C_b>-c^+_b$ or $C_b<c^-_b)>0$. On that event $-c^+_b<c^-_b$ by the sandwich, so $\nu([-c^+_b,c^-_b])>0$ by \Hfs.
($\Leftarrow$) If the second is positive, $\Pp(-c^+_b<c^-_b)>0$, since a one-point interval is $\nu$-null. On $\{-c^+_b<c^-_b\}$, $C_b>-c^+_b$ or $C_b<c^-_b$, and \Hfs\ gives $\nu((C_b,\infty))>0$ and $\nu((-\infty,C_b))>0$, so the integrand is positive.

(d) $\Coex_b$ requires two elements of $G(J)$, $\alpha$ and $\alpha^b$, that differ at $b$. So $\Pp(\Coex_b)=0$, and by (c), $F_b=\Fint_b(J,\alpha)$ almost surely. Now let $\alpha_b=+$. Then $J_b-C_b=J_b+c^+_b$, so $C_b=-c^+_b$. By (b$'$) applied with $J_b$ replaced by $J'$ ($c^+_b$ and the conditions with $b\notin\partial S$ do not involve $J_b$), $\alpha\in G(J^{b\to J'})$ iff $J'\ge-c^+_b$. So $\Cint_b(J,\alpha)=-c^+_b=C_b$. The case $\alpha_b=-$ gives $C_b=c^-_b=\Cint_b(J,\alpha)$. (The formula for $\Cint$ is \cite[Lemma~2.6, p.~8]{AD14}: $\sigma_eC_e(J,\sigma)=-\inf_{A:e\in\partial A}\sum_{\partial A\setminus e}J\sigma$.)
\end{proof}

The correspondence between flipping critical droplets of a ground state and ground states with a shifted critical value is studied in \cite[Prop.~2.7, p.~10]{AD14}.

\begin{remark}[Which direction uses which support property]\label{rem:support}
The implication from leak to coexistence needs $\nu([-c^+,c^-])>0$ whenever $-c^+<c^-$; Theorem~\ref{thm:F} shows that it fails without \Hfs.
The implication from coexistence to leak needs $\nu((C,\infty))>0$ and $\nu((-\infty,C))>0$ at $C=C_b$, for which support unbounded on both sides suffices. Some support condition is needed: in the abstract setting, $C_b=-c^+_b<c^-_b$ with $\nu((-\infty,C_b))=0$ gives coexistence without leak.
\end{remark}

\begin{remark}[Window identity]\label{rem:window}
For a cube $W\ni b$, Lemma~\ref{lem:box}(b) and the definition of $\Phi_W$ give $2F_b=\Psi_W(\alpha^b|_W)=\Eext_W(\alpha^b|_W,\alpha|_W)+2E_\alpha(\Gamma_b\cap E(W))$, so
\[
F_b-E_\alpha(\Gamma_b\cap E(W))=\tfrac12\Eext_W(\alpha^b|_W,\alpha|_W).
\]
For weak limits of $K^\#_n$ this is at most $\sum_{\partial W}|J_e|$ in absolute value, since the bound of Lemma~\ref{lem:fvframework} is a closed condition. The energy identity $F_b=E_\alpha(\Gamma_b)$, compare \cite[eq.~(4), p.~7]{NS22}, therefore holds exactly when the exterior term vanishes in the limit; it holds for finite droplets (Theorem~\ref{thm:C}(c)) and fails in Theorem~\ref{thm:F}.
\end{remark}

\begin{remark}[Strips]
Lemma~\ref{lem:box} and Theorems~\ref{thm:C}(a)--(c), \ref{thm:D} and~\ref{thm:E} use only the local structure of $\Z^d$. On strips and cylinders, the ground-state pair is almost surely unique for a broad class of atomless laws \cite[Thm.~A]{P2}, which is the hypothesis of Theorem~\ref{thm:E}(d); we have not written out the framework on strips, so we do not claim the strip analogue of Theorem~\ref{thm:E}(d).
\end{remark}

\section{A one-dimensional example: proof of Theorem~F}\label{sec:thmF}

Let $d=1$, with edges $\langle i,i+1\rangle$, and assume \Hz, $p=\nu((0,\infty))\in(0,1)$ and $m=\operatorname{ess\,inf}|J|>0$, that is, $\nu((-m,m))=0$ and $\nu(\{|J|<m+\varepsilon\})>0$ for every $\varepsilon>0$.
The ring of length $L\ge3$ has vertex set $V_L:=\{-\lfloor L/2\rfloor,\dots,L-1-\lfloor L/2\rfloor\}$, the consecutive edges of $V_L$, and one wrap edge with an independent coupling of law $\nu$; it is the $d=1$ torus. $K^\#_L$ is defined by the formulas of Section~\ref{sec:finvol} on $V_L$, and the proof of Proposition~\ref{prop:closure}(b) applies verbatim. Good sets are the intervals $A\subseteq V_L\setminus\{\min V_L,\max V_L\}$. For an interval $A$ let $\pi(\eta):=\prod_{e\in E(A)}\eta_e$, the relative sign of the two ends of $A$ ($\pi:=1$ if $|A|\le1$).

The limit in Theorem~\ref{thm:F}(i) is $K^\#:=\Law(J,\omega(J,\zeta))$, where $\zeta$ is a fair $\pm1$ coin independent of $J$, and for every interval $A\in\cA$ and $\eta,\eta'\in\Sigt_A$:
\begin{itemize}
\item $\alpha^\eta$ is the configuration with $\alpha^\eta|_A=\eta$ and $\alpha^\eta_e=\sgn J_e$ for all $e\notin E(A)$;
\item $\Eext_A(\eta,\eta')=2m\bigl(\1\{\pi(\eta)\ne\zeta_A\}-\1\{\pi(\eta')\ne\zeta_A\}\bigr)$, with $\zeta_A:=\zeta\prod_{e\in E(A)}\sgn J_e$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
\emph{Finite-volume formula} \cite[pp.~12--13]{NS22}. Let $A$ be a good interval and $R_A:=(\text{ring edges})\setminus E(A)$, a path of $L-|E(A)|$ edges. Put $P_R:=\prod_{e\in R_A}\sgn J_e$, $m_R:=\min_{e\in R_A}|J_e|$, and let $e^*_R$ be the (almost surely unique) minimizer. On a ring an edge configuration $\tau$ is admissible if and only if $\prod_e\tau_e=1$, so the $\sigma$ with $\sigma|_A=\eta$ correspond to the $\tau$ on $R_A$ with $\prod_{R_A}\tau_e=\pi(\eta)$. Minimizing $-\sum_{R_A}J_e\tau_e$ under this constraint, all edges of $R_A$ are satisfied if $P_R=\pi(\eta)$, and otherwise exactly the weakest edge $e^*_R$ is unsatisfied, since an odd number must be. Hence $g(\eta)=-\sum_{R_A}|J_e|+2m_R\1\{\pi(\eta)\ne P_R\}$ and
\[
\Eext_{A,L}(\eta,\eta')=2m_R\bigl(\1\{\pi(\eta)\ne P_R\}-\1\{\pi(\eta')\ne P_R\}\bigr).
\]
$\alpha_L^\eta$ equals $\eta$ on $E(A)$ and $\sgn J$ on $R_A$, except that $e^*_R$ is reversed when $\pi(\eta)\ne P_R$. Also $P_R=P_L\prod_{E(A)}\sgn J_e$ with $P_L:=\prod_{\text{all ring edges}}\sgn J_e$. For $A=B_b$ this is the critical value of \cite[p.~12]{NS22}: $C_b^{(L)}=-P'm_L$ with $P'=\prod_{e\ne b}\sgn J_e$ and $m_L=\min_{e\ne b}|J_e|$.

(i) Fix a window $W=[-w,w]$ and finitely many intervals $A_1,\dots,A_r\subseteq W$, and consider the finitely many coordinates: $J$ on $E(W)$, the edge values on $E(W)$ of the states $\alpha^\eta$, and the $\Eext$ for these $A_i$.
\begin{enumerate}
\item Let $\mathfrak G_L:=\bigcap_i\{e^*_{R_{A_i}}\notin E(W)\}$. On $\mathfrak G_L$ these coordinates equal $\Xi_W(J_{E(W)},P_L,(m_{R_{A_i}})_i)$, where $\Xi_W$ is the formula above with $\zeta$ replaced by $P_L$ and $m$ by $m_{R_{A_i}}$.
\item The couplings on $R_{A_i}$ are i.i.d.\ and atomless, so the minimizer is uniform on $R_{A_i}$ and $\Pp(\mathfrak G_L^c)\le r|E(W)|/(L-|E(W)|)\to0$.
\item $P_L=(\prod_{E(W)}\sgn J_e)Q_L$, where $Q_L$, the product over the other ring edges, is independent of $J_{E(W)}$ and $\Pp(Q_L=1)=(1+(2p-1)^{L-|E(W)|})/2\to1/2$. So $(J_{E(W)},P_L)$ converges in law to $(J_{E(W)},\zeta)$ with $\zeta$ fair and independent of $J_{E(W)}$.
\item $m_{R_A}\ge m$ and $\Pp(m_{R_A}>m+\varepsilon)\le\nu(|J|>m+\varepsilon)^{L-|E(W)|}\to0$, so $m_{R_A}\to m$ in probability; joint convergence follows.
\item $\Xi_W$ is continuous off $\{J_e=0\text{ for some }e\in E(W)\}$, a null set, and the mapping theorem \cite[Thm.~2.7, p.~21]{B99} gives convergence of $\Law(\Xi_W(\dots))$ to the corresponding marginal of $K^\#$.
\item On $\mathfrak G_L^c$, of vanishing probability, the coordinates may differ, which does not affect the limit.
\end{enumerate}
The limits for nested windows are consistent ($\zeta$ is fair and independent of $J_{E(W)}$ for every $W$), so $K^\#$ is well defined, with $\zeta$ independent of $J$, by Kolmogorov's extension theorem. Translation invariance holds because the formula is covariant and $(\theta_vJ,\zeta)$ has the law of $(J,\zeta)$. X1--X4 follow from Proposition~\ref{prop:closure}(b).

(ii) $\alpha\in G(J)$, since $E_\alpha(\partial S)=\sum_{\partial S}|J_e|\ge0$. Let $\sigma\in G(J)$. If $\sigma$ had two unsatisfied edges, the vertices strictly between them would form a finite $S$ with $\partial S=\{e,e'\}$ and $E_\sigma(\partial S)<0$. If $\sigma$ has one unsatisfied edge $e$, then $|J_e|>m$ almost surely by \Hz, and among the infinitely many i.i.d.\ other edges some $e'$ has $|J_{e'}|<|J_e|$ almost surely; the interval between $e$ and $e'$ gives $E_\sigma(\partial S)\le-|J_e|+|J_{e'}|<0$. So $\sigma=\alpha$.

(iii) $\alpha^b=\alpha^{\hat\eta_b}$ equals $-\alpha_b$ on $b$ and $\sgn J$ elsewhere, that is, $\alpha$ with the half-line $\{x+1,x+2,\dots\}$ reversed, and $\Gamma_b=\{b\}$. For $A=B_b$, $\pi(\pm b)=\pm1$ and $\zeta_{B_b}=\zeta\sgn J_b$, so $\Eext_{B_b}(+b,-b)=2m(\1\{\zeta\sgn J_b=-1\}-\1\{\zeta\sgn J_b=+1\})=-2m\zeta\sgn J_b$ and $C_b=-m\zeta\sgn J_b$. Given $J$, $\xi'=\zeta\sgn J_b$ is a fair coin, so it is independent of $J$. Since $|J_b|>m$ almost surely, $F_b=|J_b+m\zeta\sgn J_b|=|J_b|+\zeta m$.

(iv) If $C_b=\phi(J)$ almost surely, then $\zeta=-\phi(J)\sgn(J_b)/m$ would be measurable with respect to the completion of $\sigma(J)$, contradicting independence and non-degeneracy. $E_\alpha(\Gamma_b)=|J_b|\ne|J_b|\pm m$. For finite $S$ with $b\in\partial S$, $|\partial S|\ge2$, so $E_\alpha(\partial S)=\sum_{\partial S}|J_e|\ge|J_b|+\inf_{e\ne b}|J_e|=|J_b|+m$; intervals ending at edges with $|J_e|\downarrow m$ approach this value, which is attained only if some $|J_e|=m$, an event of probability $0$. The last claim follows from (ii) and (iii).

(v) The classes are the two half-lines. On the ring, admissible edge configurations have product $1$, so $\alpha_L$ and $\alpha_L^b$ differ on an even number of edges. By the finite-volume formula ($A=\emptyset$ and $A=B_b$), $\alpha_L$ agrees with $\sgn J$ except on at most one edge (the weakest ring edge, if $P_L=-1$), and $\alpha_L^b$ equals $-\alpha_{L,b}$ on $b$ and agrees with $\sgn J$ off $b$ except on at most one edge $e^*_{R_{B_b}}$. So off $b$ they differ on at most two edges, and they differ at $b$. The total number of differences is even and lies in $\{1,2,3\}$, hence equals $2$.
\end{proof}

When $m=0$ the formula gives $C_b=0$, as in \cite[p.~12]{NS22}.

\section{Single-site critical droplets: proof of Theorem~G}\label{sec:thmG}

\subsection{Two flexibility bounds}

\begin{lemma}[Flexibility bounds]\label{lem:E2}
Assume \Hz\ and X1--X4. Almost surely, for all edges:
\begin{enumerate}
\item for $e=\langle p,q\rangle$, $F_e\ge J_e\alpha_e-\lambda_e^p$; and if $|J_e|>\lambda_e^p$, then $\alpha_e=\sgn J_e$ and $F_e\ge|J_e|-\lambda_e^p$;
\item for every simple cycle $C\ni e$, some $e'\in C\setminus\{e\}$ lies in $\Gamma_e$; hence $F_e\ge F_{e'}\ge\min_{e''\in C\setminus\{e\}}F_{e''}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $e\in\partial\{p\}$, so Theorem~\ref{thm:C}(b) gives $E_{\alpha^e}(\partial\{p\})\ge-F_e$. Since $\alpha^e_e=-\alpha_e$, $F_e\ge-E_{\alpha^e}(\partial\{p\})=J_e\alpha_e-\sum_{e'\ni p,e'\ne e}J_{e'}\alpha^e_{e'}\ge J_e\alpha_e-\lambda_e^p$. If $|J_e|>\lambda_e^p$, then $E_\alpha(\partial\{p\})>0$ (Lemma~\ref{lem:box}(e)) gives $J_e\alpha_e>-\lambda_e^p>-|J_e|$, so $J_e\alpha_e=|J_e|$. (This is \cite[Prop.~2.6, p.~9]{ADNS10}: super-satisfied edges are satisfied in every ground state.)
(2) $\Gamma_e=\partial D$ for a class $D$. A closed walk crosses $\partial D$ an even number of times, and $e\in C\cap\partial D$, so some $e'\ne e$ in $C$ lies in $\Gamma_e$. Then $F_{e'}\le F_e$ by Theorem~\ref{thm:Dfull}(a).
\end{proof}

\begin{lemma}[Single-site criterion]\label{lem:E1}
Assume \Hz\ and X1--X4. Almost surely, for every $b=\langle x,y\rangle$:
\begin{enumerate}
\item if $e=\langle x,z\rangle\ne b$ and $e\notin\Gamma_b$, then $F_e\le2\sum_{e'\ni x,\,e'\notin\Gamma_b}J_{e'}\alpha_{e'}\le2\lambda_b^x$;
\item consequently, if $F_e>2\lambda_b^x$ for every $e\ni x$ with $e\ne b$, then $\partial\{x\}\subseteq\Gamma_b$, $\alpha^b=\alpha^{\{x\}}$, $\Gamma_b=\partial\{x\}$ and $F_b=E_\alpha(\partial\{x\})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $A$ be a cube with $x\in A^\circ$, so $\partial\{x\}\subseteq E(A)$, and let $\eta^b:=\eta^b_A=\alpha^b|_A$ and $\eta':=(\eta^b)^{\{x\}}$. By Lemma~\ref{lem:box}(c), $\Psi_A(\eta')=2F_b+2E_{\alpha^b}(\partial\{x\})$. Next, $\eta'_e=-\alpha^b_e=-\alpha_e$, because $e\notin\Gamma_b$ and $e\in\partial\{x\}$, so $\Psi_A(\eta')\ge2F_e$ by Lemma~\ref{lem:box}(b). By Theorem~\ref{thm:C}(a) with $S=\{x\}$, $F_b\le E_\alpha(\partial\{x\})$. Therefore $2F_e\le2E_\alpha(\partial\{x\})+2E_{\alpha^b}(\partial\{x\})=2\sum_{e'\ni x}J_{e'}(\alpha_{e'}+\alpha^b_{e'})$. Terms with $e'\in\Gamma_b$ vanish (this includes $b$), and terms with $e'\notin\Gamma_b$ equal $2J_{e'}\alpha_{e'}$.
(2) By (1), every $e\ni x$ lies in $\Gamma_b$. Let $D_1\ni x$ be the class of $x$. Every neighbour $z$ of $x$ satisfies $\langle x,z\rangle\in\partial D_1$, so $z\notin D_1$. Thus $\{x\}$ is a finite connected component of $D_1$, and Theorem~\ref{thm:C}(c) gives $\alpha^b=\alpha^{\{x\}}$. Then $\Gamma_b=\partial\{x\}$, and $F_b=E_\alpha(\partial\{x\})$ by Theorem~\ref{thm:C}(a).
\end{proof}

\subsection{The event \texorpdfstring{$\cE_b$}{E\_b}}

Let $d\ge2$, $b=\langle x,y\rangle$ and $u:=y-x$. Let $\cV$ be the set of the $2(d-1)$ unit vectors orthogonal to $u$, and fix $w\in\cV$ (in Theorem~\ref{thm:G}(iii), $w:=e_1$ if $u\ne\pm e_1$ and $w:=e_2$ otherwise). The tree $T_b$ consists of the following edges $g$, each with a designated endpoint $p(g)$:
\[
\begin{array}{ll}
g_{1,v}:=\langle y,y+v\rangle,\ v\in\cV, & p(g_{1,v})=y+v;\\
g_{2,v}:=\langle y+v,x+v\rangle,\ v\in\cV, & p(g_{2,v})=x+v;\\
g_3:=\langle x+w,x+w-u\rangle, & p(g_3)=x+w-u;\\
g_4:=\langle x+w-u,x-u\rangle, & p(g_4)=x-u.
\end{array}
\]
$T_b$ is a tree: it is connected, with $2|\cV|+3$ vertices $y$, $y+v$, $x+v$, $x+w-u$, $x-u$ and $2|\cV|+2$ edges.
$p(g)$ is the endpoint farther from the root $y$, so $g\mapsto p(g)$ is a bijection onto the non-root vertices.
$x\notin T_b$, and $T_b$ contains every neighbour of $x$.
Let $\lambda:=\lambda_b^x$ and $\mu(g):=|J_g|-\lambda_g^{p(g)}$.

\begin{definition}\label{def:Eb}
$\cE^T_b:=\bigcap_{g\in T_b}\{\mu(g)>2\lambda\}$ and $\cE_b:=\{|J_b|>3\lambda\}\cap\cE^T_b$.
\end{definition}

$\cE_b$ depends only on the couplings of the set $\Omega_b$ of edges in the stars of $x$ and of the $p(g)$, all of which have both endpoints in $Q(x,2)$; $\cE^T_b$ does not involve $J_b$.

\begin{lemma}[Stars]\label{lem:stars}
Let $P_b:=\{p(g):g\in T_b\}$. Then: $\operatorname{star}(x)\cap T_b=\emptyset$ and $b\notin T_b$; $b\notin\operatorname{star}(p)$ for every $p\in P_b$; $\operatorname{star}(x-u)\cap T_b=\{g_4\}$, and $\operatorname{star}(x-u)\ni\langle x-u,x\rangle$; $\operatorname{star}(x+w-u)\cap T_b=\{g_3,g_4\}$; $\operatorname{star}(x+v)\cap T_b=\{g_{2,v}\}$ for $v\ne w$, $\operatorname{star}(x+w)\cap T_b=\{g_{2,w},g_3\}$, and $\operatorname{star}(x+v)\ni\langle x+v,x\rangle$; and $\operatorname{star}(y+v)\cap T_b=\{g_{1,v},g_{2,v}\}$.
\end{lemma}

\begin{proof}
Write points as $x+(au+c)$ with $a\in\Z$ and $c\perp u$, abbreviated $(a,c)$. The tree vertices are $y=(1,0)$, $y+v=(1,v)$, $x+v=(0,v)$, $x+w-u=(-1,w)$ and $x-u=(-1,0)$; they are distinct for distinct $v\in\cV$, and none equals $x=(0,0)$. Reading off the endpoint pairs (with $v'$ ranging over $\cV$):
at $(-1,0)$ only $g_4=\{(-1,w),(-1,0)\}$ has this endpoint;
at $(-1,w)$, $g_3=\{(0,w),(-1,w)\}$ and $g_4$;
at $(0,v)$, $g_{2,v}=\{(1,v),(0,v)\}$, and $g_3$ if and only if $v=w$, while no $g_{1,v'}=\{(1,0),(1,v')\}$ and no $g_4$ has an endpoint with $a=0$;
at $(1,v)$, $g_{1,v}$ and $g_{2,v}$, while $g_3,g_4$ have no endpoint with $a=1$ and $g_{1,v'},g_{2,v'}$ for $v'\ne v$ have endpoints $(1,0),(1,v'),(0,v')\ne(1,v)$;
at $x=(0,0)$ no tree edge, since every tree endpoint has $a\ne0$ or $c\ne0$; $b=\{(0,0),(1,0)\}$ has endpoint $x$, so $b\notin T_b$.
The endpoints $x=(0,0)$ and $y=(1,0)$ of $b$ are not designated endpoints, which are $(1,v),(0,v),(-1,w),(-1,0)$; so $b\notin\operatorname{star}(p)$ for $p\in P_b$. The edges $\langle x-u,x\rangle$ and $\langle x+v,x\rangle$ are edges at $x$.
\end{proof}

\paragraph{Levels.} Put $L_1:=\{g_4\}\cup\{g_{2,v}:v\ne w\}$, $L_2:=\{g_3\}\cup\{g_{1,v}:v\ne w\}$, $L_3:=\{g_{2,w}\}$ and $L_4:=\{g_{1,w}\}$. By Lemma~\ref{lem:stars}, for $g$ in level $k\ge2$ the star of $p(g)$ contains, besides $g$, exactly one tree edge, which is in level $k-1$; for $g\in L_1$ it contains no other tree edge.

\begin{definition}[The condition \Cf]\label{def:C5}
With $\mathcal S:=\supp|J|$: there are $\delta>0$, $\eta>0$ and $t_1<t_2<t_3<t_4$ in $\mathcal S$ such that $\Pp(|J|<\delta)>0$, $t_1-\eta\ge(6d-3)\delta$, and $t_{k+1}-t_k\ge2\eta+(6d-4)\delta$ for $k=1,2,3$.
\end{definition}

\begin{lemma}\label{lem:C5}
\Cf\ holds if $\sup\mathcal S/\inf\mathcal S=\infty$, that is, if $0\in\mathcal S$ or $\mathcal S$ is unbounded. It also holds if $\mathcal S\supseteq[m,M]$ with $m=\inf\mathcal S>0$ and $M>(24d-15)m$.
\end{lemma}

\begin{proof}
\emph{Case $\inf\mathcal S=0$.} Since $\Pp(|J|=0)=0$, $\Pp(0<|J|<\varepsilon)>0$ for every $\varepsilon>0$, so $\mathcal S$ contains points in $(0,\varepsilon]$ for every $\varepsilon$, in particular four points $t_1<\dots<t_4$ in $(0,\infty)$. Take $\eta<\min(t_1,\min_k(t_{k+1}-t_k))/2$, then $\delta>0$ small enough for the two inequalities; $\Pp(|J|<\delta)>0$ because $0\in\mathcal S$.
\emph{Case $\inf\mathcal S=s_->0$ and $\mathcal S$ unbounded.} Take $\delta:=2s_-$, so that $\Pp(|J|<\delta)>0$, and $\eta:=s_-$. Choose $t_1\in\mathcal S$ with $t_1\ge(6d-3)\delta+\eta$, then $t_{k+1}\in\mathcal S$ with $t_{k+1}\ge t_k+2\eta+(6d-4)\delta$.
\emph{Interval case.} Put $\delta:=m(1+\varepsilon)$, $t_1:=(6d-3)\delta+\eta$ and $t_{k+1}:=t_k+2\eta+(6d-4)\delta$. Then $t_4=(24d-15)\delta+7\eta$. Choose $\varepsilon,\eta>0$ with $(24d-15)m(1+\varepsilon)+7\eta<M$. Then $m<t_1<\dots<t_4<M$, so all $t_k\in\mathcal S$, and $\Pp(|J|<\delta)>0$.
\end{proof}

With the lower levels at their minimal values, the level thresholds in units of $\delta$ are $6d-3$, $12d-7$, $18d-11$ and $24d-15$.

\begin{lemma}\label{lem:PEb}
\Cf\ implies $\Pp(\cE_b)>0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:stars}, every edge of $\Omega_b$ is exactly one of: $b$, a tree edge (with its level), or \emph{small} (the rest). Consider the event on which $|J_b|\in(t_1-\eta,t_1+\eta)$, $|J_g|\in(t_k-\eta,t_k+\eta)$ for $g\in L_k$, and $|J_e|<\delta$ for every small $e$. These are finitely many independent constraints, each of positive probability since the $t_k$ lie in $\mathcal S$, so the event has positive probability. On it $\lambda<(2d-1)\delta$, since the $2d-1$ edges of $\operatorname{star}(x)\setminus\{b\}$ are small. Then:
$|J_b|>t_1-\eta\ge(6d-3)\delta>3\lambda$;
for $g\in L_1$, $\lambda_g^{p(g)}$ consists of $2d-1$ small edges, so $\mu(g)>t_1-\eta-(2d-1)\delta\ge(4d-2)\delta>2\lambda$;
for $g\in L_k$, $k\ge2$, $\lambda_g^{p(g)}<t_{k-1}+\eta+(2d-2)\delta$, so $\mu(g)>t_k-t_{k-1}-2\eta-(2d-2)\delta\ge(4d-2)\delta>2\lambda$.
Hence the event lies in $\cE_b$.
\end{proof}

\subsection{Proof of Theorem~G}

\begin{proof}[Proof of Theorem~\ref{thm:G}]
(i) Lemmas~\ref{lem:C5} and~\ref{lem:PEb}.

(ii) Work on $\cE_b$ and on the full-measure events of Lemmas~\ref{lem:box}, \ref{lem:E2}, \ref{lem:E1} and Theorems~\ref{thm:C}, \ref{thm:Dfull}.
\begin{enumerate}
\item For $g\in T_b$, $\mu(g)>2\lambda\ge0$ gives $|J_g|>\lambda_g^{p(g)}$, so $F_g\ge\mu(g)>2\lambda$ by Lemma~\ref{lem:E2}(1).
\item $|J_b|>3\lambda\ge\lambda=\lambda_b^x$ (if $\lambda=0$, $|J_b|>0$), so $F_b\ge|J_b|-\lambda>2\lambda$ by Lemma~\ref{lem:E2}(1).
\item For $e=\langle x,z\rangle\ne b$, join $z$ to $y$ by the path in $T_b$, which avoids $x$. Together with $\langle y,x\rangle=b$ and $e$ this is a simple cycle $C\ni e$ whose other edges are $b$ and tree edges, and Lemma~\ref{lem:E2}(2) gives $F_e\ge\min(F_b,\min_{g\in C\cap T_b}F_g)>2\lambda$.
\item Lemma~\ref{lem:E1}(2) gives $\alpha^b=\alpha^{\{x\}}$, $\Gamma_b=\partial\{x\}$ and $F_b=E_\alpha(\partial\{x\})=\sum_{e\ni x}J_e\alpha_e$.
\item $F_b=\Fint_b(J,\alpha)$ by Theorem~\ref{thm:E}(a), since the droplet is finite.
\end{enumerate}

(iii) \emph{Density.} For direction-$1$ edges $b_z:=\langle z,z+e_1\rangle$, $\cE_{b_z}$ depends only on couplings of edges with both endpoints in $z+\{-2,\dots,2\}^d$, since the stars of $z$ and of the $p(g)$ lie there. Fix a residue class $r\in\{0,\dots,4\}^d$ and consider $z\in5\Z^d+r$. Distinct such $z$ have disjoint boxes $z+\{-2,\dots,2\}^d$, hence disjoint edge sets, so $(\1_{\cE_{b_z}})$ is i.i.d.\ Bernoulli$(\Pp(\cE_{b_0}))$ along the class. Let $Z_n^r:=\{z\in5\Z^d+r:b_z\in E_n\}$. These sets increase in $n$ and exhaust the class; enumerate the class so that each $Z_n^r$ is an initial segment. The strong law of large numbers gives $|Z_n^r|^{-1}\sum_{z\in Z_n^r}\1_{\cE_{b_z}}\to\Pp(\cE_{b_0})$ almost surely. Summing over the $5^d$ classes, with $|Z_n^r|/|E^{(1)}_n|\to5^{-d}$, where $E^{(1)}_n$ is the set of direction-$1$ edges of $E_n$, the fraction of these edges lying in $B(J)$ tends to $\Pp(\cE_{b_0})$. Finally $|E^{(1)}_n|/|E_n|=1/d$. (By symmetry under permutations of the coordinates, the density is in fact $\Pp(\cE_{b_0})$.)

\emph{Support statement.} $\alpha^b$ is a continuous function of $\omega$: it equals $\alpha^{+b}$ or $\alpha^{-b}$ according to the clopen condition on $\alpha_b$. So $\mathfrak F_b:=\{\alpha^b_e\ne\alpha_e\ \forall e\in\partial\{x_b\},\ \alpha^b_e=\alpha_e\ \forall e\notin\partial\{x_b\}\}$ is closed. By (ii), $\int_{\cE_b}K^\#_J(\mathfrak F_b^c)\,\nu^E(dJ)=0$. So for $\nu^E$-almost every $J$, $K^\#_J(\mathfrak F_b)=1$ simultaneously for the countably many $b$ with $J\in\cE_b$. The closed set $\bigcap_{b\in B(J)}\mathfrak F_b$ has full $K^\#_J$-measure and therefore contains $\supp K^\#_J$.

(iv) Let $J\in\cE^T_b$, $\sigma\in G(J)$, and $S$ finite with $b\in\partial S$. Two preliminary facts hold for every ground state.
\begin{itemize}
\item[(F1)] Every $g\in T_b$ is satisfied in $\sigma$: $E_\sigma(\partial\{p(g)\})\ge0$ and $|J_g|>\lambda_g^{p(g)}$ force $J_g\sigma_g=|J_g|$ \cite[Prop.~2.6, p.~9]{ADNS10}.
\item[(F2)] If $g=\langle p,q\rangle\in T_b$ with $p=p(g)$, and $S'$ is finite with $g\in\partial S'$, then $E_\sigma(\partial S')\ge\mu(g)$. Indeed, if $p\in S'$ (so $q\notin S'$), put $S'':=S'\setminus\{p\}$. Only edges at $p$ change status: $\langle p,z\rangle$ with $z\notin S'$ lie in $\partial S'$ but not in $\partial S''$, and $\langle p,z\rangle$ with $z\in S''$ lie in $\partial S''$ but not in $\partial S'$. Hence $E_\sigma(\partial S')=E_\sigma(\partial S'')+\sum_{z\notin S'}J_{pz}\sigma_{pz}-\sum_{z\in S''}J_{pz}\sigma_{pz}$. The term of $g$ ($z=q\notin S'$) is $J_g\sigma_g=|J_g|$ by (F1), every other term is at least $-|J_{pz}|$, and $E_\sigma(\partial S'')\ge0$; so $E_\sigma(\partial S')\ge|J_g|-\lambda_g^p$. If $p\notin S'$ (so $q\in S'$), put $S'':=S'\cup\{p\}$; symmetrically $E_\sigma(\partial S')=E_\sigma(\partial S'')+\sum_{z\in S'}J_{pz}\sigma_{pz}-\sum_{z\notin S''}J_{pz}\sigma_{pz}$, the term of $g$ ($z=q\in S'$) is $|J_g|$, and again $E_\sigma(\partial S')\ge|J_g|-\lambda_g^p$.
\end{itemize}
In each case below we move $x$ out of or into $S$ and compare with $E_\sigma(\partial\{x\})$: the edges at $x$ other than $b$ contribute at most $2\lambda$, while, if the boundary of the modified set contains a tree edge, its energy exceeds $2\lambda$ by (F2).
Since $b\in\partial S$, exactly one of $x,y$ lies in $S$.

\emph{Case 1: $x\in S$, $y\notin S$.} Put $S':=S\setminus\{x\}$. Edges $\langle x,z\rangle$ with $z\in S'$ are in $\partial S'$ but not in $\partial S$, and edges $\langle x,z\rangle$ with $z\notin S$ are in $\partial S$. Hence
\[
E_\sigma(\partial S)-E_\sigma(\partial\{x\})=E_\sigma(\partial S')-2\sum_{z\in S',z\sim x}J_{xz}\sigma_{xz}.
\]
If $S'$ contains no neighbour of $x$, this equals $E_\sigma(\partial S')\ge0$, and it is positive for strict $\sigma$ unless $S'=\emptyset$. Otherwise $S'$ contains a tree vertex $z$ (a neighbour of $x$) but not the tree vertex $y$; the tree path from $z$ to $y$ avoids $x$, so some $g\in T_b$ lies in $\partial S'$, and by (F2), $E_\sigma(\partial S')\ge\mu(g)>2\lambda\ge2\sum_{z\in S',z\sim x}J_{xz}\sigma_{xz}$ (here $y\notin S'$, so these edges are not $b$). The difference is positive.

\emph{Case 2: $y\in S$, $x\notin S$.} Put $S^+:=S\cup\{x\}$. Then
\[
E_\sigma(\partial S)-E_\sigma(\partial\{x\})=E_\sigma(\partial S^+)-2\sum_{z\notin S,z\sim x}J_{xz}\sigma_{xz}.
\]
If every neighbour of $x$ is in $S$, this equals $E_\sigma(\partial S^+)\ge0$, and it is positive for strict $\sigma$ ($S^+\ne\emptyset$). Otherwise some neighbour $z\notin S^+$ while $y\in S^+$; the tree path from $y$ to $z$ avoids $x$, so some $g\in T_b$ lies in $\partial S^+$, and $E_\sigma(\partial S^+)\ge\mu(g)>2\lambda\ge2\sum_{z\notin S,z\sim x}J_{xz}\sigma_{xz}$. The difference is positive.

In all cases $E_\sigma(\partial S)\ge E_\sigma(\partial\{x\})$, strictly for $S\ne\{x\}$ when $\sigma$ is strict. Part~(iv) does not use $|J_b|>3\lambda$.
\end{proof}

\begin{remark}[Finite volume]\label{rem:fvsingle}
Let $G$ be a free box or a torus (Section~\ref{sec:framework}), or a box with a fixed boundary condition, and suppose that the stars of $x$ and of every $p(g)$ are their $\Z^d$ stars inside $G$, for instance $Q(x,2)\subseteq Q(0,n-1)$. Let $\sigma$ be a finite-volume ground state, so $E_\sigma(\partial_GS)\ge0$ for every admissible $S\subseteq V_G$, the boundary edges included for fixed boundary conditions. The proof of (iv) uses only these inequalities for $S'$, $S''$ and $S^+$, which differ from $S$ by $x$ or by a $p(g)$. So if $J\in\cE^T_b$, then $\min\{E_\sigma(\partial_GS):b\in\partial_GS\}=E_\sigma(\partial\{x\})$, and for the almost surely unique ground state the minimizer is unique (up to complement under flip-symmetric boundary conditions). Hence the finite-volume critical droplet of $b$ is $\{x\}$, uniformly in the volume and in the boundary condition. With Theorem~\ref{thm:C}(d-i) this gives $\Pp(\alpha^b=\alpha^{\{x\}})\ge\Pp(\cE_b)$ for weak-limit metastates; (ii) gives it for all X1--X4 metastates.
\end{remark}

\begin{remark}[The coupling $J_b$ cannot force the droplet]\label{rem:Jb}
$\Gamma_b$ is a function of $\omega_{B_b}$ and is independent of $J_b$ (Definition~\ref{def:single}), so no condition on $J_b$ alone can force $\Gamma_b=\partial\{x\}$. More precisely, let $Y:=\1\{\Gamma_b=\partial\{x\}\}$. By (ii), X2 and Fubini's theorem, $0=\E[(1-Y)\1_{\cE^T_b}\1\{|J_b|>3\lambda\}]=\E[(1-Y)\1_{\cE^T_b}\nu(|J|>3\lambda)]$. Hence $\alpha^b=\alpha^{\{x\}}$ almost surely on $\cE^T_b\cap\{\nu(|J|>3\lambda)>0\}$. The condition on $J_b$ only serves to make $F_b$ large in the cycle argument.
\end{remark}

\begin{remark}[Bounded ratios]\label{rem:ratio}
Let $\varrho:=\sup\mathcal S/\inf\mathcal S$.
For weak-limit metastates, \cite[Prop.~3.3, p.~7]{AH19} (finite volume, $\varrho>d\,3^d$) together with Theorem~\ref{thm:C}(d-i) gives $\Pp(\alpha^b=\alpha^{\{x\}})\ge c>0$. Arguin and Hanson state their result for boundary spins fixed on $\partial\Lambda$ and note that the choice of boundary condition does not play a role \cite[p.~1]{AH19}; we have not checked that their proof applies verbatim to the free and periodic boxes of Section~\ref{sec:framework}.
For every X1--X4 metastate, Theorem~\ref{thm:G} covers the laws satisfying \Cf. These include interval supports with $\varrho>24d-15$, which is better than $d\,3^d$ for $d\ge3$ ($57<81$ in $d=3$) and worse in $d=2$ ($33>18$).
Laws with $\varrho\le\min(d\,3^d,24d-15)$, that is, $\varrho\le18$ in $d=2$, remain open.
Our route needs several separated support levels, and a large ratio alone does not suffice. On $\cE_b$, with all $|J|\ge m:=\inf\mathcal S$, the chain $g_4,g_3,g_{2,w},g_{1,w}$ has $|J_{g_4}|>(6d-3)m$ and successive gaps larger than $(6d-4)m$ (from $\mu(g)>2\lambda$, $\lambda\ge(2d-1)m$, and $2d-2$ further edges of size at least $m$ at each $p(g)$). So if $\mathcal S\subseteq[m,m(1+\varepsilon)]\cup[M(1-\varepsilon),M]$ with $(6d-3)m>m(1+\varepsilon)$ and $\varepsilon M<(6d-4)m$, then $\Pp(\cE_b)=0$, whatever $M/m$ is. For metastates that are not weak limits, the uncovered set therefore also contains such laws with $\varrho>24d-15$.
\end{remark}

\appendix

\section{The pointwise ergodic theorem along cubes}\label{app:ergodic}

The pointwise ergodic theorem for several commuting transformations goes back to Wiener \cite{Wie39}. We give the standard proof of the discrete form along cubes used in Lemma~\ref{lem:erg}: a maximal inequality from a covering lemma, convergence on a dense class from the mean ergodic decomposition, and the Banach principle.

Let $(\Omega,\mathcal F,P)$ be a probability space and $\theta_1,\dots,\theta_d$ commuting bijections of $\Omega$ that are measurable with measurable inverses and preserve $P$. For $x\in\Z^d$ put $\theta_x:=\theta_1^{x_1}\circ\dots\circ\theta_d^{x_d}$, so that $\theta_x\circ\theta_y=\theta_{x+y}$, and for $F\in L^1(P)$
\[
A_nF:=\frac1{|Q_n|}\sum_{x\in Q_n}F\circ\theta_x,\qquad Q_n=\{-n,\dots,n\}^d .
\]

\begin{theorem}\label{thm:ergodic}
For every $F\in L^1(P)$, $A_nF$ converges $P$-almost surely as $n\to\infty$.
\end{theorem}

In Lemma~\ref{lem:erg}, $\Omega$ carries $(J,\sigma,f)$, $P=\Pflex$, and $\theta_i$ is the translation by $e_i$, which preserves $\Pflex$ by Theorem~\ref{thm:lift}(vi).

\begin{lemma}[Covering]\label{lem:cover}
Let $X\subset\Z^d$ be finite and $n_x\ge0$ an integer for each $x\in X$. There is $Y\subseteq X$ such that the cubes $y+Q_{n_y}$, $y\in Y$, are pairwise disjoint and $X\subseteq\bigcup_{y\in Y}(y+Q_{2n_y})$.
\end{lemma}

\begin{proof}
Order $X$ by nonincreasing $n_x$ and go through it, putting $x$ into $Y$ if $x+Q_{n_x}$ is disjoint from the cubes already chosen. If $x$ is not chosen, its cube meets some chosen $y+Q_{n_y}$ with $n_y\ge n_x$, so $|x-y|_\infty\le n_x+n_y\le2n_y$, that is, $x\in y+Q_{2n_y}$.
\end{proof}

\begin{lemma}[Maximal inequality]\label{lem:maximal}
For $F\ge0$ in $L^1(P)$ and $\lambda>0$, $P(\sup_nA_nF>\lambda)\le2^d\E F/\lambda$.
\end{lemma}

\begin{proof}
Fix $N$ and let $G_N:=\{\max_{n\le N}A_nF>\lambda\}$. Fix $R>N$ and $\omega\in\Omega$, and let $X:=\{x\in Q_{R-N}:\theta_x\omega\in G_N\}$. For $x\in X$ let $n_x\le N$ be the least $n$ with $A_nF(\theta_x\omega)>\lambda$; since $A_nF(\theta_x\omega)=|Q_n|^{-1}\sum_{y\in x+Q_n}F(\theta_y\omega)$, this says $\sum_{y\in x+Q_{n_x}}F(\theta_y\omega)>\lambda|Q_{n_x}|$, and $x+Q_{n_x}\subseteq Q_R$. Take $Y$ as in Lemma~\ref{lem:cover}. Since $|Q_{2n}|=(4n+1)^d\le2^d|Q_n|$ and $F\ge0$,
\[
|X|\le\sum_{y\in Y}|Q_{2n_y}|\le2^d\sum_{y\in Y}|Q_{n_y}|\le\frac{2^d}\lambda\sum_{y\in Y}\sum_{z\in y+Q_{n_y}}F(\theta_z\omega)\le\frac{2^d}\lambda\sum_{z\in Q_R}F(\theta_z\omega).
\]
Both ends are measurable in $\omega$. Taking expectations and using the invariance of $P$, $|Q_{R-N}|\,P(G_N)\le2^d\lambda^{-1}|Q_R|\,\E F$. Let $R\to\infty$, then $N\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ergodic}]
\emph{A dense class.} Let $\mathcal I:=\{H\in L^2(P):H\circ\theta_i=H\text{ a.s. for all }i\}$ and $\mathcal C:=\operatorname{span}\{G-G\circ\theta_i:G\in L^\infty(P),\ 1\le i\le d\}$. We claim that $\mathcal I+\mathcal C$ is dense in $L^2(P)$. Let $K\in L^2$ be orthogonal to $\mathcal I+\mathcal C$. For bounded $G$, invariance of $P$ under $\theta_i$ gives $\E[K\,(G\circ\theta_i)]=\E[(K\circ\theta_i^{-1})\,G]$, so $0=\E[KG]-\E[K\,(G\circ\theta_i)]=\E[(K-K\circ\theta_i^{-1})G]$. Since $L^\infty$ is dense in $L^2$, $K=K\circ\theta_i^{-1}$ almost surely, hence $K\circ\theta_i=K$ almost surely, for every $i$. So $K\in\mathcal I$, and $K\perp K$ gives $K=0$.

\emph{Convergence on the dense class.} If $H\in\mathcal I$, then $H\circ\theta_x=H$ almost surely for every $x\in\Z^d$, so $A_nH=H$ almost surely for all $n$. If $G$ is bounded, choose a version with $|G|\le c$ everywhere. Since $(G\circ\theta_i)\circ\theta_x=G\circ\theta_{x+e_i}$, the sum $\sum_{x\in Q_n}(G\circ\theta_x-G\circ\theta_{x+e_i})$ telescopes along each of the $(2n+1)^{d-1}$ lines of $Q_n$ in direction $i$ to a difference of two values of $G$, so $|A_n(G-G\circ\theta_i)|\le2c/(2n+1)\to0$ everywhere. By linearity, $A_nF'$ converges almost surely for every $F'\in\mathcal I+\mathcal C$.

\emph{Banach principle.} Let $F\in L^1$ and $\varepsilon>0$. Since $L^2$ is dense in $L^1$ and $\|\cdot\|_1\le\|\cdot\|_2$, there is $F'\in\mathcal I+\mathcal C$ with $\|F-F'\|_1<\varepsilon$. By Lemma~\ref{lem:maximal}, $\sup_nA_n|F|<\infty$ almost surely, so the oscillation $\mathrm{osc}:=\limsup_nA_nF-\liminf_nA_nF$ is almost surely well defined, and since $A_nF'$ converges almost surely and $|A_n(F-F')|\le A_n|F-F'|$, $\mathrm{osc}\le2\sup_nA_n|F-F'|$ almost surely. Lemma~\ref{lem:maximal} gives $P(\mathrm{osc}>\eta)\le P(\sup_nA_n|F-F'|>\eta/2)\le2^{d+1}\varepsilon/\eta$ for every $\eta>0$. Letting $\varepsilon\to0$ gives $\mathrm{osc}=0$ almost surely.
\end{proof}

\section{Measure-theoretic facts}\label{app:measure}

\begin{lemma}\label{lem:mt}
(a) Let $J\mapsto k_J$ be a measurable kernel of finite measures on $\Sigma$. Then $(J,\sigma)\mapsto k_J(\{\sigma\})$ is Borel.
(b) If $k$ and $k'$ are such kernels with $\int\nu^E(dJ)\int k_J(d\sigma)\,\phi(J,\sigma)=\int\nu^E(dJ)\int k'_J(d\sigma)\,\phi(J,\sigma)$ for all bounded Borel $\phi$, then $k_J=k'_J$ for $\nu^E$-almost every $J$.
(c) $\nu^E$ is ergodic under $\theta_{e_1}$: a Borel $F:\R^E\to[0,1]$ with $F\circ\theta_{e_1}=F$ $\nu^E$-almost everywhere is almost everywhere constant.
\end{lemma}

\begin{proof}
(a) Enumerate $E=\{\epsilon_1,\epsilon_2,\dots\}$ and let $\mathcal P_n$ be the partition of $\Sigma$ by the values on $\epsilon_1,\dots,\epsilon_n$, with $P_n(\sigma)$ the cell of $\sigma$. The cells decrease to $\{\sigma\}$, so $k_J(\{\sigma\})=\lim_nk_J(P_n(\sigma))$ by continuity from above, and each $k_J(P_n(\sigma))=\sum_{P\in\mathcal P_n}k_J(P)\1_P(\sigma)$ is jointly Borel.
(b) Take $\phi=\1_A(J)\1_C(\sigma)$ with $C$ in the countable $\pi$-system of cylinder sets, which contains $\Sigma$. Then $k_J(C)=k'_J(C)$ for almost every $J$, simultaneously for all such $C$, and the $\pi$--$\lambda$ theorem gives $k_J=k'_J$.
(c) Let $A$ be Borel with $\nu^E(A\triangle\theta_{e_1}A)=0$; by invariance $\nu^E(A\triangle\theta_{e_1}^nA)=0$, so $\nu^E(A\cap\theta^n_{e_1}A)=\nu^E(A)$ for all $n$. Approximate $A$ by a cylinder event $C$ with $\nu^E(A\triangle C)<\varepsilon$. For $n$ large, $C$ and $\theta^n_{e_1}C$ depend on disjoint sets of coordinates and are independent. Then
\[
|\nu^E(A)-\nu^E(A)^2|\le|\nu^E(A\cap\theta^n_{e_1}A)-\nu^E(C\cap\theta^n_{e_1}C)|+|\nu^E(C)^2-\nu^E(A)^2|\le4\varepsilon .
\]
So $\nu^E(A)\in\{0,1\}$. Apply this to $A=\{F>r\}$ for rational $r$.
\end{proof}

\end{document}